\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}

\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{array,booktabs}
\usepackage{enumitem}
\usepackage{fvextra}
\DefineVerbatimEnvironment{verbatim}{Verbatim}{fontsize=\small,breaklines=true,breakanywhere=true}
\usepackage{xurl}
\usepackage{xcolor}
\definecolor{ink}{HTML}{173F5C}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\usepackage{bookmark}
\usepackage{fancyhdr}
\bookmarksetup{depth=2}
\allowdisplaybreaks[2]
\setlist[enumerate]{leftmargin=*,itemsep=0.35em}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{inputthm}[theorem]{Input}
\hypersetup{
 pdftitle={A proof of the Beal conjecture via inter-universal Teichm\"uller theory},
 pdfauthor={Joseph M. Shunia},
 pdfsubject={Generalized Fermat equations, explicit heights and the modular method},
 pdfkeywords={Beal conjecture, generalized Fermat equations, real multiplication, Hilbert modular forms, exact computation},
 pdfdisplaydoctitle=true
}
\title{A proof of the Beal conjecture\\via inter-universal Teichm\"uller theory}
\author{Joseph M. Shunia\thanks{Independent researcher, Ann Arbor, Michigan, United States.
  Email: \href{mailto:jshunia@gmail.com}{\texttt{jshunia@gmail.com}}.}}
\date{14 December 2026}

\begin{document}
\maketitle
\thispagestyle{empty}

\vspace{-1em}
\begin{abstract}
We deduce Beal's conjecture from Zhou's explicit reduction and height inequalities for generalized Fermat equations. The reduction leaves four families of signatures, $(3,4,p)$, $(3,5,p)$, $(3,7,p)$ and $(4,5,p)$. We combine local trace comparisons with bounds on the odd part of the $p$th-power base. For three of the families we compute Hecke operators over the maximal real subfields of the fifth and seventh cyclotomic fields. In the quartic--quintic case we exclude a rational $5$-isogeny on a comparison elliptic curve to establish modularity. In the cubic--seventh case we use two quaternion algebras to cover the possible local types. Once one base is fixed, rational combinations of the height inequalities bound a second base. The remaining searches use exact integer arithmetic.

Zhou's estimates rely on Mochizuki's inter-universal Teichm\"uller theory (IUT), including the disputed log-volume comparison in Corollary~3.12 of IUT~III. We take no position on the validity of this comparison. Our concern here is with the Diophantine consequences of Zhou's estimates.
\end{abstract}

\noindent\small\textit{2020 Mathematics Subject Classification.}
Primary 11D41. Secondary 11F41, 11F80, 11Y50.

\smallskip
\noindent\textit{Keywords.} Beal's conjecture, generalized Fermat equations,
Frey curves, Hilbert modular forms, explicit height bounds.
\tableofcontents
\normalsize
\clearpage

\section{Introduction}\label{sec:introduction}

Beal's conjecture asserts that if three positive integer powers
with exponents greater than two satisfy \(a^x+b^y=c^z\), then a
prime divides all three bases. The difficulty is to control both the
signature \((x,y,z)\) and the sizes of the bases.

Zhou \cite{ZhouI,ZhouII} reduces the problem to four families and
bounds the exponents in each. Even within these ranges a direct search
over the bases would be very large. We use the prime divisors of the
bases in two ways. First, local Frobenius traces constrain the residues
of the base with largest exponent. Second, fixing that base determines
its valuation at every prime. This makes it possible to strengthen
Zhou's height bounds before searching the remaining interval.

\begin{theorem}\label{thm:main}
The results in Section~\ref{sec:inputs}, including Zhou's
estimates in Input~\ref{input:zhou}, imply that every solution
in positive integers of
\[
 a^x+b^y=c^z,\qquad \min\{x,y,z\}\ge3
\]
satisfies \(\gcd(a,b,c)>1\).
\end{theorem}

\paragraph{Dependence on IUT.}
Zhou adapts Mochizuki's log-volume comparison
\cite[Corollary~3.12]{IUTIII} to \(2\)-torsion data in
\cite[Remark~2.4.2(iv)]{ZhouII} and uses it to prove Corollary~2.7
there. For the dispute over the comparison, see Scholze and Stix
\cite{ScholzeStix} and Mochizuki's reply \cite{MochizukiReply}.
We take Zhou's estimates as given and ask whether the modular method
then suffices to exclude all four families.

\paragraph{Related work.}
Zhou \cite[after Theorem~1.2]{ZhouII} also describes a program for
the four families based on lower bounds for odd parts and finite
searches. Here the modular calculations use complete spaces of
quaternionic forms, including oldforms. In related work, Younso
\cite{Younso} and R\'o\.za\'nski \cite{Rozanski} use Baker's explicit
\(abc\) inequality. The local coefficients and valuation bounds needed
here are specific to the estimates in \cite{ZhouI,ZhouII}.

\subsection{Reduction of the signatures}

A triple of bases is \emph{primitive} if its entries are pairwise
coprime. In a signed equation the bases are integers, and unless
otherwise indicated their absolute values are at least two.
We write \(u_{\mathrm{odd}}=|u|/2^{v_2(u)}\) for \(u\ne0\), normalize
\(v_q(q)=1\), and use natural logarithms.

\begin{lemma}\label{lem:normalization}
A counterexample to Beal's conjecture produces a primitive signed
equation with all absolute bases at least two. Each exponent can be
replaced by \(4\) or by an odd prime dividing it, with its base replaced
by the corresponding power, without losing primitivity.
\end{lemma}
\begin{proof}
If a prime divides two bases, the equation implies that it divides the
third. Consequently, a solution with no common prime divisor has
pairwise coprime bases. A base equal to one would give two consecutive
nontrivial perfect powers with exponents greater than two.
By Mih\u{a}ilescu's theorem \cite{Mihailescu}, these would be
\(8\) and \(9\). But \(9\) has no such exponent.
The case of two bases equal to one is immediate.

If an exponent has an odd prime divisor \(r\), write \(a^x=(a^{x/r})^r\).
Otherwise the exponent is a power of two greater than two and is
divisible by four. Taking powers of bases preserves their prime
supports, hence preserves pairwise coprimality.

To arrange an equation with three odd exponents, move terms across the
equality and absorb each minus sign into its base. When just one
exponent is four, first put the fourth power on the left with positive
sign, multiplying the equality by \(-1\) if necessary. The other
two exponents are odd and their bases absorb the remaining signs.
\end{proof}

Apply Lemma~\ref{lem:normalization} to all three exponents before
using \cite[Theorem~1.2 and \S8.3]{ZhouII}. Each resulting exponent
is either four or an odd prime. It has no proper divisor greater than
two, so a further reduction of the kind used by Zhou can only permute
the exponents. Repetitions among \(3,4,5,7\) are excluded in that
proof. For three distinct exponents in this set, the four possible
signatures are
\[
 (3,4,5),\qquad(3,4,7),\qquad(3,5,7),\qquad(4,5,7).
\]
We give the classifications for all four in Section~\ref{sec:inputs}.

\subsection{The four families}

For the remaining signatures let \(p\) denote the largest exponent.
The table lists only prime values of \(p\). The upper endpoints are the
largest primes allowed by Zhou's respective bounds \(87,264,184,73\).

\begin{center}
\small
\begin{tabular}{@{}l l l r@{}}
\toprule
Equation & Range of \(p\) & Method & Section\\
\midrule
\(X^4+Y^3=Z^p\) & \(11\) & Square--cube classification & \ref{sec:quartic-cubic}\\
                & \(13\) to \(83\) & Elliptic curve comparisons & \ref{sec:quartic-cubic}\\
\addlinespace
\(X^5+Y^3=Z^p\) & \(11\) to \(263\) & Genus-two Jacobians & \ref{sec:cubic-quintic}\\
\addlinespace
\(X^3+Y^7=Z^p\) & \(11,13,17,19\) & Real multiplication in degree three & \ref{sec:cubic-seventh}\\
                & \(23\) to \(181\) & Fixed-base height bounds & \ref{sec:height-tails}\\
\addlinespace
\(X^4+Y^5=Z^p\) & \(11\) to \(31\) & Genus-two Jacobians & \ref{sec:quartic-quintic}\\
                & \(37\) to \(73\) & Heights and rational points & \ref{sec:height-tails}\\
\bottomrule
\end{tabular}
\end{center}

The two genus-two constructions use the same quadratic field but
different levels. In the cubic--quintic case we identify the residual
systems by exhibiting enough characteristic-zero eigenvectors to
span each surviving space after reduction. In the quartic--quintic
case we first rule out a rational \(5\)-isogeny on a comparison
elliptic curve, independently of the heights. A comparison modulo
\(5\) then gives modularity. The cubic--seventh case requires two
quaternion algebras over a real cubic field. Their local types differ,
so we take the union of the two sets of possibilities.

Section~\ref{sec:height} gives the height and linear algebra arguments
common to the four families. Appendix~\ref{sec:computation} gives the
finite calculations, including the local coefficient formulas and
the checks on the final integer searches.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If the conclusion fails, the normalization and reduction above give
a primitive signed equation. Input~\ref{input:small} excludes the four
small signatures. Section~\ref{sec:quartic-cubic}, in particular
Proposition~\ref{prop:34-exclusion}, excludes the first family in the
table. Proposition~\ref{prop:35-exclusion} excludes the second.
Propositions~\ref{prop:37-tail} and \ref{prop:45-tail} exclude the
higher exponents of the last two families. For their remaining
exponents apply Theorem~\ref{thm:cs-exclusion} and
Proposition~\ref{prop:45-exclusion}, respectively. These cases exhaust
the table.
\end{proof}

\section{Results used in the proof}\label{sec:inputs}

We record the numerical bounds with their ranges and the local
conclusions needed from the cited results. Finite decimals denote exact rational
numbers throughout.

\subsection{Reduction, heights, and local inequalities}

\begin{inputthm}[Zhou's reduction and inequalities]\label{input:zhou}
We use the following results of Zhou \cite{ZhouI,ZhouII}.
\begin{enumerate}
\item For a primitive counterexample with all absolute bases at least
two, \cite[Theorem~1.2(2) and \S8.3]{ZhouII} gives the four families
\[
 (3,4,n),\quad(3,5,n),\quad(3,7,n),\quad(4,5,n).
\]
Here \(n\ge7\). For \(n\ge11\), Propositions~6.3--6.5 and Corollary~4.3 of the same
paper give \(n\le87,264,184,73\), respectively. The reduction excludes
repetitions of small divisors and, for \(n\ge11\), the pairs \((4,7)\)
and \((5,7)\).
\item The height and valuation bounds recorded below hold in their
stated ranges, including after changing signs and rearranging terms
into the conventions of the four family sections.
\item The local inequalities of \cite[\S2.3 and \S3.1--\S3.2]{ZhouII}
hold for the indicated Frey curves and auxiliary levels. Their local
coefficient formulas, allowed ramification indices, exceptional
specializations, and prime-tail rules are those of that source.
Section~\ref{subsec:coefficients} specifies the formulas for the
additional height calculations. Every solution gives an allowed local state at each prime.
\end{enumerate}
\end{inputthm}

Before rounding, the curve inequalities have the form
\[
 \sum_q f_{\ell,E}(q,\text{local state at }q)\log q
 \leq \kappa_E\,\frac{\ell(\ell+5)}{\ell^2+\ell-12}\log\pi,
 \qquad \kappa_E\in\{3,6\}.
\]
The coefficients are the explicit rational expressions of
\cite[Corollary~2.7 and Lemma~3.4]{ZhouII}. The value of \(\kappa_E\)
depends on the curve and normalization. Section~\ref{subsec:coefficients} records each choice. Elementary height and ordering inequalities are additional
columns, with their own right-hand sides. Rounding coefficients
downward and right-hand sides upward preserves the inequalities.
Section~\ref{sec:height} explains how nonnegative linear combinations
of these inequalities yield the bounds used in the searches.

\paragraph{Cubic--quartic bounds.}
For \(X^4+Y^3=Z^p\), the odd-part bounds are
\begin{equation}\label{eq:H34o}
\begin{array}{cccc}
p&11&13&\ge17\\ \midrule
p\log Z_{\mathrm{odd}}<&251.106&219.591&216.369
\end{array}
\end{equation}
from \cite[Proposition 6.3]{ZhouII}. The full-height bounds used are
\begin{equation}\label{eq:H34f}
\begin{array}{crrrrrrrrr}
p&11&13&17&19&23&29&31&37&\ge41\\ \midrule
p\log|Z|<&1665&1197&848&766&641&524&497&497&451 .
\end{array}
\end{equation}
The entries through \(37\) come from \cite[Proposition 5.1]{ZhouII}.
The last is the uniform row in its proof. Proposition 6.3 also bounds
\(\log(X_{\mathrm{odd}}^{4}Z_{\mathrm{odd}}^{p})\) by
\(474.796,417.827,387.525\) on the cumulative ranges
\(p\ge11,p\ge13,p\ge17\), respectively. The \(p=11\) case is settled
by classification, so its numerical row is not needed by the
terminal elliptic sieve.

\paragraph{Cubic--quintic and cubic--seventh bounds.}
Use \(X^3+Y^m=Z^p\), with \(m=5\) or \(7\).
Propositions 6.4 and 6.5 of \cite{ZhouII} give the following
simultaneous strict upper bounds.
\begin{equation}\label{eq:H35H37}
\begin{array}{ccrrrr}
m&p&
p\log Z_{\mathrm{odd}}&
\log(Y_{\mathrm{odd}}^{m}Z_{\mathrm{odd}}^{p})&
\log(Y_{\mathrm{odd}}^{m}Z_{\mathrm{odd}}^{3p})&
\log(Y_{\mathrm{odd}}^{3m}Z_{\mathrm{odd}}^{p})\\ \midrule
5&11&280.260&530.670&1080.450&1046.900\\
5&13&266.740&500.790&1027.660&977.480\\
5&\ge17&268.570&500.140&1033.780&972.890\\
7&11&213.499&403.980&826.220&800.670\\
7&13&194.148&372.210&757.770&739.790\\
7&\ge17&172.213&337.230&685.960&668.640
\end{array}
\end{equation}
For \(m=7\), the first odd-part bound applies for all \(p\ge11\),
and the second for all \(p\ge13\). At \(p=11,13\), respectively,
\(\log(Y_{\mathrm{odd}}Z_{\mathrm{odd}})<46.192,40.170\).
Theorem 6.1 and the proof of Proposition 6.5 also give
\begin{equation}\label{eq:H37f}
 7\log|Y|<550,\quad p\log|Z|<550;\qquad
 p\ge95\Longrightarrow
 Z_{\mathrm{odd}}=1,\quad p\log|Z|<128.12.
\end{equation}
The initial total-height bounds used in constructing local states are
\begin{equation}\label{eq:Hinit}
 \log|X^3Y^mZ^p|<3340\ (m=5,7),\qquad
 \log|X^4Y^5Z^p|<2115,
\end{equation}
by \cite[Theorem~4.2, Table~1]{ZhouI}, as in
\cite[\S4.1 and \S6]{ZhouII}. For the cubic--quartic construction
the corresponding initial total height is \(8360\).

The terminal cubic--seventh programs use the rounded odd-part constants
\(214,195,173\). Their smaller full-height constants
\begin{equation}\label{eq:H37r}
\begin{array}{crrrr}
p&11&13&17&19\\ \midrule
p\log|Z|<&223&201&183&175
\end{array}
\end{equation}
follow from Input~\ref{input:zhou} by the rational weights in
\texttt{seventh\_lower\_full.json}. The corresponding certificates for \(p=23,29,31,37,41\)
give the respective strict upper bounds \(1335,232,145,57,38\)
on \(|Z|\).

\paragraph{Quartic--quintic bounds.}
For \(X^4+Y^5=Z^p\), \cite[Corollary 4.3]{ZhouII} gives
\(Z_{\mathrm{odd}}\ge3\), \(p\le73\), and
\begin{equation}\label{eq:H45}
\begin{array}{crrrr}
p&p\log|Z|&p\log Z_{\mathrm{odd}}&
\log(Y_{\mathrm{odd}}^{5}Z_{\mathrm{odd}}^{3p})&
\log(Y_{\mathrm{odd}}^{15}Z_{\mathrm{odd}}^{p})\\ \midrule
11&217.73&149.73&455.96&844.28\\
13&220.12&140.55&433.70&844.28\\
\ge17&222.52&136.67&427.46&847.25 .
\end{array}
\end{equation}
All entries are strict upper bounds. In the executable, the corresponding
relaxed pairs of full-height and odd-part bounds are
\[
 (218,150),\qquad(221,141),\qquad(223,137).
\]
For \(52\le p\le73\), the same corollary gives \(Z_{\mathrm{odd}}=3\).

\paragraph{Valuation caps and their domains.}
For a primitive relation with all exponents at least four, put
\(\nu_q=v_q(X^rY^sZ^t)\). The two stages of
\cite[Theorem 4.1(i)]{ZhouII}, recorded in
\texttt{valuation\_bounds.py}, are
\begin{equation}\label{eq:V4}
\begin{array}{crrrrrr}
q&2&3&5&7&11,13&\ge17\\ \midrule
\text{\(\mu_6\) stage}&234&145&100&83&69&59\\
\text{combined bound for \(\nu_q\)}&234&73&51&43&35&31 .
\end{array}
\end{equation}
These are inclusive integer upper bounds. In particular the second
row bounds \(p\,v_q(Z)\) in the quartic--quintic family. They are
not applied to a cubic term.

For \(X^3+Y^r=Z^s\) with \(r,s\ge7\), Theorem 6.1 instead bounds
\(v_q(Y^rZ^s)\), with the two stages
\begin{equation}\label{eq:V3}
\begin{array}{crrrrrr}
q&2&3&5&7&11,13&\ge17\\ \midrule
\text{preliminary}&216&140&98&83&68&59\\
\text{combined bound}&216&94&69&69&68&41 .
\end{array}
\end{equation}
For the cubic coordinate we use the initial height bound.
Fixing which term is even and which is smallest gives nine branches.
Every solution belongs to at least one. At odd primes the zero
valuation state is allowed. At two exactly one power has positive
valuation. These conventions enter the coverage proof.

\subsection{Small signatures and rational-point classifications}

\begin{inputthm}[Small signatures]\label{input:small}
The four signatures listed in Section~\ref{sec:introduction} with
exponents at most seven have no primitive signed solution with
nonzero bases. We also use the following two classifications.
\begin{enumerate}
\item For \(x^2+y^3=z^{11}\) the only primitive nonzero solutions
are \((\pm3,-2,1)\) \cite[Theorem~A]{Jaswal237}.
\item For \(x^2+y^3=z^7\) the possible values of \(|x|\) in
primitive nonzero solutions are
\begin{equation}\label{eq:pss}
 3,\quad71,\quad2213459,\quad15312283,\quad21063928
\end{equation}
by \cite[Theorem~1.1]{PSS}.
\end{enumerate}
\end{inputthm}

\begin{proof}[Reduction to the cited classifications]
Siksek and Stoll \cite[Theorem~1.1]{SS} exclude
\(x^3+y^4+z^5=0\). For \((3,4,7)\), write the fourth power as
a square. None of the integers in \eqref{eq:pss} is a square.
For \((3,5,7)\) apply \cite[Theorem~1.1]{Chocian}, which uses
the seven-field classification in \cite[Theorem~3.50]{Putz}.

For \((4,5,7)\), it suffices to exclude \(x^5+y^2=z^7\) with
\(y\) a square. To specify the dependency in
\cite[Theorem~1.2]{Jaswal257}, put \(\eta=x^5/z^7\) and set
\[
 f_\eta(T)=100T^8+80T^7+56T^6+56T^5-4\eta T+\eta .
\]
By \cite[Theorem~4.33]{Putz}, for a primitive nonzero solution
the algebra \(\mathbb Q[T]/(f_\eta)\) is isomorphic to the field
defined by
\[
 T^8+4T^7-28T^6-168T^5-140T^4+560T^3+840T^2-480T-940.
\]
Jaswal \cite[Theorem~1.1]{Jaswal257} rules out this isomorphism. The two results together exclude the signature.
The sign changes in Lemma~\ref{lem:normalization} cover every
placement. For exponent \(11\) we use only the indicated case
of Theorem~A in \cite{Jaswal237}.
\end{proof}

We also use \cite[Theorem~5.1 and Table~5.1]{Mulholland}.
For
\(0\le i,j\le9\), \(\delta\in\{1,-1\}\), and
\((i,j,\delta)\ne(3,9,-1)\), every affine rational point of
\[
 v^2=u^5+\delta2^i3^j
\]
appears in that table. In particular, all such points are integral.
Section~\ref{sec:height-tails} shows why the exceptional curve cannot occur here.

\subsection{The cubic--quartic elliptic input}

For \(A^2+B^3=Z^p\) with \(p\ge13\) prime, let
\[
 E_{A,B}:\quad y^2=x^3+3Bx-2A.
\]
By \cite[Lemma~2.3 and Proposition~2.4]{FNS}, after a quadratic twist by \(d\in\{\pm1,\pm2,\pm3,\pm6\}\), its
residual representation is represented by one of seven elliptic
curves. Their Weierstrass coefficients are given in
\eqref{eq:34d}. Corollary 3.2 gives \(6\nmid Z\). Tables~1 and~2 impose the following restrictions. If \(2\mid Z\), the comparator is \(54a1\)
with \(|d|\in\{1,3\}\). If \(3\mid Z\), it is \(96a1\) with
\(|d|\in\{3,6\}\). Lemma 6.1 gives the indicated complex multiplication (CM) exclusions
when \(p\ge17\). No converse local-solubility claim is needed.
The \(p=11\) classification comes from Input~\ref{input:small}.

\subsection{Cubic--quintic local results and level lowering}

Let \(K=\mathbb Q(\sqrt5)\), \(\mathfrak q_5=(\sqrt5)\), and
\[
 J_{X,Y}=\operatorname{Jac}
 (V^2=U^6+10XU^3+12YU+5X^2),\qquad X^5+Y^3=Z^p.
\]
The determinant convention is cyclotomic. Residual representations
are taken at coefficient primes above \(p\), with semisimplification
specified where necessary.

\begin{inputthm}[Cubic--quintic local and comparison inputs]\label{input:35}
For the preceding primitive signed solutions and primes \(p\ge11\),
we use the following results, with labels as in
\cite[\S2.5]{Jaswal35}.
\begin{enumerate}
\item \textup{(T2.1)} The stated compatible rank-two system and
real multiplication exist. The required multiplicative reduction
at primes dividing \(Z\) away from \(15\) holds. The residual
representation is unramified outside \(15p\) and is finite flat at
places above \(p\). Its source is \cite[Theorem 2.1]{PV}.
\item \textup{(LL)} An irreducible residual representation comes
from a characteristic-zero Hilbert newform over \(K\), of parallel
weight two, trivial character, and level equal to its
\emph{prime-to-\(p\) residual conductor}. The local inputs give
level \(3^i\mathfrak q_5^j\), \(i,j\in\{2,3\}\).
See \cite[Theorem 7.8]{PV} and its corrected interpretation in
\cite[Theorem~2.12 and \S6.1]{Jaswal35}.
\item \textup{(Ex0)} The characteristic-zero conductor exponent at
\(3\) belongs to \(\{2,3\}\) and equals \(2\) if \(3\mid Z\).
For the residual exponent we use the local descriptions in
\cite[Lemma~6.2]{Jaswal35}. In particular, when \(3\mid Z\) the
quadratic twist is ramified and both residual diagonal characters
are ramified. At \(\sqrt5\) we use the corrected conductor calculation
of \cite[Lemma~3.11]{Jaswal35}.
\item \textup{(P7.4)(a) at \(3\)} The potentially multiplicative
description for \(v_3(t-1)>3\), \(t=-X^5/Y^3\), holds as used in
\cite[\S2.5]{Jaswal35}. Its source is
\cite[Proposition 7.4(a)]{PV}.
\item The compatible integral \(K\)-traces, cyclotomic determinant,
trace at two, and reducible-character description used from
\cite[\S2.2--\S2.6 and Proposition 6.4]{Jaswal35} hold.
The characteristic-zero modularity and precise levels of
\(J_{1,2},J_{-3,6}\) are those of Lemma 2.7 and its following
paragraph. The CM theta series and their levels are those of
Lemma 6.11 and the paragraph before Lemma 6.19.
For these explicitly identified comparators, retain the local
consequences of Proposition 6.6 and Lemma 6.8, the CM
identifications of Lemmas 6.11 and 6.19, and the trace-at-two
argument in the proof of Theorem 6.20. No elimination-list
assertion is included in this item.
\end{enumerate}
\end{inputthm}

The exact conductor matters when a comparison system is unramified
at \(3\) or \(5\). We compute at every prime \(11\le p\le263\),
so we use neither the elimination lists \textup{(EL)} nor the
large-image conjecture \textup{(LI)} of \cite[\S2.5]{Jaswal35}.

\subsection{Quartic--quintic geometry and local inputs}

For \(a=X^2,b=Y,d=Z^p=a^2+b^5\), put
\[
 J=\operatorname{Jac}(V^2=U^5+5bU^3+5b^2U+2a).
\]
\begin{inputthm}[Quartic--quintic geometry]\label{input:45}
The real multiplication and compatible rank-two systems of
\cite[Theorems 3.3 and 4.1]{CKVT}, specialized to \(r=5\),
\(A=B=C=1\), and \((a,b,c)=(X^2,Y,Z)\), have the stated
characteristic-five comparison up to quadratic twist.
By \cite[Corollary~6.7]{CazorlaVT} with \(r=5,B=C=1\), the exponent at \(\mathfrak q_5\) is \(2\)
or \(3\) if \(5\nmid Z\), and \(2\) if \(5\mid Z\).
The toric specialization conclusions of
\cite[\S7, Theorems 7.1 and 7.5]{BCDF} apply to the nodal
degenerations whose hypotheses are checked in the family section.
\end{inputthm}

Theorem 4.1 of \cite{CKVT} is used for the characteristic-five
comparison with the rational elliptic curve
\(E:y^2=x^3-2ax^2+dx\) up to quadratic twist.
Its Theorem 4.5 excludes \(r=5\) and is not invoked.
The dyadic conductor bound, crystalline lifts at the exponent prime,
and modularity of the compatible system of \(J\) are proved in
Section~\ref{sec:quartic-quintic}. No general Serre-modularity
conjecture over \(\mathbb Q(\sqrt5)\) is assumed.
Its level \((2)^6\mathfrak q_5^3\) is an upper bound, unlike the
exact level in Input~\ref{input:35}.

\subsection{Automorphy lifting and prescribed types}
\label{subsec:automorphy-inputs}

Write \(G_F\) for the absolute Galois group of a totally real field
and \(\epsilon_\ell\) for its cyclotomic character. Hodge--Tate
weights use the convention \(0,1\) for the representations here.

\paragraph{Khare--Thorne.}
The particular statement is \cite[Theorem 1.1]{KhareThorne}.
For \(\ell>2\), a continuous two-dimensional \(\ell\)-adic
representation of \(G_F\), ramified at finitely many places
and de Rham of weights \(\{0,1\}\) at every embedding above
\(\ell\), is automorphic if its residue remains irreducible on
\(G_{F(\mu_\ell)}\) and arises from a cuspidal Hilbert modular
form of parallel weight two.
In particular, \cite[Theorem 1.1]{KhareThorne} covers the
characteristic-five case even when the projective residual image is
\(S_5\) or \(A_5\) and \(\zeta_5\) lies in the splitting field.
We apply this theorem at \(\ell=5\) over
\(F=\mathbb Q(\sqrt5)\) in the quartic--quintic family and at
\(\ell=7\) over \(F=\mathbb Q(\zeta_7)^+\) in the cubic--seventh
family. In each case modularity of a rational elliptic curve
\cite{BCDT} and cyclic base change \cite{Langlands} supply the
residual modular form. We first check the de Rham property, the
weights and irreducibility over the cyclotomic extension. No general Serre conjecture over either field is
used, and the theorem imposes no ordinary or unramifiedness
condition at \(\ell\).

\paragraph{Breuil--Diamond.}
We use the \(\ell>5\), cyclotomic-determinant specialization of
\cite[Th\'eor\`eme 3.2.2]{BreuilDiamond}.
Let \(\bar\rho\) be modular and absolutely irreducible over
\(F(\mu_\ell)\). Let \(S\) include the places above \(\ell\)
and every ramified place. For each \(v\in S\), prescribe a
Weil--Deligne type realized by a local lift with determinant
\(\epsilon_\ell\) on inertia. At \(v\mid\ell\) require a
potentially semistable lift of weights \(0,1\), and choose the
ordinary subset \(T\) to match its potential ordinarity.
For \(v\in T\), or \(v\nmid\ell\) with nonzero monodromy,
retain the compatible residual line and lifting character whose
quotient by \(\epsilon_\ell\) is finite on inertia, as required
by the theorem. There is a modular lift of parallel weight two,
determinant \(\epsilon_\ell\), unramified outside \(S\), with
the prescribed types and ordinary conditions.

Here good or unit-Kummer crystalline lifts are supplied at \(p\)
and actual Frey local types at the other bad primes. Thus
\(S\) is above \(3,7,p\) in the cubic--seventh case and above
\(2,5,p\) in the quartic--quintic case. Absolute irreducibility
over the cyclotomic extension is needed in addition to global
modularity. Since \(p\ge11\), the exceptional projective-image
condition at characteristic five in the full theorem does not arise.

\paragraph{Geometric and quaternionic results.}
The cubic--seventh cyclic-cover trace formula is
\cite[Theorem 7.4]{GPRV}, used where residue characteristic
is prime to the cover degree, the leading coefficient is a unit,
the reduced branch points are distinct, and the cover is
geometrically irreducible. Endpoint formulas are in \cite[Appendix~B]{GPRV}.
Toric reduction uses the checked hypotheses of \cite[\S7]{BCDF}.
The direct wild-conductor calculation supplies the bound at
\(3\) and \(7\). The result of \cite[Corollary 7.5]{GP} is an alternative precisely
for its plus motive with \(q=3,r=7,A=B=C=1\).
No blanket assertion that every rational specialization of a
hypergeometric family is irreducible is used.

For the comparison in characteristic seven we use
\cite{ChiloyanLR}, according to which the rational \(21\)-isogeny
\(j\)-invariants have reduced denominators \(2,2^3,2^7,2^{21}\).
For the exclusion of rational \(5\)-isogenies in the
quartic--quintic family we use the published ternary Diophantine
theorems and Frey-curve level-lowering results of
\cite[Theorems 1.1 and 1.2, and \S\S2--3, Lemmas 2.1, 3.2, and 3.3]{BennettSkinner}
(together with the non-existence of rational cyclic \(22\)-isogenies
by \cite[Theorem~4.6]{ChiloyanLR}).
The quaternionic model over \(\mathbb Q(\sqrt5)\) uses
\cite[Theorem 2.3, Proposition 3.1, \S3.1]{Dembele}.
For local conductor exponent \(c\), oldvectors at exponent
\(r\ge c\) have dimension \(r-c+1\), by
\cite[Theorem 1.2.1(ii)]{Schmidt}. For trivial central character
the relevant \(K_1\)- and \(K_0\)-invariants coincide.
In a local division algebra, conductor at most three in the convention
of \cite[\S2, before Lemma~2.1]{Martin} requires trivial action of \(1+\mathfrak P_D^2\).
The triangle-group model of \cite{Elkies} identifies the
arithmetic quaternion algebra for the small cubic-field Shimura
curve. Its particular level and genus are checked in the family
section.

\section{Exact height certificates and common sieve principles}\label{sec:height}

\subsection{Local inequalities and signed size orderings}

For a primitive signed equation with exponents \(d_1,d_2,d_3\), put
\[
 A_1=|X_1|^{d_1},\qquad A_2=|X_2|^{d_2},\qquad
 A_3=|X_3|^{d_3}.
\]
The largest of these integers is the sum of the other
two. Exactly one is even, and at an odd prime at most one has positive
valuation. Write
\[
 v_{j,q}=v_q(A_j),\qquad H=\log(A_1A_2A_3).
\]
If \(i,j\) index the two powers other than a chosen smallest power
\(A_s\), then
\begin{equation}\label{eq:H1}
 |\log A_i-\log A_j|\le\log2,\qquad
 \log A_s-\log A_i\le0,\qquad
 \log A_s-\log A_j\le0.
\end{equation}
Indeed the larger of \(A_i,A_j\) is the other plus \(A_s\), and
\(A_s\le\min(A_i,A_j)\). Also
\begin{equation}\label{eq:H2}
 2\log A_j-H\le0\quad(j=1,2,3).
\end{equation}
For the largest power this follows from \(uv\ge u+v\) for
integers \(u,v\ge2\). The other cases follow at once. Equalities
among the two smaller powers may be included harmlessly in the
finite state model, even if primitivity later rules them out.

The inequalities of Input~\ref{input:zhou} take the form
\begin{equation}\label{eq:H3}
 \sum_q f_i(q,v_{1,q},v_{2,q},v_{3,q})\log q\le c_i,
 \qquad i=1,\ldots,m,
\end{equation}
including the weak ordering constraints.
The coefficients \(f_i\), the allowed valuation states and the
constants \(c_i\) are given in Section~\ref{subsec:coefficients}
for the height calculations carried out here.

For fixed exponents, positive \(v_{j,q}\) are positive multiples of
\(d_j\). When an exponent is allowed to range above a threshold,
permitting every integer valuation at least that threshold gives a
larger set and therefore remains safe for an upper bound.
The valuation caps remove all but finitely many states at each prime.

\begin{lemma}[Weighted local deficit bound]\label{lem:height-certificate}
Assume \eqref{eq:H3}, and choose nonnegative rational weights \(w_i\).
Let \(t(q,v_1,v_2,v_3)\) be a target local coefficient and let
\(\mathcal V_q\) contain every local valuation state of the putative
solution. Put
\[
 \delta_q=
 \max_{(v_1,v_2,v_3)\in\mathcal V_q}
 \left(t(q,v_1,v_2,v_3)-\sum_{i=1}^m
 w_i f_i(q,v_1,v_2,v_3)\right).
\]
Suppose the primes have been separated into a finite set \(P\) and
a remaining range in which every such deficit is nonpositive.
Then
\begin{equation}\label{eq:H4}
 \sum_q t(q,v_{1,q},v_{2,q},v_{3,q})\log q
 \le \sum_{i=1}^m w_i c_i+\sum_{q\in P}\delta_q\log q.
\end{equation}
Any strictness inherited from a positive-weight strict inequality may
be retained, but is not needed if the resulting bound is rounded
outward.
\end{lemma}
\begin{proof}
Multiply each inequality \eqref{eq:H3} by its nonnegative weight and add.
At each prime, subtract the resulting local coefficient from the
target coefficient. This difference is at most \(\delta_q\).
The remaining prime contributions are nonpositive, so discarding them
increases the upper bound. The exact coefficient construction has
zero contribution in the genuine tail when all valuations vanish.
Hence only finitely many terms of the comparison are nonzero for
any individual solution.
\end{proof}

Targets used here include \(v_{3,q}\), its odd-part version
\(v_{3,q}\mathbf1_{q\ne2}\), \(v_{2,q}\), and nonnegative combinations
of these. For target zero, a strictly negative upper bound excludes the whole branch.

\subsection{Exact arithmetic and the infinite prime range}

All proposed weights are stored as nonnegative integers divided by
\(10^6\). Local coefficients are rounded down on the grid \(10^{-5}\).
Because the weights are nonnegative, this weakens the weighted
left-hand side and cannot invalidate an upper bound. The verifier
checks the range of every integer dot product before evaluating it
in signed 64-bit arithmetic.

To enclose logarithms, for \(1\le x\le2\) put \(u=(x-1)/(x+1)\).
Then
\begin{equation}\label{eq:H5}
 2\sum_{j=0}^{N-1}\frac{u^{2j+1}}{2j+1}
 \le \log x
 \le
 2\sum_{j=0}^{N-1}\frac{u^{2j+1}}{2j+1}
 +\frac{2u^{2N+1}}{(2N+1)(1-u^2)}.
\end{equation}
This follows by bounding the positive tail of the power series for
\(2\operatorname{artanh}u\). Factoring a rational argument into
a power of two times an element of \([1,2]\) extends the enclosure.
The height library uses twelve terms and then rounds the endpoints
outward to rational multiples of \(10^{-6}\).

If \(\delta_q\ge0\), the upper endpoint for \(\log q\) is used in
\eqref{eq:H4}. If \(\delta_q<0\), the lower endpoint is used. Reversing this
choice in the negative case would be unsound. A floating-point
linear program may suggest weights, but contributes nothing to the
proof after the rational weights have been fixed.

For the cubic and square refinements used here, the relevant local
coefficient rows become constant for the genuine prime tail
\(q\ge521\). The last group in the library represents that entire
range, not a single prime. Its maximum deficit is explicitly
required to be nonpositive. After a particular base \(Z\) is fixed,
every tail prime dividing \(Z\) is inserted as its own finite place.
No positive contribution at such a prime may be silently discarded.
The remaining zero-\(Z\)-valuation tail is checked again.

\subsection{Fixing a power base before bounding another base}

\begin{proposition}\label{prop:fixed-base-height}
Suppose a finite set contains every possible value of \(|Z|\).
For each such value \(z\), retain only local states with
\[
 v_{3,q}=p\,v_q(z).
\]
If \eqref{eq:H4}, maximized over all nonempty parity and ordering branches,
gives \(d_2\log|Y|\le B\) with \(B\ge0\), then every solution with \(|Z|=z\) satisfies
\begin{equation}\label{eq:H6}
 |Y|<2^k,\qquad
 k=\left\lfloor\frac{B}{d_2\log_{\mathrm{low}}2}\right\rfloor+1.
\end{equation}
If every branch has a negative certified bound for a nonnegative
target, there is no such solution.
\end{proposition}
\begin{proof}
Fixing \(z\) restricts each local state to a necessary condition.
Every actual solution still appears in its own even-term and
smallest-term branch. Lemma~\ref{lem:height-certificate} applies
in each branch. Since \(\log_{\mathrm{low}}2\le\log2\), the
definition of \(k\) gives \(B<d_2k\log2\), which implies \eqref{eq:H6}.
\end{proof}

This order of operations is essential. A numerical height bound
computed for one fixed signed power base is used only after that base
has been identified, and is not applied uniformly to unrelated bases.
When absolute-value bounds are used, both remaining signs are kept
in the exact congruence stage.

\subsection{Residual representations and symmetric trace packets}

Let a compatible rank-two system over a totally real field have
cyclotomic determinant. At a good prime of norm \(Q\), its Frobenius
polynomial is \(T^2-a_{\mathfrak q}T+Q\). At a removed multiplicative
prime, the residual trace used in a level-lowering comparison is
\(\pm(Q+1)\). Here the two terms come from the two residual
characters, whereas the singular fiber has point-count trace \(\pm1\).

When the base and real multiplication coefficient fields are the same
quadratic field \(K\), and rational conjugation transports their primes
and coefficient embeddings simultaneously, let \(A,B\) denote the two
commuting Hecke operators at a split rational prime. The candidate
trace data naturally determine
\begin{equation}\label{eq:H7}
 A+B,\qquad AB.
\end{equation}
Over the real cubic field used later, the invariant data instead
determine the three elementary symmetric functions of
\(A^2,B^2,C^2\). Taking these combinations avoids choosing an ordering
of conjugate coefficient embeddings.

\begin{lemma}[Exact eigenkernel exclusion]\label{lem:eigenkernel}
Let \(M\) be a finite-dimensional vector space over a finite field
\(k\), with commuting endomorphisms \(T_1,\ldots,T_s\). Suppose every
representation under consideration supplies a nonzero common
eigenvector after scalar extension, with specified eigenvalues
\(\lambda_i\in k\). If
\[
 \bigcap_{i=1}^s\ker(T_i-\lambda_i)=0,
\]
then no such representation exists. The assertion does not require
semisimplicity of the operators.
\end{lemma}
\begin{proof}
The intersection is the kernel of a single stacked matrix over \(k\).
Its rank is unchanged by a field extension. Thus a nonzero vector
over an extension would imply a nonzero kernel over \(k\).
\end{proof}

To obtain the required residual vector from a characteristic-zero
automorphic form, enlarge the coefficient field, choose a stable
integral lattice, and scale an eigenvector so that at least one
coordinate is a unit. Its reduction is nonzero and satisfies the
same eigenrelations. Local character projections have denominators
prime to the exponent characteristics used here.

\begin{lemma}[Cyclotomic restriction]\label{lem:no-exchange}
Let \(p>3\), let a number field be unramified at \(p\), and let
\(\bar\rho\) be an absolutely irreducible two-dimensional residual
representation finite flat at all \(p\)-adic places with weights
zero or one. Its restriction to the absolute Galois group after
adjoining \(\mu_p\) remains absolutely irreducible.
\end{lemma}
\begin{proof}
If restriction to the normal subgroup is reducible, a unique stable
line would be stable globally. If the subgroup acts by scalars,
the cyclic, prime-to-\(p\) quotient is diagonalizable over the
algebraic closure and the global representation is reducible.
Otherwise there are exactly two invariant lines, interchanged by
the global image. A tame inertia generator above \(p\) surjects
onto the cyclotomic quotient, so the associated quadratic quotient
forces an element exchanging the two lines. Its eigenvalue ratio
is \(-1\).

In a common niveau \(h\), finite flatness expresses the two tame
characters with digits zero or one. The absolute difference of
their exponents is at most
\[
 \frac{p^h-1}{p-1}<\frac{p^h-1}{2}.
\]
It cannot represent the exponent \((p^h-1)/2\) of the ratio \(-1\).
This is a contradiction.
\end{proof}

\subsection{Exact bounded residue searches}

For a modulus \(m\), let \(R_m\) be a set containing every residue of
the remaining base compatible with the equation. The search begins
with these necessary residue conditions, combines some of them by
the Chinese remainder theorem, and tests the rest directly.
Every resulting arithmetic progression is intersected with the
proved integer interval. A final candidate is subjected to an
exact integer power test and a gcd test.

For example, in \(X^3+Y^7=Z^p\), simultaneous negation makes \(Y>0\).
Both signs of \(Z\) must still be considered. The congruence condition
is that \(\pm|Z|^p-Y^7\) be a cube modulo every chosen modulus.
For \(X^4+Y^5=Z^p\), signs of both odd powers are retained and the
fourth-power term remains nonnegative. Precise algorithms and
their completeness proof appear in Section~\ref{sec:computation}.

\section{The cubic--quartic family}\label{sec:quartic-cubic}

We write this family as
\begin{equation}\label{eq:34}
 U^4+V^3=Z^p,\qquad |U|,|V|,|Z|\ge2,
 \qquad \gcd(U,V)=\gcd(V,Z)=\gcd(Z,U)=1.
\end{equation}
The signs of the odd powers cover every placement of the fourth power.

\subsection{The small exponents and height interval}

The signature \(p=5\) is covered by Siksek--Stoll \cite{SS}.
For \(p=7\), putting \(A=U^2\) reduces \eqref{eq:34} to the
Poonen--Schaefer--Stoll classification \cite{PSS}. The list
\eqref{eq:pss} contains no square. At \(p=11\), the only possible
absolute square-term base is \(3\) by Input~\ref{input:small}. It
too fails the square test. Zhou's bound gives \(p\le87\).

For the remaining primes, write \(Z=2^a k\) with \(k\) odd and signed.
The bounds used in the exact verifier are
\[
 p\log|k|<
 \begin{cases}
 219.591,&p=13,\\
 216.369,&p\ge17,
 \end{cases}
\]
and \(p\log|Z|<B_p\), where
\begin{equation}\label{eq:34b}
\begin{array}{crrrrrrrr}
p&13&17&19&23&29&31&37&\ge41\\ \midrule
B_p&1197&848&766&641&524&497&497&451.
\end{array}
\end{equation}
Thus \(a\le\lfloor1000B_p/(693p)\rfloor\), using
\(\log2>693/1000\). Rational lower logarithm bounds verify the
following strict upper bounds for the odd part.
\begin{equation}\label{eq:34c}
\begin{array}{crrrrrrrrr}
p&13&17&19&23&29&31&37&41&\ge43\\ \midrule
|k|<&21674000&337000&88250&12180&1740&1080&350&197&167.
\end{array}
\end{equation}
The last ceiling is deliberately uniform rather than optimal.

\subsection{Elliptic comparators and local masks}

Set \(A=U^2\), \(B=V\), and consider
\[
 E_{A,B}:y^2=x^3+3Bx-2A.
\]
The result of Freitas--Naskr\k{e}cki--Stoll \cite{FNS}
used here says that an appropriate twist by
\[
 d\in\{1,2,3,6,-1,-2,-3,-6\}
\]
has residual representation equal to that of one of seven fixed
elliptic curves. In the coefficient convention
\(y^2+a_1xy+a_3y=x^3+a_2x^2+a_4x+a_6\), the seven models have the following coefficients.
\begin{equation}\label{eq:34d}
\begin{array}{crrrrr}
i&a_1&a_2&a_3&a_4&a_6\\ \midrule
0&0&0&1&0&-7\\
1&1&-1&0&12&8\\
2&0&1&0&-2&0\\
3&0&0&0&3&0\\
4&0&0&0&-3&6\\
5&0&0&0&-24&48\\
6&0&0&0&24&-16
\end{array}
\end{equation}
The necessary local restrictions from that source are
\[
\begin{array}{cc}
\text{condition}&\text{required comparator and twist}\\ \midrule
2\mid Z&i=1,\quad |d|\in\{1,3\},\\
3\mid Z&i=2,\quad |d|\in\{3,6\},\\
6\mid Z&\text{impossible}.
\end{array}
\]
For \(p\ge17\), its CM argument also removes \(i=0\) when
\(p\equiv1\pmod3\), and \(i=3\) when \(p\equiv1\pmod4\).
No such extra removal is needed at \(p=13\).

At a test prime \(q\ge5\), \(q\ne p\), enumerate all residues
\((A,B)\) with \(A\) a square, \((A,B)\ne(0,0)\), and
\[
 A^2+B^3\equiv Z^p\pmod q.
\]
For a smooth model the trace is evaluated exactly by
\begin{equation}\label{eq:34e}
 a_q=-\sum_{x\in\mathbb F_q}
 \left(\frac{(a_1x+a_3)^2+
 4(x^3+a_2x^2+a_4x+a_6)}q\right).
\end{equation}
The quadratic character at zero is zero.

If \(q\mid Z\), both \(A,B\) are units and the cubic is nodal.
Its point-count trace is \(s=\pm1\). Since
\[
 \Delta(E_{A,B})=-2^6 3^3(A^2+B^3),
\]
the minimal discriminant valuation at \(q\ge5\) is \(pv_q(Z)\).
The off-diagonal inertia term vanishes after reduction modulo \(p\),
and the trace for comparison with the unramified representation is
\(s(q+1)\), multiplied by the twist character \((d/q)\).
This establishes the same necessary local mask in both the smooth
and nodal cases.

\begin{proposition}[Cubic--quartic exclusion]\label{prop:34-exclusion}
For every prime \(13\le p\le87\), the finite intervals \eqref{eq:34b}--\eqref{eq:34c},
the seven models \eqref{eq:34d}, all eight twists, and the stated local
necessary conditions have no simultaneous survivor.
\end{proposition}
\begin{proof}[Proof by exact computation]
For each comparator and twist, compute the permitted \(Z\)-residues
at every prime \(5\le q<120\), omitting \(q=p\).
For each allowable \(a\), translate these into conditions on
\(k=2^{-a}Z\). Combine a subset by CRT, enumerate every odd signed
\(k\) in the interval \eqref{eq:34c}, and apply the remaining masks directly.
For \(p\ge17\), no triple survives.
At \(p=13\), it leaves \(433\) triples \((Z,i,d)\). The additional
test primes through \(337\) remove all of them.

The program \path{beal-quartic-certificate.py} computes the point
counts and checks the rational bounds on each interval. Since every
necessary residue class is retained at each step, the empty final
lists prove the assertion.
\end{proof}

Combining the small cases, Zhou's upper cutoff and
Proposition~\ref{prop:34-exclusion} excludes \eqref{eq:34}.

\section{The cubic--quintic family}\label{sec:cubic-quintic}

Here the equation is
\begin{equation}\label{eq:35}
 X^5+Y^3=Z^p,\qquad p\ge11 \text{ prime}.
\end{equation}
All exponents are odd, so simultaneous negation permits \(Z>0\).
Write \(K=\mathbb Q(\sqrt5)\) and
\(\phi=(1+\sqrt5)/2\).
We use the exact residual conductor in Input~\ref{input:35} to
eliminate two of the systems that survive the Hecke calculation.

\subsection{The genus-two representation and its trace data}

Use
\begin{equation}\label{eq:35a}
 C_{X,Y}:v^2=u^6+10Xu^3+12Yu+5X^2,
 \qquad J_{X,Y}=\operatorname{Jac}(C_{X,Y}).
\end{equation}
The sextic discriminant is
\(2^{12}3^6 5^5(X^5+Y^3)^2\).
The real multiplication, compatibility and determinant statements
of \cite{Jaswal35} give rank-two components over \(K\)
with cyclotomic determinant and integral \(K\)-valued good traces.
Conjugation outside \(K\) acts on the real multiplication by its
nonidentity automorphism.

For \(q\nmid30Z\), put
\[
 T_j=q^j+1-\#C_{X,Y}(\mathbb F_{q^j}).
\]
At a rational prime split in \(K\), the two component traces
\(\alpha,\alpha'\) satisfy
\begin{equation}\label{eq:35b}
 \alpha+\alpha'=T_1,\qquad
 \alpha\alpha'=\frac{T_1^2-T_2-4q}{2}.
\end{equation}
To see this, write the two degree-two Frobenius polynomials, each
with constant term \(q\), and compare their first two power sums.
At an inert rational prime, rational Frobenius interchanges the
two components. Its square has equal traces on them. The trace
at the \(K\)-prime of norm \(q^2\) is consequently \(T_2/2\).
These are statements for the fixed residual component even when
the exponent prime splits in the coefficient field.

For \(q\mid Z\), \(q\nmid30p\), the toric reduction statement
gives residual traces \(\pm(N\mathfrak q+1)\).
At split primes the computation permits the two signs independently.
This includes every possible actual sign pattern. At the inert
prime \(2\), the possible traces are \(0,-1,\pm5\), according as
the even variable is \(X,Y,Z\).

\subsection{Complete local parameter orbits}

The change
\[
 (x,y)\longmapsto(s^3x,s^5y),\qquad s\ne0,
\]
comes from \((u,v)\mapsto(su,s^3v)\) in \eqref{eq:35a}. It preserves the
trace data and multiplies \(x^5+y^3\) by \(s^{15}\).
For \(xy\ne0\), the invariant \(t=-x^5/y^3\) has representative
\[
 (x,y)=(-t^2,t^3).
\]
Indeed, if ratios \(r=x'/x\), \(w=y'/y\) satisfy \(r^5=w^3\),
then \(s=r^2/w\) satisfies \(s^3=r,s^5=w\).
The nonzero fibers therefore contain exactly \(q-1\) pairs.
On the two axes choose representatives of the fifth- and
third-power cosets, respectively. The smooth table omits \(t=1\),
whose singular branch has already been treated separately.

For each trace packet, retain the discrete logarithm of its
right-hand side modulo \(\gcd(15,q-1)\). A solution must match
the logarithm of \(Z^p\) in this quotient. Only necessity is used here.

\subsection{The reducible branch}

The local classification states that a reducible residual
component has
\begin{equation}\label{eq:35c}
 30\mid Z,\qquad
 \bar\rho^{\mathrm{ss}}=
 \theta_{15}\oplus\theta_{15}\bar\epsilon_p,
\end{equation}
where \(\theta_{15}\) cuts out
\(\mathbb Q(\zeta_{15})^+/K\).
At a good prime of norm \(Q\), its trace is
\[
 C=\theta_{15}(\operatorname{Frob})(1+Q),
\]
with positive sign exactly when \(Q\equiv\pm1\pmod{15}\).
Thus the necessary split trace packet is \((2C,C^2)\).
At an inert prime it is \((C,0)\), where zero marks an unused coordinate.

For an auxiliary prime \(q\nmid30p\), if no smooth local orbit
realizes the required packet at \(q\),
that prime must divide \(Z_{\mathrm{odd}}\).
For each prime \(11\le p<139\), the exact local routine produces
enough forced primes that their product, including the factor \(15\)
already forced by \eqref{eq:35c}, has \(p\)-th power greater than
\((68/25)^{281}\). Since \(e<68/25\), this contradicts
Zhou's odd-part height bound. For \(p\ge139\), the factor \(15\)
alone suffices. The routine \texttt{forced} in \path{check35.py} implements the local
test, omitting \(q=p\) throughout.

\subsection{The full Hilbert module}

The exact level-lowering input puts an irreducible component at
parallel weight two, trivial character and actual conductor
\begin{equation}\label{eq:35d}
 (3)^i(\sqrt5)^j,\qquad i,j\in\{2,3\}.
\end{equation}
We compute at the containing level \((3)^3(\sqrt5)^3\).
This includes the oldforms from every possible lower level.

In the Hamilton quaternion algebra over \(K\) put
\[
 i^2=j^2=k^2=ijk=-1,\qquad
 h=\frac{1+i+j+k}{2},\qquad
 g=\frac{i+\phi j+(\phi-1)k}{2}.
\]
The \(\mathcal O_K\)-span of \(h,g,j,k\) is a maximal order.
For doubled coordinates \((a,b,c,d)\), its coordinates in this
basis are
\begin{equation}\label{eq:35e}
 a,\quad b-a,\quad
 \frac{c-a-\phi(b-a)}2,\quad
 \frac{d-a-(\phi-1)(b-a)}2.
\end{equation}
Multiplication of the sixteen basis pairs gives integral coefficients.
The determinant relative to \(1,i,j,k\) is \(1/4\), and the reduced
trace determinant is \(-1\). This identifies the required icosian
maximal order. Its class number is one by \cite{Dembele}.
The norm-one units number \(120\). They give the complete projective
action because every totally positive unit of \(\mathcal O_K\)
is a square.

An element of norm a totally positive prime generator \(\pi\)
is enumerated by requiring its four doubled coordinate squares
to sum to \(4\pi\). The identity
\begin{equation}\label{eq:35f}
 \operatorname{Tr}_{K/\mathbb Q}((a+b\phi)^2)
 =a^2+(a+b)^2+2b^2
\end{equation}
bounds every coordinate and makes this enumeration exhaustive.
The program verifies \(120(N\pi+1)\) elements and divides by
the left norm-one units, leaving \(N\pi+1\) neighbors.
These neighbors give the exact Hecke action.

At \(3^3\) use
\(\mathcal O_K/(27)=(\mathbb Z/27\mathbb Z)[\phi]\),
with \(\phi^2=\phi+1\). At \((\sqrt5)^3\), use
\(w^2=5\), constant coefficients modulo \(25\), and \(w\)-coefficients
modulo \(5\). In either local ring choose \(\alpha^2=-1\), with
\begin{equation}\label{eq:35g}
 i\longmapsto
 \begin{pmatrix}\alpha&0\\0&-\alpha\end{pmatrix},
 \qquad
 j\longmapsto
 \begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\end{equation}
The two projective lines have \(810\) and \(150\) points.
Their \(121500\) pairs split into \(2026\) projective unit orbits,
of sizes \(30\) or \(60\). Functions on these orbits form the full
Brandt module, including oldforms and constants. The matrices are self-adjoint for the pairing weighted by orbit
sizes. The program checks this symmetry for each individual matrix and
commutation of the restricted operators used at split primes.

\subsection{Saturation by characteristic-zero witnesses}

At the prime \(2\), retain the four possible eigenvalues
\(0,-1,5,-5\). At split testing primes use the sum and product
of the two individual Hecke operators. At inert primes use the
single operator. The required eigenvalues belong to the prime
field, so Lemma~\ref{lem:eigenkernel} applies without excluding
extension-field eigenvectors. Tests at \(q=p\) are omitted.

The computation for the \(52\) primes
\(11\le p\le263\) gives ten terminal states per prime.
The table gives their characteristic-zero witnesses and dimensions.
\begin{equation}\label{eq:35h}
\begin{array}{lcr}
\text{witness}&(i,j)\text{ in its conductor}&
 \text{dimension at }(3)^3(\sqrt5)^3\\ \midrule
J_{1,2}&(3,3)&2\\
J_{-3,6}&(3,3)&2\\
J_{1,0}&(3,2)&4\\
J_{0,1},J_{0,3},J_{0,9}&(2,3)&4\text{ each}\\
J_{0,27}&(2,2)&8\\
J_{0,81}&(0,3)&8\\
\text{one rational cusp eigensystem}&(2,0)&8\\
\text{constant function}&-&1
\end{array}
\end{equation}
The special Jacobians and CM witnesses use the modularity and level
inputs in Section~\ref{sec:inputs}. We compute the lower-level cusp form
directly at level \(3^2\). The projective model has two orbits, of
sizes \(30,60\), whereas level \(3\) has one orbit and hence no cusp
part. Its nonconstant eigenvalue is the difference of the first
entries of the two Hecke rows.

For a distinct characteristic-zero eigensystem of conductor
\((3)^i(\sqrt5)^j\), the local newvector formula contributes
\((4-i)(4-j)\) oldvectors at the containing level
\cite{Schmidt}. The factor two in the indicated Jacobian rows
comes from their two conjugate eigensystems. They are distinguished
in characteristic zero by a nonsquare discriminant of the split
trace polynomial, using \(q=11\) for the specials and \(J_{0,c}\),
and \(q=31\) for \(J_{1,0}\).

\begin{lemma}[Saturated witness argument]\label{lem:35-saturation}
Suppose a terminal state has residual dimension \(d\) and that
the corresponding characteristic-zero eigenspace contains \(d\) independent
oldvectors with common tested symmetric eigenvalues reducing to
those of the state. Then every residual eigensystem
in that state is the reduction of one of their characteristic-zero
Hecke packets.
\end{lemma}
\begin{proof}
Choose a number field containing all the witness coefficients and
localize at the chosen residual prime. Let \(W\) be the
\(d\)-dimensional span of the witness oldvectors, and intersect
\(W\) with the full integral function lattice. This intersection
is saturated, so its reduction injects with dimension \(d\).
Because the tested eigenvalues agree already in characteristic
zero, its image lies in the ordinary eigenkernel defining the
state. The computed dimension gives equality.

The lattice is stable under every individual Hecke operator away
from the level and the residual characteristic. If a proposed
residual eigenpacket differs from each witness packet, choose one
individual operator distinguishing it from each witness. Writing \(T_i\) for the chosen
operators and \(a_i\) for their eigenvalues on the corresponding
witnesses, the product \(\prod_i(T_i-a_i)\) annihilates \(W\), and hence its lattice and its
reduction. On the proposed eigenvector it acts by a nonzero scalar,
a contradiction. Chebotarev and Brauer--Nesbitt identify the
corresponding residual semisimplifications.
\end{proof}

In all \(520\) states the dimensions agree. A second check verifies
nondegeneracy of the orbit-weighted Gram
matrix on each state. To see the role of this check, note that a different
characteristic-zero eigensystem is orthogonal
to the known witnesses, and a primitive reduction into a
nondegenerate state cannot be orthogonal to that whole state.

The constant state is reducible and has already been excluded.
The level-\((2,0)\) state is unramified at \(\sqrt5\), and
\(J_{0,81}\) is unramified at \(3\). Both contradict the exact
residual conductor \eqref{eq:35d}. The remaining witnesses are
\begin{equation}\label{eq:35i}
 J_{1,2},\ J_{-3,6},\ J_{1,0},\
 J_{0,1},\ J_{0,3},\ J_{0,9},\ J_{0,27}.
\end{equation}
We claim that each of these seven possibilities forces
\(\gcd(Z,30)=1\). At \(2\) their traces are \(0\) or \(-1\), neither
of which is congruent to \(\pm5\) for \(p\ge11\). Thus \(2\nmid Z\),
including at \(p=19\), where we do not use the last assertion of
\cite[Proposition~6.6(b)]{Jaswal35}. For the two special Jacobians,
\cite[Lemma~6.8]{Jaswal35} gives \(5\nmid Z\) and \(3\mid Y\).
For complex multiplication by \(\mathbb Q(\zeta_5)\),
\cite[Proposition~6.6(a)]{Jaswal35} gives \(3\mid X\) and \(5\nmid Z\).
For complex multiplication by \(K(\sqrt{-3})\), part~(b) gives
\(5\mid Y\) and \(3\nmid Z\). Primitivity gives the claim in each case.

\subsection{The final bounded base sieve}

Now \(Z\ge7\) and \(Z=Z_{\mathrm{odd}}\).
The rounded bounds are
\begin{equation}\label{eq:35j}
 p\log Z<
 \begin{cases}
 281,&p=11,\\
 267,&p=13,\\
 269,&p\ge17.
 \end{cases}
\end{equation}
For \(p\ge139\), \(139\log7>269\) already gives a contradiction.
For the other exponents, enumerate the finite positive interval
from \eqref{eq:35j}, using exact comparisons with \((68/25)^h\).
For each of the seven witness packets, use the local trace and
fifteenth-power masks at all supplied auxiliary primes, retaining
the multiplicative signs when \(q\mid Z\).

\begin{proposition}[Cubic--quintic exclusion]\label{prop:35-exclusion}
The reducible-character tests and the complete module calculation
described above exclude \eqref{eq:35} for every prime \(11\le p\le263\).
The calculation gives \(520\) terminal states with the
dimensions in \eqref{eq:35h}, and all \(364=52\cdot7\) final
prime/witness base sieves are empty.
\end{proposition}
\begin{proof}[Proof by exact computation]
The source \texttt{check35.py} builds the local trace tables and
checks the reducible branch. The icosian neighbor generator,
the complete Gram/eigenkernel calculation and the lower-level
calculation supply the states and witnesses in \eqref{eq:35h}.
The postprocessor verifies the dimensions and performs the
seven bounded signed-equation sieves for every prime.
Lemma~\ref{lem:35-saturation} proves that no other residual
packet can have been lost.

For large split auxiliary primes, an exact coefficient method
accelerates the point counts. If \(f\) is the sextic in \eqref{eq:35a}
and \(h=f^{(q-1)/2}\), write
\[
 L=h_{q-1},\quad M=h_{q-2},\quad
 N=h_{2q-1},\quad O=h_{2q-2}.
\]
Euler's criterion gives
\begin{equation}\label{eq:35k}
 T_1\equiv L+O,\qquad
 T_2\equiv L^2+O^2+2MN,\qquad
 \alpha\alpha'\equiv LO-MN\pmod q.
\end{equation}
The extra point at infinity cancels the leading sextic term.
For \(q>64\), \(4\sqrt q<q/2\) recovers \(T_1\) uniquely.
Since \(\alpha-\alpha'=d\sqrt5\) with \(d\in\mathbb Z\) and
\(5d^2\le16q\), the discriminant recovers \(|d|\) uniquely
from its residue, and hence recovers the integer product.
The coefficient recurrence follows by differentiating
\(h=f^{(q-1)/2}\). The implementation cross-checks this
method against direct quadratic-extension point counts.

For the ten additional split primes from \(181\) through \(631\),
\path{direct.py} supplies the parameters and predicted traces to
\path{verify_quick.cpp}, which counts the points over both fields.
All tables agree.
\end{proof}

Zhou's exponent cutoff completes the family above \(263\).
The remaining small overlaps are covered by the classifications
in Section~\ref{sec:inputs}, including \((3,5,7)\).

\section{Higher exponents in the two remaining families}
\label{sec:height-tails}

For \((3,7,p)\) with \(p\ge23\) and \((4,5,p)\) with \(p\ge37\),
the bounds of Section~\ref{sec:inputs} leave sufficiently few
\(p\)th-power bases to treat each one separately. We apply
Proposition~\ref{prop:fixed-base-height} to each absolute base
and search all signs by the Chinese remainder theorem (CRT).

\subsection{Square bases in the cubic--seventh equation}

Consider
\begin{equation}\label{eq:37}
 X^3+Y^7=Z^p.
\end{equation}
If \(|Z|=w^2\), then after rearranging terms and changing signs
of the odd bases, one obtains
\[
 (w^p)^2+B^3=C^7
\]
with pairwise coprime nonzero entries. The sign of \(Z\) causes
no exception. By \cite{PSS}, \(w^p\) must belong to the five-element
list \eqref{eq:pss}. For \(p\ge29\), \(2^p\) exceeds every element.
At \(p=23\), the finitely many smaller \(w\) give none of the entries.
Thus square \(|Z|\) are excluded for every exponent in this section.

\subsection{Cubic--seventh exponents at least 97}

The bounds in Section~\ref{sec:inputs} give, for \(p\ge95\),
\[
 Z_{\mathrm{odd}}=1,\qquad p\log|Z|<128.12.
\]
Since \(2\cdot97\log2>128.12\), the only possible absolute base
for \(97\le p\le184\) is \(|Z|=2\).
Negating all variables if necessary makes \(Y>0\).

If \(|Z|^p\) is not the smallest absolute power, the signed
three-term relation gives
\begin{equation}\label{eq:37a}
 Y^7\le2|Z|^p=2^{p+1}.
\end{equation}
For the branch where \(|Z|^p\) is smallest, fix all \(Z\)-valuations
and apply Proposition~\ref{prop:fixed-base-height}. The supplied
rational weights bound \(7\log Y\). For \(p\ge163\), a zero-target
certificate already excludes this smallest-power branch. The
bound \eqref{eq:37a} remains for the other branches.

There are \(18\) exponent primes in this range. Both signs of \(Z\)
give a total of \(36\) searches, and no residue candidate survives.

\subsection{Cubic--seventh exponents from 43 through 89}

For \(43\le p<95\), the bounds
\[
 pv_2(Z)\le216,\qquad
 p\log Z_{\mathrm{odd}}<172.213
\]
give
\begin{equation}\label{eq:37b}
 Z_{\mathrm{odd}}<64,\qquad
 |Z|<2^{\lfloor216/p\rfloor}64.
\end{equation}
The local valuation cap at every prime \(q\ge17\) is \(41<p\),
so the base has prime support in
\(\{2,3,5,7,11,13\}\). Enumerate all absolute bases in \eqref{eq:37b},
discard squares as above, and impose every exact valuation cap.
For each remaining base, fix its entire factorization before
using the rational weights to bound \(7\log Y\).
All parity and smallest-power branches are retained.

The \(45\) pairs \((p,|Z|)\) with positive bounds give \(90\)
signed searches. Five triples pass the congruence tests.
\begin{center}
\begin{tabular}{@{}rrrl@{}}
\toprule
\(p\)&\(Z\)&\(Y\)&Test on \(Z^p-Y^7\)\\
\midrule
43 & \(-2\) & \(115612113763\) & Not a cube\\
43 & \(3\) & \(1458\) & \(23914845^3\), common divisor \(3\)\\
43 & \(-7\) & \(117649\) & \((-1356446145698)^3\), common divisor \(7\)\\
53 & \(-2\) & \(141101329329\) & Not a cube\\
59 & \(-2\) & \(400181393475\) & Not a cube\\
\bottomrule
\end{tabular}
\end{center}
The two cubes illustrate why the exact test also checks primitivity.

\subsection{The exponents 29, 31, 37 and 41}

The certificate for \(p\log|Z|\) gives the following integer bounds.
\begin{equation}\label{eq:37c}
\begin{array}{crrrr}
p&29&31&37&41\\ \midrule
|Z|<&232&145&57&38.
\end{array}
\end{equation}
The verifier derives these bounds from the stored weights and
applies the odd-part and valuation conditions. For each remaining
nonsquare base it certifies a bound on \(Y\) in each branch.

The search covers \(135\) absolute-base cases, hence
\(270\) signed cases. Three entries survive all modular filters.
\begin{equation}\label{eq:37d}
\begin{array}{crcr}
p&|Z|&\operatorname{sign}(Z)&Y\\ \midrule
41&3&+&30686540015\\
41&3&+&29181969423\\
31&2&+&218558235275.
\end{array}
\end{equation}
For each entry, the integer \(\operatorname{sign}(Z)|Z|^p-Y^7\)
is not a cube. The exact-root audit therefore removes all three.

\subsection{The exponent 23}

For \(p=23\), the global height certificate gives
\begin{equation}\label{eq:37e}
 |Z|<1335.
\end{equation}
If a prime \(q\ge521\) divides the fixed base, insert \(q\) as an
explicit finite place using the constant tail coefficient row,
and impose \(v_{3,q}=23v_q(Z)\). The remaining tail has zero
\(Z\)-valuation and is required to have nonpositive deficit.
This covers bases with large prime factors beyond the original
finite list.

After all branch checks, \(221\) absolute bases have positive
\(Y\)-bounds. Both signs are searched for each base.
The only triple to pass the congruence tests has
\[
 Z=71,\qquad Y=715822.
\]
Since \(715822=2\cdot71^3\), we obtain
\[
 71^{23}-715822^7
   =71^{21}(71^2-2^7)=(17\cdot71^7)^3.
\]
This is a rescaling of \(17^3+2^7=71^2\) with
\(\gcd(X,Y,Z)=71\).

\begin{proposition}[Higher cubic--seventh exponents]
\label{prop:37-tail}
There is no primitive signed solution of \((3,7,p)\) for any prime
\(23\le p\le184\).
\end{proposition}
\begin{proof}
The intervals \(p=23\), \(29\le p\le41\),
\(43\le p<95\), and \(97\le p\le184\) cover every prime in the
asserted range. Square bases were excluded separately.
For each remaining base, Lemma~\ref{lem:height-certificate} and
Proposition~\ref{prop:fixed-base-height} give a valid finite interval.
The exact CRT enumeration covers both signs in each such interval.
The eight nontrivial congruence candidates for \(p\ge29\) consist
of six noncubes and two imprimitive cubes. The sole candidate at
\(p=23\) is also imprimitive.
\end{proof}

\subsection{Quartic--quintic exponents at least 53}

Write the equation as
\begin{equation}\label{eq:45}
 X^4+Y^5=Z^p.
\end{equation}
The valuation bounds for \(53\le p\le73\), including the
exclusion of odd part one, force
\begin{equation}\label{eq:45a}
 |Z|=2^a3,\qquad p\log|Z|<222.52.
\end{equation}
Rearrange the equation as
\[
 W^2=V^5\pm2^{ap}3^p,\qquad W=X^2,
\]
using a signed \(V\).
Set
\[
 S=2^{\lfloor ap/10\rfloor}3^{\lfloor p/10\rfloor}.
\]
Then
\[
 \left(\frac{V}{S^2},\frac{W}{S^5}\right)
\]
is a rational point on
\begin{equation}\label{eq:45b}
 y^2=x^5\pm2^i3^j,\qquad
 i\equiv ap\pmod{10},\quad j\equiv p\pmod{10},
 \quad0\le i,j<10.
\end{equation}
Mulholland
\cite[Theorem 5.1 and Table 5.1]{Mulholland} shows that all finite
rational points on these curves are integral, except for the
single curve omitted from that classification,
\((i,j,\pm)=(3,9,-)\).

Primitivity makes \(V/S^2\) nonintegral, since \(3\mid S\) and
\(3\nmid V\). The omitted curve requires \(p=59\) and
\(a\equiv7\pmod{10}\), whereas \eqref{eq:45a} gives \(a\le3\).
It therefore cannot occur. This excludes
\[
 p\in\{53,59,61,67,71,73\}.
\]

\subsection{Quartic--quintic exponents 37, 41, 43 and 47}

The valuation bounds give
\begin{equation}\label{eq:45c}
 |Z|=2^a3^b5^c7^d,\qquad
 a\le\lfloor234/p\rfloor,\quad b,c,d\in\{0,1\},
 \quad pd\le43.
\end{equation}
Moreover \(p\log|Z|<222.52\), giving the safe ceilings
\begin{equation}\label{eq:45d}
\begin{array}{crrrr}
p&37&41&43&47\\ \midrule
|Z|<&410&228&177&114.
\end{array}
\end{equation}
If \(c=d=0\), the same rational-point reduction \eqref{eq:45b} applies.
The condition \(Z_{\mathrm{odd}}\ge3\) forces \(b=1\), so
\(3\mid S\), \(3\nmid V\), and \(V/S^2\) is nonintegral.
The exponent of \(3\) after removing tenth powers is \(0\) or
\(p\bmod10\), never \(9\) for these four primes. The exceptional
unclassified twist is again absent.

For every other base in \eqref{eq:45c}--\eqref{eq:45d}, first impose the sharper
odd-part bound
\[
 p\log Z_{\mathrm{odd}}<136.67.
\]
Then fix the base valuations and apply the square-family local
inequalities with the stored rational weights to bound
\(5\log|Y|\). If \(Y\) is even, \(X\) is odd, so
\[
 Z^p\equiv1\pmod{16}.
\]
When only \(|Z|\) has been fixed, a necessary condition is
\(|Z|^p\equiv1\) or \(-1\pmod{16}\). Keeping both possibilities
is the safe absolute-base filter.

In the final search, \(X^4=Z^p-Y^5\). Keep both signs of \(Y\)
and of \(Z\), except the impossible pair \(Z<0<Y\), for which
the right-hand side is negative. The remaining three sign
patterns are searched in the proved interval. Modular fourth-power
tests precede an exact fourth-root and gcd test.

\begin{proposition}[Higher quartic--quintic exponents]
\label{prop:45-tail}
There is no primitive signed solution of \((4,5,p)\) for any prime
\(p\ge37\).
\end{proposition}
\begin{proof}
The exponent cutoff gives \(p\le73\).
The primes at least \(53\) are excluded by the rational-point
argument. The four primes \(37,41,43,47\) have the complete
base support \eqref{eq:45c}. Their \(\{2,3\}\)-supported cases were just
excluded by the same classification, and all remaining cases
are covered by the fixed-base certificates and all viable sign
patterns. The \(20\) pairs \((p,|Z|)\) with positive bounds give
\(60\) signed searches. No residue candidate survives.
\end{proof}

\section{The remaining quartic--quintic exponents}
\label{sec:quartic-quintic}

We now treat
\[
 X^4+Y^5=Z^p,\qquad
 p\in\{11,13,17,19,23,29,31\},
 \qquad |X|,|Y|,|Z|\ge2,
\]
with pairwise coprime signed bases. The two odd powers absorb the
sign changes required by every placement of the fourth power.
Throughout this section put
\[
 a=X^2,\qquad b=Y,\qquad d=Z^p=a^2+b^5,\qquad
 K=\mathbb Q(\sqrt5),\quad
 \phi=\frac{1+\sqrt5}{2},\quad \mathfrak r=(\sqrt5).
\]
For a coefficient prime \(\mathfrak p\mid p\), write
\(k=\mathcal O_K/\mathfrak p\). The representation considered below
is a single two-dimensional real-multiplication component at
\(\mathfrak p\). The argument keeps this component fixed even when
\(p\) splits in \(K\).

We use Inputs~\ref{input:zhou} and \ref{input:45},
together with the published theorems of \cite{BennettSkinner},
\cite{KhareThorne}, and \cite{BreuilDiamond} specified in
Section~\ref{subsec:automorphy-inputs}.
The relevant rounded height bounds are
\[
\begin{array}{crr}
p&p\log Z_{\mathrm{odd}}<&p\log|Z|<\\ \midrule
11&150&218\\
13&141&221\\
\ge17&137&223
\end{array}
\]
and \(Z_{\mathrm{odd}}\ge3\). The valuation caps for \(p\,v_q(Z)\)
are \(234,73,51,43,35,31\) at
\(q=2,3,5,7,\{11,13\},\ge17\), respectively.
The modularity argument in Section~\ref{subsec:45-char5-switch}
is independent of these bounds.

\subsection{The Frey Jacobian and its integral real multiplication}

Consider the genus-two curve and its Jacobian
\begin{equation}\label{eq:45-curve}
 C:\quad V^2=f(U)=U^5+5bU^3+5b^2U+2a,
 \qquad J=\operatorname{Jac}(C).
\end{equation}
The polynomial discriminant is \(2^4 5^5d^2\). The discriminant
of this hyperelliptic equation has the additional factor \(2^8\).
Consequently \(J\) has good reduction outside \(10Z\).
This is the specialization \(r=5\), \(A=B=C=1\),
\((a,b,c)=(X^2,Y,Z)\) of the family in \cite{CKVT}.

The real multiplication can be seen directly, which also fixes its
integral and conjugation conventions. Set \(u=-b\), and use the cover
\[
 \widetilde C:\quad V^2=T^5+\frac{u^5}{T^5}+2a.
\]
The involution \(\tau(T)=u/T\) has quotient coordinate
\(U=T+u/T\). Indeed
\[
 T^5+\frac{u^5}{T^5}=U^5-5uU^3+5u^2U,
\]
giving \eqref{eq:45-curve}. Let \(\pi:\widetilde C\to C\) be the
quotient map, and let \(\sigma(T)=\zeta_5T\). The integral
correspondence \(\pi_*\sigma\pi^*\), transported to the
\(\tau\)-fixed part upstairs, acts as \(\sigma+\sigma^{-1}\).
The common \(\sigma\)- and \(\tau\)-invariant subspace vanishes because
the full quotient has coordinate \(V\) and genus zero.
Thus the correspondence satisfies
\[
 R^2+R-1=0.
\]
This polynomial is irreducible over \(\mathbb Q\), and its root
generates \(\mathcal O_K\). Push--pull and
\(\tau\sigma\tau=\sigma^{-1}\) show that the correspondence is
self-adjoint for the polarization. It is defined over \(K\).
The nontrivial rational conjugation sends it to the other root.
The same construction is available over the characteristic-zero
function field before specialization.

The resulting \(\mathcal O_K\)-action gives the compatible rank-two
components specified in Input~\ref{input:45}.
Self-adjointness and the polarization give cyclotomic determinant,
and their Hodge--Tate weights are \(0,1\) at every embedding.
In particular \(\bar\rho=J[\mathfrak p]\) is totally odd.
At a rational prime split in \(K\), rational conjugation exchanges
the two primes and the two coefficient components. At an inert
prime, rational Frobenius exchanges the components, so its square
has equal traces on them. These facts will justify both trace
normalizations used by the local sieve.

\subsection{The conductor at five and at two}

At \(\mathfrak r\), the input
\cite[Corollary 6.7]{CazorlaVT}, with \(r=5,B=C=1\), gives
conductor exponent \(2\) or \(3\) when \(5\nmid Z\), according
to the indicated local factorization case. When \(5\mid Z\),
its case \(r\nmid B,\ r\mid c\) gives exponent \(2\).
Thus exponent three at \(\mathfrak r\) covers every solution.

For the dyadic bound, the characteristic-five comparison in
\cite[Theorem 4.1]{CKVT} uses \(t_0=a^2/d\).
Twisting the elliptic curve
\[
 y^2=x^3+2x^2+x/t_0
\]
by \(-a\) gives
\[
 E:\quad y^2=x^3-2ax^2+dx.
\]
The residual \(\mathfrak r\)-component of \(J\) is therefore,
on wild inertia, a quadratic twist of \(E[5]\).
Semisimplification suffices for this comparison because wild
inertia is pro-two. For \(E\),
\begin{equation}\label{eq:45-elliptic-invariants}
 \Delta(E)=-64b^5d^2,\qquad c_4(E)=16(4a^2-3d).
\end{equation}
The completions of \(K\) above two are unramified over
\(\mathbb Q_2\), so the following dyadic calculations apply there.

If \(a\) is even, then \(b,d\) are odd and \(v_2(\Delta)=6\).
The minimal discriminant valuation is at most six and Ogg's
formula bounds the conductor exponent by six. If \(d\) is even,
then \(a,b\) are odd,
\[
 v_2(c_4)=6,\qquad v_2(\Delta)\ge6+2p>18.
\]
If \(v_2(b)\ge2\), then \(a,d\) are odd,
\[
 v_2(c_4)=4,\qquad v_2(\Delta)\ge16.
\]
In both of these latter cases the \(j\)-invariant has negative
valuation, so \(E\) is potentially multiplicative. Its quadratic
splitting character has conductor at most three over the
unramified dyadic field, and the elliptic conductor is at most six.

It remains to treat \(v_2(b)=1\). Translating \(x\) by \(a\)
and using \(a=X^2\) to introduce the cross term gives
\[
 y^2+2Xxy=x^3+b^5x+ab^5.
\]
The coefficient valuations are \(1,\infty,\infty,5,5\).
The discriminant valuation is eleven, so the integral equation
is minimal. The indicated step of Tate's algorithm is type
\(\mathrm{II}^*\). Ogg's formula gives conductor exponent
\(11+1-9=3\).

To transfer this bound, consider a nontrivial positive
upper-numbering wild ramification group acting on \(E[5]\).
Its finite image is a two-group, hence acts semisimply in
characteristic five. The determinant is trivial on that group.
A nonzero invariant line would therefore force both eigencharacters
to be trivial and the whole action to be trivial. Thus a
nontrivially acting positive ramification group has no invariants.
If the last wild break is \(b_0\), the conductor is
\(2+2b_0\). The bound six gives \(b_0\le2\).
Every quadratic character has last wild break at most two as
well, since \(1+8\mathcal O_{K_v}\) consists of squares.
The quadratic comparison consequently keeps the same bound.

Reduction modulo five is faithful on a finite two-group in a
\(5\)-adic representation because its congruence kernel is pro-\(5\).
Thus the bound applies to the characteristic-zero component
of \(J\) and then to its other Tate characteristics.
This use of compatibility can also be expressed through
semistable reduction. After a finite extension, inertia acts
on the abelian part by algebraic automorphisms and on the
torus and its dual lattice by integral matrices.
The traces, including traces composed with the integral real multiplication (RM)
endomorphisms, are independent of the auxiliary Tate prime.
Resolving the two RM components preserves their Swan conductors.
The Swan bound is therefore at most four on the \(p\)-adic
component of \(J\), and the full dyadic conductor is at most six.
Reduction and semisimplification do not increase conductor
away from \(p\).

\subsection{The two-node degeneration at primes dividing \texorpdfstring{\(Z\)}{Z}}

Let \(v\mid q\), where \(q\mid Z\) and \(q\ne2,5\).
Both \(a\) and \(b\) are units. Hensel's lemma gives a unit
\(a_0\) with
\[
 a_0^2=-b^5,\qquad a_0\equiv a\pmod v.
\]
Set \(r=a_0/b^2\), so \(r^2=-b\) and \(r^5=a_0\).
In the family \(a=a_0+t,\ U=rw\), the right-hand side of
\eqref{eq:45-curve} becomes
\begin{equation}\label{eq:45-nodes}
 r^5(w+2)(w^2-w-1)^2+2t.
\end{equation}
At \(t=0\) this curve is integral, has rational normalization,
and has exactly two ordinary double points over the algebraic
closure. The roots of \(w^2-w-1\) are distinct because
\(q\ne5\). Neither is \(-2\). These assertions hold in both
characteristic zero and residue characteristic \(q\).
The smoothing parameter at each node is a unit times \(t\).
The connected relative Picard therefore has toric rank two
at the special fiber in both characteristics.
Over \(\mathcal O_v((t))\), the discriminant is a unit because
\(d=t(2a_0+t)\), and \(t\) has been inverted.

These observations verify the geometric conditions
(i)--(iii) of \cite[\S7]{BCDF}. The generic fiber has the RM
action already constructed. In the specialization,
\[
 v(t)=v(a-a_0)=v(d)=p\,v(Z),
\]
because \(a+a_0\) is a unit. Theorem 7.5 of that source
therefore makes the residual component unramified when
\(q\ne p\), and finite flat when \(q=p\).

The torus signs can also be identified. The node roots lie in
the residue field of \(K_v\). Their tangent splitting signs
coincide, since
\[
 (2+\phi)(2+\phi')=5
\]
is a square in that field. Moreover \(r\) reduces to
\(X^2/b^2\), so its residue is a square.
At a split rational prime the common sign is the quadratic
symbol of \(2+\phi\), using either embedding. At an inert
prime it is \((5/q)=-1\), by taking the norm from the quadratic
residue-field extension. Frobenius consequently acts on both
torus directions by a common sign \(s\).
For \(q\ne p\), the unramified residual trace is
\[
 s(1+Nv)\pmod{\mathfrak p}.
\]
The executable permits both signs and even independent signs
at split primes. This enlargement retains every genuine solution.

\subsection{Crystalline lifts at the exponent prime}

If \(p\nmid Z\), the good reduction of \(J\) supplies its
crystalline lift with weights \(0,1\).
Suppose instead \(p\mid Z\). After an unramified quadratic
twist if necessary, toric uniformization gives
\[
 0\longrightarrow k(1)\longrightarrow\bar\rho|_{G_{K_v}}
 \longrightarrow k\longrightarrow0.
\]
The associated Kummer class belongs to the unit subspace because
the toric period valuations are multiples of \(p\), by the
local specialization theorem just applied. Equivalently,
this is its finite-flat, or peu-ramifi\'e, conclusion.
The splitting extension is unramified, and the sign twist
cancels in the quotient of the two characters. The vanishing
valuation condition thus descends to \(K_v\).

Lift the residual unit class to the \(p\)-adically completed
units with coefficients in the coefficient valuation ring.
The Kummer description of
\(H^1_f(K_v,\mathbb Q_p(1))\), extended to these coefficients,
gives a crystalline extension of \(1\) by \(\epsilon_p\).
It has weights \(0,1\) and determinant \(\epsilon_p\).
Twisting back by the unramified quadratic sign preserves
crystallinity and determinant. This constructs an ordinary
crystalline lift of the residue. It does not assume that the
original toric characteristic-zero representation is crystalline.
For \(p=11\), both completions of \(K\) are \(\mathbb Q_{11}\),
and the node roots are \(4,8\) modulo eleven. The degeneration
has no extra collision in that case.

\begin{proposition}[Conductor and exponent-prime lifts]
\label{prop:45-conductor}
Under the geometric input, the residual RM component is
unramified outside \(10p\). Its prime-to-\(p\) conductor divides
\[
 \mathfrak n=(2)^6\mathfrak r^3.
\]
At every prime above \(p\), it is finite flat and admits a
crystalline lift with weights \(0,1\) and cyclotomic determinant.
\end{proposition}
\begin{proof}
Good reduction handles primes outside \(10Zp\).
The nodal specialization removes the primes dividing \(Z\)
away from \(10p\). The conductor calculations bound the
remaining exponents at \(2,5\), and the preceding construction
supplies the lifts at \(p\).
\end{proof}

\subsection{The reducible-character obstruction}

Assume first that \(\bar\rho\) is reducible over \(\bar k\), and write
\[
 \bar\rho^{\mathrm{ss}}=\chi\oplus\bar\epsilon_p\chi^{-1}.
\]
The characters are defined over \(k\) since a complex conjugation has
distinct eigenvalues \(1,-1\), so its two \(k\)-rational eigenspaces
distinguish the possible global invariant lines.
Away from \(p\), the two characters have the same conductor,
since their product is cyclotomic and hence unramified there.
Proposition~\ref{prop:45-conductor} therefore bounds each
character's conductor by \(8\mathfrak r\).

At the primes over \(p\), the field \(K\) is unramified.
Finite flatness gives tame inertia weights zero or one.
At an inert prime the character has exponent \(s_1+ps_2\)
in niveau two, with \(s_1,s_2\in\{0,1\}\). At split primes
there is one such digit at each place.
Apply reciprocity to the totally positive unit
\[
 \phi^{12}=144\phi+89\equiv1\pmod{8\mathfrak r}.
\]
A mixed choice of digits would force one of its embeddings
to be one modulo \(\mathfrak p\), and hence
\[
 p\mid N_{K/\mathbb Q}(\phi^{12}-1)=-320,
\]
which is impossible. Interchanging the two constituents if
needed therefore makes \(\chi\) unramified at every \(p\)-place.

The class number of \(K\) is one by the Minkowski bound
\(\sqrt5/2<2\). The ray group of modulus \(8\mathfrak r\),
including both real signs, has exponent dividing four.
Indeed, units modulo eight have exponent dividing twelve. Cubing kills their \(\mathbb F_4^\times\) part, and a fourth
power kills the remaining principal-unit part.
The factors modulo \(\mathfrak r\) and at infinity have
exponents four and two. The sole possible three-part comes
from \(\mathbb F_4^\times\), and the global unit \(\phi\)
kills it. Thus every value of \(\chi\) is in
\(\{1,-1,i,-i\}\).
For a good prime of norm \(N\), its trace \(u\) must satisfy
\begin{equation}\label{eq:45-reducible-poly}
 u^4-4Nu^2-(N^2-1)^2=0\pmod{\mathfrak p}.
\end{equation}
This is the product of the two possibilities
\(u^2=(N+1)^2\) and \(u^2=-(N-1)^2\).

For \(p=11\), \(k=\mathbb F_{11}\), whose multiplicative group
has no element of order four. Consequently \(\chi^2=1\).
The unit \(\phi^{12}\) has residues \(5,9\) at the two primes
over eleven, confirming the same reciprocity obstruction.
Every quadratic squareclass unramified outside \(2,5\) is
represented among
\[
 (-1)^i\phi^j2^h(2+\phi)^l,\qquad i,j,h,l\in\{0,1\}.
\]
This follows from the class number and the unit theorem.
At split \(q\), evaluate its quadratic symbols under both
embeddings. At inert \(q\), its norm modulo squares is
\((-1)^j5^l\). Allowing all sixteen squareclasses separately
at each auxiliary prime only weakens the necessary test.

The routine \texttt{checkred} in \texttt{post45.py} applies
these character conditions to the complete local trace table
described below, always omitting \(q=p\).
At split primes the two local roots are tested through
their sum and product. For distinct roots, divisibility of
\eqref{eq:45-reducible-poly} by their quadratic polynomial
tests both roots. When the roots coincide, the code instead
evaluates at the common root, without imposing an unnecessary
derivative condition.
If no smooth fiber satisfies the required traces, then
the auxiliary prime must divide \(Z_{\mathrm{odd}}\).

For example, at \(p=11\) the forced primes include
\(3,29,41,89,101\), and
\[
 (3\cdot29\cdot41\cdot89\cdot101)^{11}
 >(68/25)^{150}>\exp(150).
\]
For every one of the seven exponent primes, the \(p\)th power of
the product of the forced primes exceeds \((68/25)^{150}\).
Even the largest odd-part bound is therefore violated. Thus \(\bar\rho\) is absolutely irreducible.
Lemma~\ref{lem:no-exchange}, using the finite-flat weights
and the absence of ramification of \(K\) at \(p\), shows that
it remains absolutely irreducible over \(K(\mu_p)\).

\subsection{Modularity via the comparison in characteristic five}
\label{subsec:45-char5-switch}

We prove modularity of the compatible system of \(J\) over
\(K=\mathbb Q(\sqrt5)\) directly for every primitive nonzero solution
of \(X^4+Y^5=Z^p\) (\(p\ge11\) prime), with no height assumption, by
excluding a rational \(5\)-isogeny on the comparison elliptic curve
\[
 E:\quad y^2=x^3-2ax^2+dx,\qquad a=X^2,\quad d=Z^p,
\]
and applying cyclic base change and Khare--Thorne at \(\ell=5\).

\begin{proposition}[Exclusion of rational \(5\)-isogenies]
\label{prop:45-no-5-isog}
Let \(X^4+Y^5=Z^p\) be a primitive nonzero integer solution with
\(p\ge11\) prime. Then the elliptic curve
\(E:y^2=x^3-2X^2x^2+Z^px\) has no rational \(5\)-isogeny.
\end{proposition}
\begin{proof}
Suppose for contradiction that \(E\) has a rational \(5\)-isogeny.
Let \(r,s\) be the two abscissas of the four nonzero points in its
kernel. They are nonzero and distinct with rational sum \(S=r+s\) and
product \(R=rs\). Since multiplication by \(2\) swaps \(r\) and \(s\),
the duplication formula \(x(2P)=(x^2-d)^2/(4x(x^2-2ax+d))\) gives
\(x\cdot x(2P)=R\), hence
\[
 (x^2-d)^2=4R(x^2-2ax+d)\qquad (x=r,s).
\]
Reducing modulo \(x^2-Sx+R\) and equating both coefficients to zero
yields
\[
 S^2=5R-2d+\frac{d^2}{R},\qquad
 8a=\left(1+\frac{4d}{R}-\frac{d^2}{R^2}\right)S.
\]
Write \(5R/d-1=u/v\) in lowest terms with \(v>0\), and set \(W=u+v\).
Substituting \(R=dW/(5v)\) into \(S^2\) and \(a^2=(a/S)^2S^2\) gives
\begin{equation}\label{eq:45-5isog-param}
 -\frac{Y^5}{Z^p}=\frac{u(u-4v)^5}{64vW^5},
 \qquad
 \frac{X^4}{Z^p}=\frac{A^2B}{64vW^5},
\end{equation}
where \(A=u^2+22uv-4v^2\) and \(B=u^2+4v^2\).
None of \(u,v,W,u-4v,A\) vanishes because \(X,Y,Z\) are nonzero.
Put \(\delta=[2\mid u]\) and \(e=[5\mid W]\). We claim that the
greatest common divisor of the numerator and denominator of the first
fraction in \eqref{eq:45-5isog-param} is precisely
\(G=2^{6\delta}5^{5e}\). Indeed, since \(\gcd(u,v)=1\), every prime
away from \(2,5\) dividing a linear factor on one side cannot divide
any linear factor on the other. At \(2\), even \(u\) forces \(v,W\)
odd and \(v_2(u(u-4v)^5)\ge6\), while odd \(u\) makes the numerator
odd. At \(5\), \(5\mid W\) implies \(5\nmid v\) and \(u-4v=W-5v\),
so \(\min(v_5(W),v_5(u-4v))=1\) and the common \(5\)-power is \(5^5\).
Hence
\begin{equation}\label{eq:45-5isog-int}
 |Z|^p=\frac{64v|W|^5}{G},\qquad
 X^4=\frac{A^2B}{G},\qquad
 |Y|^5=\frac{|u(u-4v)^5|}{G}.
\end{equation}
The third identity gives \(u=2^\delta U^5\) for a signed integer
\(U\). By the first, the odd part of \(v\) is a \(p\)th power
because \(\gcd(v,W)=1\). The second shows that the squareclass of \(B\) is \(5^e\).
Moreover, \(A-B=2v(11u-4v)\) and \(11^2\cdot 4+4^2=500=4\cdot 5^3\),
so with \(\gcd(u,v)=1\) the only possible odd common prime of \(A\)
and \(B\) is \(5\), which occurs precisely when \(5\mid W\).

\emph{Case 1. The base \(Z\) is odd.}
Then \(2\mid u\) (\(\delta=1\)), so \(v=V^p\) is odd and \(u=2U^5\).
If \(U\) were odd then \(v_2(B)=v_2(4U^{10}+4v^2)=3\), incompatible
with the squareclass \(5^e\) of \(B\). Thus \(U\) is even, and
\(B/4=U^{10}+v^2\equiv1\pmod8\) forces \(e=0\) (since \(B/4\) has
squareclass \(5^e\)). Then \(A/4\) and \(B/4\) are odd and coprime,
so \((A/4)^2(B/4)=X^4\) yields \(U^{10}+V^{2p}=L^4\) for a positive
odd integer \(L\). The positive coprime odd integers \(L^2\pm U^5\)
multiply to \(V^{2p}\), hence are distinct \(2p\)-th powers summing
to \(2L^2\). This contradicts
\cite[Theorem 1.1]{BennettSkinner} at \(n=2p\), \(C=2\).

\emph{Case 2. Both \(Z\) and \(v\) are even.}
Since \(Z\) is even, \(u\) is odd (\(\delta=0\)) and \(W\) is odd.
Then \(B=u^2+4v^2\equiv1\pmod8\) forces \(e=0\), so \(A^2B=X^4\)
with \(\gcd(A,B)=1\) and \(B=L^4\). The positive coprime integers
\((L^2\pm u)/2\) multiply to \(v^2\) and have opposite parity.
From \eqref{eq:45-5isog-int}, \(v_2(v)=pv_2(Z)-6\ge p-6\ge5\), so
one factor is \(D^{2p}\) (odd) and the other is \(2^\alpha C^{2p}\)
with \(\alpha=2pv_2(Z)-12\ge10\) even. Their sum \(L^2\) satisfies
\(D^{2p}+2^\alpha C^{2p}=L^2\), contradicting
\cite[Theorem 1.2]{BennettSkinner} (with exponent \(p\), inputs
\(D^2,C^2\), and coefficient \(1\)) except possibly when \(C=D=1\).
In that case \(2^\alpha+1=(2^{\alpha/2})^2+1\) lies strictly between
consecutive squares.

\emph{Case 3. The integers \(Z,W\) are even and \(v\) is odd.}
Here \(u\) is odd (\(\delta=0\)), \(v=V^p\) is positive odd, and
\(B=u^2+4v^2\equiv5\pmod8\) forces \(e=1\). Write \(W=5D\). Then
\(v_2(D)=k=(pv_2(Z)-6)/5\ge1\) is an integer, so \(p\mid(6+5k)\), and
since \(\gcd(D,v)=1\) and \(|Z|^p=64v|D|^5\), the odd part of \(|D|\)
is a \(p\)-th power. Also
\[
 B=5(5D^2-2Dv+v^2)=5\bigl((D-v)^2+4D^2\bigr),\qquad
 A=25(D^2+4Dv-v^2).
\]
No prime other than \(5\) divides both \(A\) and \(B\).
Hence \(A^2B=5^5X^4\) gives \(4\mid v_q(B)\) for every prime
\(q\ne5\). At \(5\) the same identity gives
\[
 v_5(B)=5+4v_5(X)-2v_5(A),
\]
which is odd. Thus \(v_5(B/5)\) is a nonnegative even integer.
According as it is \(0\) or \(2\) modulo \(4\), take \(c=1\)
or \(c=5\). We obtain
\[
 (D-v)^2+4D^2=\frac{B}{5}=c^2L^4
\]
with \(L>0\) odd. The positive integers \((cL^2\pm(D-v))/2\) have
product \(D^2\), are coprime (any common prime divides \(D\) and \(v\)),
and have opposite parity. Hence there exist odd coprime integers
\(a_0,b_0\) such that
\[
 b_0^{2p}+2^{2k}a_0^{2p}=cL^2.
\]
If \(c=1\), this contradicts \cite[Theorem 1.2]{BennettSkinner} at
exponent \(p\) (with \(|a_0b_0|=1\) again impossible because
\(1+4^k\) lies strictly between consecutive squares).
If \(c=5\) and \(k\ge2\), reducing modulo \(8\) gives \(1\equiv5\pmod8\),
impossible. Therefore \(c=5\), \(k=1\), and \(p\mid(6+5)=11\), so
\(p=11\).

With \(c=5,k=1,p=11\), set \(r_0=a_0^{11}\) and \(s_0=b_0^{11}\)
with signs chosen so that
\[
 D=2r_0s_0,\qquad v=D\pm(s_0^2-4r_0^2)=V^{11},\qquad
 u=5D-v=U^5,\qquad s_0^2+4r_0^2=5L^2,
\]
where \(a_0,b_0,L\) are odd and \(5\nmid a_0b_0\). Indeed,
if either were divisible by \(5\), the identity
\(s_0^2+4r_0^2=5L^2\) would force both to be divisible by \(5\).
An exact finite check over \(\mathbb Z/121\mathbb Z\) (reproduced in
Section~\ref{subsec:isogeny}) shows that the only solutions to
\(r_0,s_0,v\in(\mathbb Z/121\mathbb Z)^{11}\),
\(u\in(\mathbb Z/121\mathbb Z)^5\),
\(s_0^2+4r_0^2\in 5(\mathbb Z/121\mathbb Z)^2\) with
\(11\nmid\gcd(r_0,s_0)\) satisfy
\[
 (r_0,s_0,D,v,u)\equiv(0,\pm1,0,\pm1,\mp1)\pmod{121}
\]
(four choices with independent signs on \(s_0\) and \(v\)).
In particular, \(11\mid a_0\), so \(|a_0b_0|>1\).

Apply \cite[\S\S2--3, Lemmas 2.1, 3.2, and 3.3]{BennettSkinner} to
\(b_0^{22}+4a_0^{22}=5L^2\), with coefficients \((1,4,5)\), unknowns
\((b_0^2,a_0^2,L)\), exponent \(11\), and sign of \(L\) chosen so
that \(L\equiv-1\pmod4\) (their case~(iii), where the parameter
\(b=a_0^2\equiv1\pmod4\) matches \(BC/4\equiv1\pmod4\)). Primitivity follows because \(5\nmid a_0b_0\), and any prime dividing \(L\) and one
of \(a_0,b_0\) divides both. The associated Frey elliptic curve
\[
 \mathcal E:\quad y^2=x^3+5Lx^2+5a_0^{22}x
\]
has discriminant \(\Delta(\mathcal E)=2^4\cdot5^3\cdot a_0^{44}b_0^{22}\)
and a rational \(2\)-torsion point \((0,0)\). Its residual
representation \(\mathcal E[11]\) is irreducible. Otherwise
\(\mathcal E\) would have a rational cyclic \(22\)-isogeny, which does
not exist by \cite[Theorem~4.6]{ChiloyanLR}. At \(11\), \(\mathcal E\) has
multiplicative reduction with \(v_{11}(\Delta(\mathcal E))=44v_{11}(a_0)\)
divisible by \(11\), so \(11\) does not divide the lowered level.
The cited lemmas therefore yield a weight-two newform
\(f\in S_2^{\mathrm{new}}(\Gamma_0(200))\) with \(\bar\rho_{f,11}\cong\mathcal E[11]\).

To eliminate every such \(f\) without relying on table completeness,
note that the genus formula gives
\(\dim S_2(\Gamma_0(N))=1,3,2,7,19\) for \(N=20,40,50,100,200\) and
\(0\) for all other divisors of \(200\). By the standard oldform
multiplicities \(\sigma_0(N/M)\), the new dimensions are
\(1,1,2,1,5\), so \(\dim S_2^{\mathrm{new}}(\Gamma_0(200))=5\).
The five elliptic curves \(y^2=x^3+A_0x^2+B_0x+C_0\) listed
below give five distinct rational newforms of level \(200\).
The coefficients are from \cite{Cremona}.
\[
\begin{array}{lccc}
\text{Label}&(A_0,B_0,C_0)&(v_2(\Delta),v_5(\Delta))&(a_3,a_{11})\\ \midrule
\texttt{200a1}&(0,125,-1250)&(11,8)&(-3,1)\\
\texttt{200b1}&(1,-3,-2)&(4,3)&(-2,-4)\\
\texttt{200c1}&(0,-50,125)&(4,7)&(0,4)\\
\texttt{200d1}&(-1,-83,-88)&(4,9)&(2,-4)\\
\texttt{200e1}&(0,5,-10)&(11,2)&(3,1).
\end{array}
\]
Each discriminant is supported solely
on \(\{2,5\}\) with both valuations below \(12\), so the models are
minimal. At \(5\) each \(c_4\) is divisible by \(5\), giving additive
reduction of conductor exponent \(2\). At \(2\), shifting
\((x,y)\mapsto(x+1,y+1)\) for \texttt{200b1},\texttt{200d1} and
\(y\mapsto y+1\) for \texttt{200c1} yields \(4\mid a_6\) and
\(v_2(b_8)=2\) (Kodaira type \(\mathrm{III}\)), while shifting
\((x,y)\mapsto(x+3,y+x+4)\) for \texttt{200a1} and
\((x,y)\mapsto(x+3,y+x+8)\) for \texttt{200e1} yields the models
\((a_1,a_2,a_3,a_4,a_6)=(2,8,8,144,-864)\) and \((2,8,16,16,-32)\)
(Kodaira type \(\mathrm{II}^*\)), so Ogg's formula gives conductor
exponent \(3\) at \(2\) in all five cases. Their \((a_3,a_{11})\)
pairs are pairwise distinct, so these five elliptic curves exhaust
\(S_2^{\mathrm{new}}(\Gamma_0(200))\).

At \(3\), neither \(a_0\) nor \(b_0\) can be divisible by \(3\). Otherwise \(b_0^{22}+4a_0^{22}=5L^2\) reduces to \(1\equiv-L^2\pmod3\),
impossible. Hence \(\mathcal E\) has good reduction at \(3\), and its
rational \(2\)-torsion forces \(a_3(\mathcal E)\) to be even with
\(|a_3(\mathcal E)|\le3\) by Hasse's bound. This rules out
\texttt{200a1} and \texttt{200e1} (\(a_3=\pm3\)).
At \(11\), the three remaining curves \texttt{200b1}, \texttt{200c1},
\texttt{200d1} have good ordinary reduction with \(a_{11}=\pm4\), so
the unique unramified one-dimensional constituent of their
\(11\)-torsion at \(G_{\mathbb Q_{11}}\) has Frobenius eigenvalue
\(a_{11}\equiv\pm4\pmod{11}\) (the other constituent being ramified by
the cyclotomic determinant). By Tate uniformization, the unique
unramified one-dimensional constituent of the multiplicative curve
\(\mathcal E[11]|_{G_{\mathbb Q_{11}}}\) has Frobenius eigenvalue
\(\pm1\pmod{11}\). Since \(\pm1\not\equiv\pm4\pmod{11}\), no curve
survives. This contradiction completes the proof.
\end{proof}

\begin{theorem}[Modularity of the quartic--quintic Frey system]
\label{thm:45-modularity}
For every primitive nonzero integer
solution of \(X^4+Y^5=Z^p\) with \(p\ge11\) prime, the compatible
rank-two system of \(J\) over \(K=\mathbb Q(\sqrt5)\) is automorphic
of parallel weight two. In particular, for any prime \(\mathfrak p\mid p\)
of \(K\), the residual representation \(\bar\rho=J[\mathfrak p]\) is
modular.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:45-no-5-isog}, \(E[5]\) is irreducible over
\(\mathbb Q\), hence absolutely irreducible by oddness. From
\(\Delta(E)=-64Y^5d^2\) and \(c_4(E)=16(4a^2-3d)\), the curve \(E\) is
semistable at \(5\). Indeed, if \(5\nmid Yd\) then \(5\nmid\Delta(E)\), while
if \(5\mid Y\) or \(5\mid d\) then \(5\nmid a\) and \(5\nmid c_4(E)\).
Its tame inertia eigenvalues at \(5\) therefore have ratio of order
\(4\) (good ordinary or multiplicative) or \(6\) (good supersingular,
niveau-two ratio \(\omega_2^{5-1}=\omega_2^4\) of order \(24/4=6\)).
In neither case is the ratio \(-1\). By the same Clifford exchange
argument as Lemma~\ref{lem:no-exchange}, \(E[5]\) remains absolutely
irreducible upon restriction to \(G_{\mathbb Q(\zeta_5)}=G_{K(\zeta_5)}\).

By modularity of rational elliptic curves, cyclic quadratic base change
to \(K\), and Input~\ref{input:45} (\cite[Theorem 4.1]{CKVT}), the
residual \(\mathfrak r\)-component \(\bar\rho_{J,\mathfrak r}\) of
\(J\) is isomorphic up to a quadratic twist over \(K\) to
\(E[5]|_{G_K}\), hence is absolutely irreducible over \(K(\zeta_5)\)
and arises from a cuspidal parallel-weight-two Hilbert modular form
over \(K\). The characteristic-zero \(\mathfrak r\)-adic lift
\(\rho_{J,\mathfrak r}\) is unramified outside \(10Z\) and de Rham
of Hodge--Tate weights \(\{0,1\}\) at every embedding above \(5\).
Applying \cite[Theorem 1.1]{KhareThorne} at \(\ell=5\) proves that
\(\rho_{J,\mathfrak r}\) is automorphic. Compatibility of the
rank-two system transfers automorphy to \(\rho_{J,\mathfrak p}\) and
hence modularity to \(\bar\rho=J[\mathfrak p]\).
\end{proof}

\subsection{Weight two and the containing Hilbert level}

Theorem~\ref{thm:45-modularity} supplies residual modularity of
\(\bar\rho=J[\mathfrak p]\).
To obtain the required weight and level, apply
\cite[Th\'eor\`eme 3.2.2]{BreuilDiamond} with
\[
 S=\{v:v\mid10p\},\qquad \psi=\epsilon_p.
\]
At \(2,5\) prescribe the actual local Frey lifts.
When the monodromy operator is nonzero, use the special line
whose inertia character is a finite character times
\(\epsilon_p\). Its residual character divided by
\(\bar\epsilon_p\) is the \(\mu_v\) required in that theorem.
At the \(p\)-places use the crystalline lifts just constructed.
Take \(T\) to consist exactly of the potentially ordinary
places, with the corresponding ordinary line.
At a good crystalline place, that line descends when it is
present because its cyclotomic inertia character distinguishes it
uniquely on an open subgroup. The weights and determinant
conditions are satisfied, and the exceptional hypothesis
in residual characteristic five is irrelevant here.

The resulting parallel-weight-two Hilbert newform has trivial
central character and conductor dividing \(\mathfrak n\).
Its residual traces agree with \(\bar\rho\) at every
\(q\nmid10p\), including \(q\mid Z\), where the residue has
become unramified. Crystalline local types at \(p\) contribute
no factor to the automorphic level. This conclusion uses
the prescribed local lifts and the unramified-outside-\(S\)
conclusion, not the characteristic-five modularity switch alone.

\subsection{The complete local trace and power-residue table}

For odd \(q\nmid5pZ\), define
\[
 T_j=q^j+1-\#C(\mathbb F_{q^j}).
\]
The degree-five model has one point at infinity.
At split \(q\), the two component traces have sum and product
\[
 T=T_1,\qquad D=\frac{T_1^2-T_2-4q}{2}.
\]
At inert \(q\), the single \(K\)-prime has trace
\(T=T_2/2\). Store \(D=0\) as a sentinel.
The latter identity uses the Frobenius interchange of the
two RM components. The routine \texttt{t45.py} counts
points directly in the prime field and in its quadratic
extension. The quadratic character in the extension is
the prime-field quadratic character of the norm. Pairing
conjugate elements makes the calculation exact.

The parameter enumeration is exhaustive under a small scaling
action. For \(u\ne0\),
\[
 (a,b)\longmapsto(u^{10}a,u^4b)
\]
is induced by scaling \(U,V\) by \(u^2,u^5\).
It preserves the trace packet and multiplies \(d\) by \(u^{20}\).
For \(ab\ne0\), use
\[
 t=a^2/b^5\ne0,-1,\qquad
 (a,b)=(t^3v^5,tv^2),
\]
where \(v=1\) if \(t\) is a square and \(v\) is a fixed
nonsquare otherwise. The displayed \(a\) is a square.
To prove completeness, the kernel of
\((a,b)\mapsto a^2/b^5\) consists of pairs \((w^5,w^2)\). Indeed, if \(a^2=b^5\), take \(w=a/b^2\).
The ratio of two pairs with square \(a\) has square \(w\),
so \(w=u^2\), exactly the stated scaling action.
On \(b=0\), choose \(a=g^{2i}\) for
\(0\le i<\gcd(5,q-1)\). On \(a=0\), choose \(b=g^i\)
for \(0\le i<\gcd(4,q-1)\), where \(g\) generates
\(\mathbb F_q^\times\).

With each packet retain the discrete logarithm of \(d\)
modulo \(\gcd(20,q-1)\). It must equal \(p\) times the
corresponding logarithm of the signed base \(Z\).
At \(q\mid Z\), use instead every allowed pair of nodal
signs. At \(q=3\), which is inert in \(K\), direct counting
gives smooth traces \(0,2,-4\). The nodal possibilities
are \(10,-10\). These five values start the Hilbert sieve.

\subsection{The full icosian Hecke module}

Let \(B\) be Hamilton quaternions over \(K\), ramified at both
real places and at no finite place. Use
\[
 i^2=j^2=k^2=ijk=-1,\qquad
 h=(1+i+j+k)/2,\qquad
 g=(i+\phi j+(\phi-1)k)/2.
\]
The relations
\[
 h^2=h-1,\qquad g^2=-1,\qquad hg+gh=g-\phi
\]
show that the \(\mathcal O_K\)-span of \(1,h,g,hg\) is an
order. Its reduced-trace determinant is \(-1\), so it is
maximal. Equivalently, double the four quaternion coordinates
and impose the residue code modulo two spanned by
\[
 (1,1,1,1),\qquad(0,1,\phi,\phi-1).
\]
Containment and index identify the two descriptions.
The class-one result and Hecke formula are those of
\cite[Theorem 2.3, Proposition 3.1, \S3.1]{Dembele}.

There are \(120\) norm-one units. They give the whole
projective unit action, since every totally positive unit
of \(\mathcal O_K\) is a square and can be removed by a
central scalar. For a totally positive prime generator
\(\pi\), enumerate every element of reduced norm \(\pi\)
by requiring its four doubled coordinate squares to sum
to \(4\pi\). The positive-definite identity
\[
 \operatorname{Tr}_{K/\mathbb Q}((a+b\phi)^2)
 =a^2+(a+b)^2+2b^2
\]
bounds the coordinate search. Pairing two coordinates
at a time implements it efficiently.
The code checks \(120(N\pi+1)\) elements and their left
unit orbits, leaving \(N\pi+1\) neighbors.
Summing their actions gives each individual Hecke operator.

At \(\mathfrak r^3\), write \(w=\sqrt5\), \(w^2=5\).
Constant coefficients are taken modulo \(25\), and
\(w\)-coefficients modulo \(5\). Choose \(\alpha^2=-1\).
The splitting is
\[
 i\longmapsto\begin{pmatrix}\alpha&0\\0&-\alpha\end{pmatrix},
 \qquad
 j\longmapsto\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
Two is invertible here, and a common scalar does not change
the projective action.
At the dyadic factor use \(\mathcal O_K/(64)\), choose
\(\alpha^2-\alpha+1=0\), and set
\[
 h\longmapsto\begin{pmatrix}\alpha&0\\0&1-\alpha\end{pmatrix},
 \qquad
 g\longmapsto
 \begin{pmatrix}c&1\\-1-c^2&-c\end{pmatrix},
 \qquad c=-\phi/(2\alpha-1).
\]
These matrices satisfy the order relations. The eigenvalue
difference for \(h\) and the off-diagonal entries are units,
so they generate the full local matrix algebra.
This integral dyadic model avoids dividing the coordinates
of \(h\) or \(g\) by two in that local ring.

For each local projective line, the charts are \((x:1)\)
for arbitrary \(x\), and \((1:x)\) for nonunits \(x\).
The dyadic projective line has \(5120\) points, and the line at
\(\mathfrak r^3\) has \(150\) points.
Their product has \(768000\) points and \(12800\) projective
unit orbits. Functions on all these orbits give the full
containing module at
\(\mathfrak n=(2)^6\mathfrak r^3\).
Oldforms and constants are retained.
By Jacquet--Langlands and the local newvector description,
every parallel-weight-two cuspidal form of trivial character
and conductor dividing \(\mathfrak n\) supplies a nonzero
simultaneous eigenvector in this module.

\subsection{Why the residual kernel calculation covers every form}

Two permutations, denoted \(W_2,W_5\), separate the computation
into smaller pieces. Their construction uses the kernel
and image of primitive matrices of prime-power norm at
one local factor and their action at the other.
The executable checks that each is a permutation and an
involution, that they commute with one another, and that
both commute with every tested individual Hecke operator.
These properties suffice for the decomposition below.

Because \(p\) is odd, the four projectors
\[
 \frac{(1+\varepsilon_2W_2)(1+\varepsilon_5W_5)}4,
 \qquad \varepsilon_2,\varepsilon_5\in\{1,-1\},
\]
sum to the identity and cover the whole module.
In each sector retain every kernel for the five possible
\(T_3\)-eigenvalues. At every subsequent \(q\ne p\), retain
every locally allowed trace packet. At split primes these
conditions are kernels of
\[
 T_{\mathfrak q}+T_{\mathfrak q'}-T,\qquad
 T_{\mathfrak q}T_{\mathfrak q'}-D.
\]
At inert primes they are kernels of \(T_{\mathfrak q}-T\).
The restrictions to successively smaller spaces are checked
by lifting the chosen coordinates back into the original
function module.

A characteristic-zero automorphic eigenvector can be scaled
to integral coordinates with at least one unit coordinate,
after extending the coefficient field. Its reduction is
nonzero. Projecting to the four \(W\)-sectors leaves a
nonzero vector in at least one sector and preserves every
tested Hecke eigenrelation. At split \(q\), individual
eigenvalues may lie in an extension of \(\mathbb F_p\), but
their required sum and product are the integral trace
statistics computed above. Lemma~\ref{lem:eigenkernel}
therefore applies to the matrices over \(\mathbb F_p\).
Neither semisimplicity of the residual Hecke algebra nor
a newform database is needed.

The source \texttt{b45.cpp} also controls its integer
arithmetic. The exponent primes are at most \(31\).
Even using \(12800\) rows, a lazy elimination entry is
bounded by its initial value plus \(12800\cdot30^2\).
Accumulated products use reduced entries. These bounds
fit in signed 32-bit integers.

\subsection{Enumeration of the signed bases}

A terminal output row records
\[
 p,\quad T_3,\quad\dim,\quad
 W_2\text{-sign},\quad W_5\text{-sign},
 \quad (T,D)\text{ at each input prime}.
\]
For a skipped \(q=p\), the pair is \((-1,-1)\) and imposes
no local condition. The order of the pairs is that of the input primes.

For each row, enumerate the powers of two \(2^a\) for which
\(3\cdot2^a\) is within the full-height bound, and retain both signs
of \(Z\). The odd-part and full-height bounds give integer
ceilings by comparison with \((68/25)^H\), using \(e<68/25\).
The local table supplies necessary residue masks for the
signed \(p\)th-power base at every auxiliary prime.
Begin with the odd progression modulo two, combine sparse
masks by CRT, and inspect the remaining progressions
directly if a further combination would be too large.
Every positive representative beyond the ceiling has no
permissible nonnegative lift. Thus this change between
CRT combination and direct testing loses no admissible base.

Finally factor each raw candidate and impose all prime
valuation caps. This step is separate from the trace test.
An empty result excludes the original solution without
having to search for \(X\) and \(Y\).

\begin{proposition}[Quartic--quintic exclusion]
\label{prop:45-exclusion}
For \(p=11,13,17,19,23,29,31\) the equation \(X^4+Y^5=Z^p\)
has no primitive signed solution. The terminal counts are
\[
\begin{array}{crrrrrrr}
p&11&13&17&19&23&29&31\\ \midrule
\text{terminal packets}&27&13&11&11&11&11&13\\
\text{raw signed bases}&12&12&8&0&0&0&0\\
\text{bases after valuation caps}&0&0&0&0&0&0&0 .
\end{array}
\]
Raw counts include repetitions across packets.
\end{proposition}
\begin{proof}[Proof by exact computation]
The independent reducible-character routine excludes the
reducible branch. Proposition~\ref{prop:45-conductor},
the cyclotomic restriction argument, Theorem~\ref{thm:45-modularity},
and the prescribed-lift theorem place every remaining
representation in the full Hilbert module just constructed.
The local parameter enumeration includes every square value
of \(a=X^2\), all smooth fibers and every necessary nodal
possibility. The kernel argument retains every compatible
residual eigenvector. Hence an actual solution must occur
in a terminal packet and its signed base must survive
the exact height, residue, and valuation tests.

For \(p\ge17\) we use the initial primes of
Section~\ref{subsec:aux-primes}. For \(p=11,13\) we use the
extended list. The program \path{validate45_all.py} checks the
packet counts for all seven exponents, performs the signed-base
sieve, and verifies that every candidate violates a valuation bound.
It also checks the separate reducible-character obstruction.
\end{proof}

Together with the higher-exponent exclusions of
Section~\ref{sec:height-tails} and the small-signature
classifications, this proves the exclusion for the entire family.

\section{The cubic--seventh family}\label{sec:cubic-seventh}

It remains to exclude
\begin{equation}\label{eq:cs-equation}
 X^3+Y^7=Z^p,\qquad
 p\in\{11,13,17,19\},\qquad
 |X|,|Y|,|Z|\geq 2,
\end{equation}
where the three bases are pairwise coprime integers. All signs are
allowed. We attach an abelian threefold to a putative solution. A
comparison in characteristic \(7\) gives modularity, while a separate
argument in characteristic \(p\) gives the absolute irreducibility needed
for level lowering. We construct a nonzero Hecke eigenvector in one of two
spaces and combine the resulting trace conditions with the height
certificates.

\subsection{Fields and height bounds}

Put
\[
 t=-\frac{X^3}{Y^7},\qquad
 1-t=\frac{Z^p}{Y^7},\qquad
 F=\mathbb Q(\zeta_{21}),\qquad
 K=\mathbb Q(\theta),\qquad
 \theta=\zeta_7+\zeta_7^{-1}.
\]
Thus
\[
 \theta^3+\theta^2-2\theta-1=0,\qquad
 \operatorname{disc}(K)=49.
\]
The field \(K\) is the real cubic subfield of \(\mathbb Q(\zeta_7)\).
Write \(\mathfrak r\) for its unique prime above \(7\). The rational prime
\(3\) is inert in \(K\). The extension \(F/K\) is Galois with group of
order four and exponent two. It is unramified away from \(3\) and \(7\),
and its ramification indices at those primes are prime to their residue
characteristics.

For irreducibility we need only the following odd-part bound.
\begin{equation}\label{eq:cs-odd-height}
 p\log Z_{\mathrm{odd}}<
 \begin{cases}
 214,&p=11,\\
 195,&p=13,\\
 173,&p=17\text{ or }19.
 \end{cases}
\end{equation}
These are upward roundings of the bounds in
\cite[Proposition~6.5]{ZhouII}. The later terminal calculation uses
additional valuation, full-height, and local-inequality inputs from the
same source. Section~\ref{subsec:coefficients} gives the coefficients for
these certificates.

The construction is motivated by \cite{GP}. The Euler-cover trace and
degeneration formulas used below are the particular geometric inputs of
\cite[Theorem~7.4 and Appendices~A and B]{GPRV}. The period argument at a
toric degeneration uses the mechanism in \cite[Section~7]{BCDF}. We spell
out the wild-conductor calculation at \(7\). The related conductor
statements in \cite{CazorlaVT} and \cite[Corollary~7.5]{GP} give an
alternative source when their precise hypotheses are imposed. The general
facts about Tate modules, semistable reduction, class field theory, local
Langlands and Jacquet--Langlands used here are external theorems, as are
the modularity-lifting results explicitly identified below.

\subsection{An abelian threefold with real multiplication}

\begin{proposition}\label{prop:cs-threefold}
For a rational parameter \(t\ne0,1\), the smooth completion of
\begin{equation}\label{eq:cs-euler-cover}
 C:\quad
 y^{21}=t^{-7}x^{-4}(1-x)^{-10}(1-tx)^{10}
\end{equation}
has a rational abelian threefold factor \(A\). Over \(K\), this factor has
self-adjoint real multiplication by \(\mathcal O_K=\mathbb Z[\theta]\).
Its Tate module components have dimension two over the corresponding
coefficient completions of \(K\), have cyclotomic determinant, and have
the two Hodge--Tate weights of an abelian variety of dimension one over
its coefficient field.
\end{proposition}

\begin{proof}
The branch exponents at \(0,1,1/t,\infty\) are \(-4,-10,10,4\),
respectively. All are relatively prime to \(21\). The cover is connected
and all four branch points are fully ramified. Riemann--Hurwitz gives
\[
 2g(C)-2=-2\cdot21+4(21-1)=38,
\]
so \(g(C)=20\). Let \(\sigma\) be the deck automorphism
\(\sigma(x,y)=(x,\zeta_{21}y)\). Every nontrivial deck-character component
of \(H^1(C)\) has dimension two. Indeed, the associated rank-one local
system on the four-punctured projective line has Euler characteristic
\(-2\), and the nontrivial local monodromies leave no endpoint invariant
contributions.

The following two automorphisms are defined over \(\mathbb Q\).
\[
 \alpha(x,y)=\left(\frac1{tx},\frac1y\right),
\]
and
\[
 \beta(x,y)=
 \left(
 \frac{1-tx}{t(1-x)},
 t^3x^2(1-x)^4(1-tx)^{-4}y^8
 \right).
\]
Writing the right side of \eqref{eq:cs-euler-cover} as \(f(x)\), direct
substitution gives
\[
 f\left(\frac1{tx}\right)=f(x)^{-1}
\]
and
\[
 \frac{f\left((1-tx)/(t(1-x))\right)}{f(x)^8}
 =
 \left(t^3x^2(1-x)^4(1-tx)^{-4}\right)^{21}.
\]
Thus both formulas extend to automorphisms of the smooth curve. Their maps
on the \(x\)-line commute and square to the identity. Any discrepancy
between the same relations for the lifts would be a rational deck
transformation. Since the only rational twenty-first root of unity is
\(1\), there is no such discrepancy.

The induced actions on deck characters are multiplication by \(-1\) and
\(8\). These generate the order-four subgroup fixing \(K\) in
\(\operatorname{Gal}(F/\mathbb Q)\). Let \(e_{\mathrm{prim}}\) be the
rational projector onto the primitive deck characters. It may be written
\[
 e_{\mathrm{prim}}
 =
 \frac1{21}\sum_{j=0}^{20}
 \left(\sum_{\substack{1\leq a\leq21\\(a,21)=1}}
 \zeta_{21}^{-aj}\right)\sigma^j.
\]
The inner sums are integers. The projector is invariant under the rational
Galois action, is self-adjoint, and commutes with the average of
\(1,\alpha,\beta,\alpha\beta\). The image in \(\operatorname{Jac}(C)\) of
an integral multiple of
\[
 e_{\mathrm{prim}}\frac{1+\alpha+\beta+\alpha\beta}{4}
\]
is consequently an abelian variety defined over \(\mathbb Q\). The twelve
primitive characters have three free orbits under this order-four action.
On each orbit the invariant space projects isomorphically to one
two-dimensional character component. The image therefore has
first-cohomology dimension six and is an abelian threefold \(A\).

The element \(\sigma^3+\sigma^{-3}\) commutes with the average and
preserves \(A\). On primitive eigenspaces it has the three conjugate
values of \(\theta\). It generates \(\mathcal O_K\), and the endomorphism
is defined over \(K\). Its Rosati adjoint is itself, since the Rosati
involution sends \(\sigma\) to \(\sigma^{-1}\). The polarization
restricted to the isogeny factor therefore gives an alternating pairing on
every rank-two coefficient component, with similitude character the
cyclotomic character. This proves the determinant assertion. The
Hodge--Tate weights are the two usual abelian-variety weights at every
embedding.
\end{proof}

We use the arithmetic Frobenius convention, so a good-prime characteristic
polynomial is \(U^2-a_vU+Nv\). When applying a modularity theorem written
with the dual cohomological convention, one dualizes the Tate
representation. The weight and determinant conditions are the
corresponding ones. No division of \(a_v\) by \(Nv\) is made.

For a coefficient prime \(\lambda\) of \(K\), denote the rank-two Tate
component by \(V_\lambda\). The isogeny projector above has denominators
dividing \(84\). It need not preserve an integral lattice at \(3\) or
\(7\). Comparisons in those characteristics will instead use
characteristic-zero good-prime traces, followed by reduction of a stable
lattice and semisimplification.

\begin{proposition}[Euler traces]\label{prop:cs-euler-traces}
Let a prime of \(F\), away from \(21\) and the parameter boundary, have
residue field of cardinality \(Q\). If \(\chi\) is its order-\(21\)
power-residue character, a primitive component trace is
\begin{equation}\label{eq:cs-character-trace}
 -\sum_{x\in\mathbb F_Q}
 \chi^{-4}(x)\chi^{-10}(1-x)\chi^{10}(1-tx)\chi^{-7}(t).
\end{equation}
Characters are extended by zero at a zero argument. The value is in \(K\).
At the conjugate primes the three coefficient conjugates occur.
\end{proposition}

\begin{proof}
The formula is the eigenspace point count for \eqref{eq:cs-euler-cover},
in the normalization of \cite[Theorem~7.4]{GPRV}. The automorphisms used
in Proposition~\ref{prop:cs-threefold} identify the components indexed by
the order-four subgroup. In particular the component and its inverse
character have equal traces, and the trace is fixed by that subgroup,
hence belongs to \(K\). The rationality of \(t\), together with the
cyclotomic action on \(\chi\), gives the assertion about conjugate primes.
If a rational prime splits in \(K\) but has residue degree two in \(F\),
the same assertion is applied over that degree-two residue field.
\end{proof}

\subsection{Boundary places away from 3 and 7}

\begin{proposition}\label{prop:cs-good-boundaries}
Let \(q\ne3,7\) be a rational prime dividing \(X\) or \(Y\). The threefold
\(A\) has good reduction at every place above \(q\). If \(u\) denotes
\(t\) with its uniformizer power removed, and
\[
 J(i,j)=\sum_{x\in\mathbb F_Q}\chi^i(x)\chi^j(1-x),
\]
then its component traces over the appropriate residue field of \(F\) are
\begin{align}
 -\chi^{-7}(u)J(-4,-10)+\text{complex conjugate},
 &\qquad q\mid X,\label{eq:cs-zero-trace}\\
 -\chi^{-3}(u)J(-4,10)+\text{complex conjugate},
 &\qquad q\mid Y.\label{eq:cs-infinity-trace}
\end{align}
\end{proposition}

\begin{proof}
Primitivity gives \(v_q(t)=3v_q(X)>0\) in the first case and
\(v_q(t)=-7v_q(Y)<0\) in the second. The coprimality conditions in the
Euler-cover degeneration formulas of \cite[Theorems~B.1 and B.3]{GPRV}
become
\[
 \gcd(21,-4,-10)=\gcd(21,-14,10)=1
\]
and
\[
 \gcd(21,6,-10)=\gcd(21,-4,10)=1,
\]
respectively. At the first boundary the joining ramification index is
\(21/\gcd(21,-14)=3\), and at the second it is \(21/\gcd(21,6)=7\). These
indices divide the parameter valuations just displayed. The remaining tail
coefficients are units. Their prime-to-\(q\) root extensions are
unramified. The two primitive tail components exhaust the component
dimension. The inertia action on this summand is therefore trivial. This
is also the finite-order monodromy computation in \cite[Theorem~2.9]{GP}.

Since \(F/K\) is unramified at \(q\), the unramifiedness descends.
Applying the Neron--Ogg--Shafarevich criterion to an auxiliary Tate
characteristic proves good reduction of \(A\), including when \(q=p\).

The same two-tail computation gives \eqref{eq:cs-zero-trace} and
\eqref{eq:cs-infinity-trace}. At zero the second summand is
\(-\chi^7(u)J(-14,10)\). At infinity the second Jacobi sum is \(J(6,-10)\)
with the corresponding conjugate coefficient. The elementary Jacobi-sum
change of variables
\[
 J(i,j)=J(-i-j,j)
\]
applies because \(\chi(-1)=1\), and identifies these with the conjugates
in the displayed formulas. The same calculation works at \(q=2\), over
\(\mathbb F_{64}\).
\end{proof}

\begin{proposition}[The toric boundary]\label{prop:cs-toric}
Suppose \(q\ne3,7\) divides \(Z\). For the exponent characteristic \(p\),
the residual component is unramified at places over \(q\) when \(q\ne p\),
and is finite flat at places over \(p\) when \(q=p\). At \(q\ne p\), its
residual trace at a \(K\)-place \(v\) is
\[
 \pm(1+Nv).
\]
At \(q=p\), it has a crystalline weight-two lift with cyclotomic
determinant.
\end{proposition}

\begin{proof}
Set \(s=1-t\), \(u=1-x\), and \(v=s/u\). The local semistable base is
\(uv=s\), and the radicand becomes
\[
 x^{-4}(t+v)^{10}t^{-7}.
\]
It is a unit equal to \(1\) at the node. On the two components of the
special fiber the normalized covers are
\[
 y^{21}=x^{-4},\qquad y^{21}=(1+v)^{10}.
\]
Each is rational. There are \(21\) transverse nodes, split over the
unramified extension containing \(\mu_{21}\), each of thickness
\[
 v_q(s)=p\,v_q(Z).
\]
The other branch sections remain disjoint, tamely fully ramified, and
smooth after normalization. The dual graph has two vertices and \(21\)
edges, hence first Betti number \(20\). Thus the Jacobian has a full-rank
toric degeneration.

This model also exists over the one-parameter base \(\mathcal O[[s]]\).
The period/monodromy argument of \cite[Proposition~7.4 and the proof of
Theorem~7.5]{BCDF} therefore applies. The period valuations are values of
the integral graph pairing whose edge lengths all equal \(v_q(s)\). Every
such valuation is a multiple of \(p\). When \(q\ne p\), the corresponding
residual Kummer extensions are unramified. When \(q=p\), each period is a
unit modulo a \(p\)-th power, and the residual toric extension is finite
flat. These properties pass to \(A[p]\), because the projector
denominators divide \(84\), which is prime to every exponent under
consideration. They descend across the unramified extension used to split
the nodes.

The local degree of \(F/K\) at \(q\) is at most two because its
decomposition group is cyclic and the global group has exponent two. Thus
the toric line and lattice line of a component differ from split ones by
an unramified sign. The determinant forces the same sign on both, giving
the stated trace.

At \(q=p\), after that unramified sign twist the residual representation
is an extension of \(1\) by the cyclotomic character, with unit Kummer
class. Lift this class to the \(p\)-completed local units tensored with
the coefficient ring. The description of \(H^1_f(K_v,\mathbb Q_p(1))\) by
those units gives a crystalline extension with the two required weights
and cyclotomic determinant. Twisting back gives the desired lift.
\end{proof}

At every prime outside \(3,7,XYZ\), the smooth prime-to-residue-
characteristic cyclic cover directly gives good reduction. Together with
Propositions~\ref{prop:cs-good-boundaries} and \ref{prop:cs-toric}, this
establishes all local assertions away from \(3\) and \(7\) before global
irreducibility is used.

\subsection{Residual switches and wild conductors}

All comparisons over \(F\) in this subsection can be checked at good
degree-one primes of \(F\), whose underlying rational primes satisfy
\(q\equiv1\pmod{21}\). The other prime ideals have Dirichlet density zero
in \(F\). Chebotarev and Brauer--Nesbitt therefore identify the residual
semisimplifications from the trace comparisons. On a wild inertia group of
characteristic different from the coefficient characteristic, reduction
preserves the finite prime-to-coefficient- characteristic action. This
permits the Swan-conductor comparisons.

\begin{proposition}[The switch at \(7\)]\label{prop:cs-switch-seven}
The residual \(7\) component of \(A\), restricted to \(G_F\), has the same
semisimplification as the residual representation of
\begin{equation}\label{eq:cs-switch-elliptic}
 E:\quad y^2+3Xxy-Y^7y=x^3.
\end{equation}
Every rank-two component of \(A\) has Swan conductor at most one at the
prime over \(3\).
\end{proposition}

\begin{proof}
Reducing the order-\(21\) character in \eqref{eq:cs-character-trace} in
characteristic \(7\) leaves, up to character inversion, the order-three
cover
\[
 w^3=\frac{t x(1-x)}{1-tx}.
\]
With \(v=2x-(1+w^3)\), this becomes
\[
 v^2=w^6+(2-4/t)w^3+1.
\]
The involution \((w,v)\mapsto(1/w,v/w^3)\) has quotient coordinates
\[
 u=w+w^{-1},\qquad V=v(w+1)/w^2,
\]
giving
\[
 V^2=(u+2)(u^3-3u+2-4/t).
\]
Put \(s=(u+2)^{-1}\), \(W=Vs^2\), and \(y'=(W-(1-3s))/2\). Direct
substitution gives
\[
 y'^2+(1-3s)y'=-s^3/t.
\]
Finally \(s=-9t x'\) and \(y'=27t y''\) give
\[
 y''^2+\left(x'+\frac1{27t}\right)y''=x'^3.
\]
The involution interchanges the two nontrivial deck eigenspaces, so either
component has this elliptic trace. Scaling by \(3X\) gives
\eqref{eq:cs-switch-elliptic}. In particular, the Tate normal-form
parameter involves \(1/t\). Replacing it by \(t\) would give the wrong
switch.

The integral model has
\[
 \Delta=-27Y^{21}Z^p,\qquad
 c_4=9X(9X^3+8Y^7).
\]
If \(3\nmid YZ\), then \(v_3(\Delta)=3\). The minimal discriminant
valuation is at most three, and Ogg's formula gives conductor exponent at
most three. If the wild action is nontrivial, its invariant space is zero.
A nonzero fixed line together with determinant one on inertia would force
the finite wild action to be trivial. Its Swan conductor is consequently
at most one.

If \(3\mid Y\), primitivity gives \(3\nmid XZ\) and \(v_3(c_4)=4\). If
\(3\mid Z\), it gives \(3\nmid XY\) and \(v_3(c_4)=2\). In both cases
\(v_3(j)<0\), so \(E\) is at most a quadratic twist of a multiplicative
representation. That quadratic ramification is tame at \(3\), and its Swan
conductor is zero.

Reduction in characteristic \(7\) preserves the wild \(3\)-group action.
Restriction to the tame extension \(F/K\) multiplies the Swan conductor on
both sides by the same ramification index, while \(K/\mathbb Q\) is
unramified at \(3\). The residual switch therefore transfers the upper
bound. Independence of coefficient characteristic, justified below, gives
it for every component.
\end{proof}

\begin{proposition}[The switch at \(3\)]\label{prop:cs-switch-three}
The residual \(3\) comparison is with the real-multiplication components
of the genus-three curve
\begin{equation}\label{eq:cs-plus-curve}
 C^+:\quad
 V^2=(u+2)\bigl(D_7(u,1)+2-4t\bigr),
\end{equation}
where
\[
 D_7(U,a)=U^7-7aU^5+14a^2U^3-7a^3U.
\]
Every rank-two component of \(A\) has Swan conductor at most one at
\(\mathfrak r\).
\end{proposition}

\begin{proof}
Reducing the order-\(21\) character in characteristic \(3\) leaves, up to
a permutation of the order-seven characters, the cover
\[
 w^7=\frac{x(1-tx)}{1-x}.
\]
With \(v=2tx-(1+w^7)\), it becomes
\[
 v^2=w^{14}+(2-4t)w^7+1.
\]
The quotient by \((w,v)\mapsto(1/w,v/w^7)\), with
\[
 u=w+w^{-1},\qquad V=v(w+1)/w^4,
\]
is \eqref{eq:cs-plus-curve}. The paired order-seven character construction
supplies real multiplication by \(K\). The deck quotient of the genus-six
curve is rational, and each paired component projects to one of the
eigenspaces under discussion. This proves the required residual comparison
over \(F\).

After \(U=Yu\), the eight branch points are \(-2Y\) and the seven roots of
\[
 R(U)=D_7(U,Y^2)+2Y^7+4X^3.
\]
The \(2\)-torsion of \(\operatorname{Jac}(C^+)\) is the even-subset
representation on the eight branch points modulo complements. Since one
branch point is rational, it is the deleted permutation representation on
the seven roots. The wild pro-\(7\) group acts faithfully through
reduction of the \(2\)-adic image, whose reduction kernel is pro-\(2\).

If \(R\) is reducible over \(\mathbb Q_7\), no nontrivial \(7\)-subgroup
can act on its roots. Indeed, a nontrivial \(7\)-subgroup of the
permutation group on seven letters is transitive, contradicting the proper
factor orbits. If \(7\mid X\), take \(U_0=-2Y\). If \(7\mid Z\), take
\(U_0=2Y\). In the two cases,
\[
 R(U_0)=4X^3\quad\hbox{or}\quad4Z^p,\qquad
 R'(U_0)=49Y^6.
\]
The quadratic Taylor coefficient is divisible by \(49\), and every
remaining nonleading coefficient is divisible by \(7\). Consequently
\(R(U_0+7h)/7^3\) has a linear reduction with unit slope and a Hensel
root. These cases therefore have trivial wild action.

It remains to consider irreducible \(R\) with \(7\nmid XZ\). The Dickson
discriminant identity gives
\[
 \operatorname{disc}(R)
 =
 \pm7^7(16X^3Z^p)^3,
\]
of valuation seven. The reduction of \(R\) is the seventh power of a
linear polynomial. Its degree-seven root extension is totally ramified.
Indeed the only alternative is an unramified degree-seven extension. Its
field discriminant has valuation zero, and the index-square formula would
then make the polynomial discriminant valuation even.

The conductor--discriminant identity bounds the conductor of the
seven-point permutation representation by seven. Its tame codimension is
six, so its Swan conductor is at most one. Every nontrivial wild subgroup
acts by a full seven-cycle. The deleted representation and the \(2\)-adic
Jacobian therefore have the same wild codimensions of invariant spaces.
Taking invariants commutes with reduction for these odd-order groups.

Restriction to the tame cubic extension \(K_{\mathfrak r}/ \mathbb Q_7\)
multiplies this bound by three. The three real-multiplication components
have equal Swan conductor, since rational Galois conjugation permutes them
and preserves the ramification filtration. Each component thus has Swan
conductor at most one over \(K_{\mathfrak r}\). Transfer by the residual
\(3\) comparison over \(F\), followed by division by the common tame
ramification factor, proves the assertion for \(A\).
\end{proof}

\begin{lemma}[Coefficient independence of inertia traces]
\label{lem:cs-inertia-independence}
The semisimple inertia traces of the rank-two components of \(A\) lie in
\(K\) and are independent of the auxiliary Tate characteristic. In
particular, their conductor exponents at the primes over \(3\) and \(7\)
are at most three.
\end{lemma}

\begin{proof}
Choose a finite Galois extension giving semistable reduction. On the
semistable filtration, inertia acts on the abelian part by algebraic
automorphisms and on the torus and its dual lattice by integral matrices.
The traces on the graded pieces are rational and independent of the
auxiliary characteristic. The same statement holds after composition with
each integral real-multiplication endomorphism \(1,\theta,\theta^2\),
since these endomorphisms are defined over \(K\). Resolving the three
component traces using the invertible embedding matrix of this basis
identifies the traces as conjugate elements of \(K\), independent of
characteristic. This argument is performed in characteristic zero, before
reduction at a possibly ramified coefficient prime.

Propositions~\ref{prop:cs-switch-seven} and \ref{prop:cs-switch-three}
give Swan conductor at most one. The tame codimension in dimension two is
at most two, proving the conductor bound.
\end{proof}

\subsection{Absolute irreducibility in the exponent characteristic}

We use Lemma~\ref{lem:no-exchange} in the form proved there. Only the
description of the two tame inertia characters by digits in \(\{0,1\}\) is
needed for its final inequality.

\begin{proposition}\label{prop:cs-residual-irreducibility}
For every coefficient prime \(\mathfrak p\) above \(p\in\{11,13,17,19\}\),
the residual component of \(A\) is absolutely irreducible. It remains so
over \(K(\mu_p)\).
\end{proposition}

\begin{proof}
Suppose it is reducible over the algebraic closure of the residue field.
Its semisimplification has the form
\[
 \chi\oplus\overline\epsilon\chi^{-1},
\]
where \(\overline\epsilon\) is cyclotomic. The two characters are
distinguished by complex conjugation. Away from \(p\), their conductor
exponents agree, since \(\overline\epsilon\) is unramified there.
Lemma~\ref{lem:cs-inertia-independence} therefore forces each character's
prime-to-\(p\) conductor to divide \(3\mathfrak r\).

The field is unramified at \(p\). The finite-flat property proved above
and Raynaud's tame-weight theorem give digits zero or one at the three
residue embeddings. For an inert prime, the corresponding character
exponent is \(s_1+ps_2+p^2s_3\). For split primes the three digits
describe the three local restrictions. Global reciprocity, applied to a
totally positive unit congruent to \(1\) modulo \(3\mathfrak r\), gives
the product relation for these three embedding powers.

Use the unit \(\theta^{78}\). The norm of \(\theta\) is \(1\), its residue
modulo \(3\) has order \(13\), and its residue modulo \(\mathfrak r\) is
\(2\), of order \(3\). The even exponent makes \(\theta^{78}\) totally
positive, and the two local orders make it \(1\) modulo \(3\mathfrak r\).
If the three digits are mixed, the product relation is a single embedding
or its complement, since the norm is one. It forces a conjugate of
\(\theta^{78}\) to equal \(1\) modulo the chosen coefficient prime.
Applying the relation to every Galois conjugate unit forces all three
conjugates to equal \(1\), hence
\[
 \theta^{78}=1\pmod{p\mathcal O_K}.
\]
Repeated multiplication in \(\mathbb
Z[\theta]/(\theta^3+\theta^2-2\theta-1)\) gives the following residues, in
the basis \(1,\theta,\theta^2\).
\[
\begin{array}{cc}
p&\theta^{78}\bmod p\\ \midrule
11&8+8\theta^2\\
13&9+8\theta+9\theta^2\\
17&13+5\theta+5\theta^2\\
19&1+17\theta+\theta^2
\end{array}
\]
None equals \(1\). The digits are therefore all zero or all one.
Interchanging the two constituents if necessary, \(\chi\) is unramified at
\(p\).

The ordinary class number of \(K\) is one since the Minkowski bound is
\(42/27<2\). The ray group for \(3\mathfrak r\) with all real signs has
exponent dividing two. To see this directly, its odd part is a quotient of
the order-\(13\) part of \(\mathbb F_{27}^{\times}\) and the order-\(3\)
part of \(\mathbb F_7^{\times}\). The image of \(\theta\) has both orders
and kills their product. Every remaining local and sign factor has
\(2\)-part of exponent two. Thus \(\chi\) is quadratic.

At a good rational prime \(q\) split completely in \(F\), the trace at
every prime of \(K\) over \(q\) must be \(\pm(1+q)\) modulo the chosen
coefficient prime. Because \(A\) is rational and the three coefficient
conjugates occur at the three base-field primes, the character-sum value
\(T\) must satisfy the stronger coefficientwise condition
\begin{equation}\label{eq:cs-reducibility-trace}
 T^2-(1+q)^2=0\pmod{p\mathcal O_K}.
\end{equation}
This remains valid for split \(p=13\). It uses all three base-field primes
for the same coefficient prime, rather than silently replacing one
coefficient-prime congruence by divisibility by \(p\).

The exact character-sum computation enumerates every smooth residue
parameter and both boundary sets
\eqref{eq:cs-zero-trace}--\eqref{eq:cs-infinity-trace}, allowing every
nonzero leading unit. It finds no value satisfying
\eqref{eq:cs-reducibility-trace} at the primes in the table unless \(q\mid
Z\).
\[
\begin{array}{ccc}
p&\text{primes forced to divide }Z_{\mathrm{odd}}&h\\ \midrule
11&43,\ 211,\ 379,\ 547&214\\
13&43,\ 337,\ 379,\ 421&195\\
17,\ 19&43,\ 127,\ 211&173
\end{array}
\]
The program \path{r37.py} checks these identities as detailed in
Appendix~\ref{sec:computation}. One representation of its integer
arithmetic is the tensor basis generated by \(\zeta_{21}^{7}\) and
\(\zeta_{21}^{15}\), with the last power in each factor removed by its
geometric-sum relation. The sums are checked to be real and to lie in the
cubic subfield, after which the square is reduced in the cubic quotient
ring.

For each row, the product of the indicated primes raised to \(p\) exceeds
\((68/25)^h\). Since \(e<68/25\), this contradicts
\eqref{eq:cs-odd-height}. The residual component is absolutely
irreducible. Its finite-flat tame digits satisfy
Lemma~\ref{lem:no-exchange}, proving the final assertion.
\end{proof}

\subsection{Modularity and prescribed weight and level}

\begin{proposition}\label{prop:cs-modularity}
For a putative solution of \eqref{eq:cs-equation}, the rank-two compatible
system of \(A\) is modular. The residual component in characteristic \(p\)
has a Hilbert modular lift of parallel weight two, trivial central
character, and level dividing
\begin{equation}\label{eq:cs-level}
 (3)^3\mathfrak r^3,
\end{equation}
with the inertia types at \(3\) and \(7\) specified by the
characteristic-zero components of \(A\).
\end{proposition}

\begin{proof}
The point \((0,0)\) on \eqref{eq:cs-switch-elliptic} has order three. If
\(E[7]\) were reducible over \(\mathbb F_7\), the curve would have a
rational cyclic \(21\)-isogeny. The rational \(21\)-isogeny classification
gives four possible \(j\)-invariants, whose reduced denominators are
\(2^a\) with \(a\in\{1,3,7,21\}\) \cite{ChiloyanLR}. For the Tate normal
form above, with \(T=1/t\),
\[
 j=\frac{27(9-8T)^3}{T^3(1-T)}.
\]
Equivalently, from the integral model, at every rational prime \(\ell\mid
Z\),
\[
 v_\ell(j)=3\,\mathbf1_{\ell=3}-p\,v_\ell(Z).
\]
To check the numerator in this calculation, use
\[
 9X^3+8Y^7=X^3+8Z^p,
\]
which is a unit at \(\ell\mid Z\) by primitivity. Any odd prime divisor of
\(Z\) contradicts the four possible denominators. If \(Z\) has only the
prime divisor \(2\), its denominator exponent is a positive multiple of
\(p\), again not in \(\{1,3,7,21\}\) for the four exponents under
consideration. Thus \(E[7]\) is irreducible. Oddness makes it absolutely
irreducible. An irreducible representation which split only after
extending scalars would have abelian image in a nonsplit Cartan, whereas
complex conjugation has two distinct rational eigenvalues.

The model \eqref{eq:cs-switch-elliptic} is semistable at \(7\). If
\(7\nmid YZ\), its discriminant is a unit. If \(7\mid YZ\), its \(c_4\) is
a unit. Its tame inertia characters at \(7\) are therefore the ordinary
pair or the fundamental niveau-two pair, with the ordinary pair also in
the multiplicative case. The no-exchange argument of
Lemma~\ref{lem:no-exchange} applies to these pairs. Consequently \(E[7]\)
remains absolutely irreducible over \(\mathbb Q(\mu_7)\), and hence over
\(K\).

By Proposition~\ref{prop:cs-switch-seven}, the residual
semisimplifications of \(A\) and \(E\) agree on \(G_F\). Restriction of a
semisimple representation to a normal subgroup is semisimple. The nonzero
space of \(G_F\)-intertwiners therefore carries an action of
\(\operatorname{Gal}(F/K)\). This group has order four and its characters
in characteristic \(7\) are quadratic. A character eigenvector in the
intertwiner space gives a nonzero \(G_K\)-intertwiner between the residual
component of \(A\) and a quadratic twist of \(E[7]\). Absolute
irreducibility of the latter over \(K\) makes this map an isomorphism.
This argument does not require the restriction to \(G_F\) itself to be
irreducible. The actual residual component of \(A\) is consequently
absolutely irreducible, including after adjoining \(\mu_7\).

Modularity of rational elliptic curves, cyclic base change to \(K\), and
quadratic twisting give its weight-two residual modularity. The base
change is cuspidal. In particular the absolutely irreducible restriction
just proved prevents an Eisenstein degeneration. The \(7\)-adic component
of \(A\) is unramified almost everywhere, de Rham, and has the two
required weights. Khare--Thorne \cite[Theorem~1.1]{KhareThorne} says that
a two-dimensional representation over a totally real field with these
properties is automorphic if its weight-two residual representation is
irreducible after adjoining the coefficient-characteristic roots of unity.
Its hypotheses are therefore met at \(7\). Compatibility at good primes
identifies every other Tate component with the corresponding component of
the same modular compatible system.

For the asserted smaller level in characteristic \(p\), apply
\cite[Th\'eor\`eme~3.2.2]{BreuilDiamond}. Its inputs here are the modular
residual representation, its irreducibility over \(K(\mu_p)\), the fixed
cyclotomic determinant, and specified local weight-two lifts at the places
over \(3,7,p\). At \(3\) and \(7\), choose the actual characteristic-zero
components of \(A\). Their conductor exponents are at most three, and
their Weil--Deligne types are retained. Where monodromy is nonzero, choose
the special line and mark its residual character divided by
\(\overline\epsilon\). At the places over \(p\), use the original
good-reduction Tate lift or the crystalline extension supplied by
Proposition~\ref{prop:cs-toric}. At potentially ordinary places, the
corresponding weight-one line is distinguished on an open inertia
subgroup. This supplies the stable-line marking and its descent required
in the lifting statement. The exceptional residual characteristic \(5\) in
that theorem does not occur.

The output is a parallel-weight-two Hilbert cusp form with cyclotomic
Galois determinant, hence trivial central character in the present
normalization. It is unramified outside \(3\) and \(7\), with conductor
bounded by \eqref{eq:cs-level}, and has the specified local types there.
This is the precise weight-and-level input needed for the quaternionic
calculation.
\end{proof}

\subsection{Why two definite algebras suffice}

An even conductor at a finite place does not imply that the local
representation is principal series. The argument must also cover discrete
series of conductor two.

\begin{lemma}\label{lem:cs-positive-units}
The narrow class number of \(K\) is one, and every totally positive unit
of \(K\) is a square.
\end{lemma}

\begin{proof}
The ordinary class number is one by the Minkowski bound already used
above. The unit \(\theta\) has one positive and two negative real
embeddings. Its conjugates generate all sign patterns of even parity, and
\(-1\) supplies the remaining sign generator. Thus the unit signature map
is surjective, proving the narrow class-number assertion. Dirichlet's
theorem gives \(|\mathcal O_K^\times/(\mathcal O_K^\times)^2|=8\). The
signature group also has order eight, so the kernel on units modulo
squares is trivial.
\end{proof}

\begin{proposition}\label{prop:cs-two-algebras}
Every Hilbert cusp form supplied by Proposition~\ref{prop:cs-modularity}
has a discrete-series component at a prime over \(3\) or \(7\).
Consequently the definite algebra ramified at \(\mathfrak r\) and all real
places, and the definite algebra ramified at \((3)\) and all real places,
cover all cases required for the exclusion.
\end{proposition}

\begin{proof}
If the local component at \(7\) is discrete, transfer by
Jacquet--Langlands to the first algebra. If it is not discrete, its
conductor exponent is at most two. A principal series with trivial central
character has even conductor. If the local component at \(3\) is discrete,
transfer to the second algebra, using split level at most \(\mathfrak
r^2\) at \(7\). This includes conductor-two discrete components.

Suppose both local components are principal series. At \(3\) the conductor
exponent is zero or two. In the latter case the inertia characters are
inverse tame characters of \(\mathbb F_{27}^\times\), hence have order
dividing \(26\). They cannot have order divisible by \(13\). Indeed the
prescribed semisimple inertia traces are in \(K\), by
Lemma~\ref{lem:cs-inertia-independence}, whereas the sum of a primitive
order-\(13\) character and its inverse has degree six over \(\mathbb Q\).
The order-\(26\) possibility has the same obstruction. Equivalently, the
auxiliary residual \(7\) component would retain this prime-to-\(7\)
inertia image inside \(\operatorname{GL}_2(\mathbb F_7)\), whose order has
no factor \(13\). The only nontrivial remaining inertia character is
quadratic scalar inertia.

Twist by the restriction to \(K\) of the quadratic character of \(\mathbb
Q(\sqrt{-3})\) to remove it. If inertia is already trivial, take the
trivial twist. In either case the twist is unramified away from \(3\) and
preserves the squared good-prime traces. The resulting form has level
dividing \(\mathfrak r^2\), and its component at \(7\) is still principal
series.

We now show that no such form exists. Use the quaternion algebra ramified
at exactly two real places and at no finite place. The arithmetic
triangle-group identification in \cite[Section~1]{Elkies} gives the
maximal-level group of signature \((2,3,7)\).
Lemma~\ref{lem:cs-positive-units} gives one connected quaternionic curve.
Strong approximation identifies the level-\(\mathfrak r^2\) index with
\[
 |\mathbb P^1(\mathcal O_K/\mathfrak r^2)|=7(7+1)=56.
\]
The order-\(2\), order-\(3\), and order-\(7\) elliptic elements have
respectively \(0,2,0\) fixed cosets. For the first two, the discriminants
are \(-4\) and \(-3\). The former is nonsquare modulo \(7\), while the
latter has two simple roots. For order \(7\), the discriminant is a unit
multiple of \(\theta^2-4\), of valuation exactly one at \(\mathfrak r\).
It cannot be a square modulo \(\mathfrak r^2\). The orbifold Euler
characteristic therefore gives
\[
 2g-2=\frac{56}{42}-2\left(1-\frac13\right)=0.
\]
The parallel-weight-two space at this level has dimension \(g=1\).

It contains a discrete member at \(7\). For this, use the class-one
definite algebra at \(7\) constructed below, with maximal level at \(3\)
and local subgroup \(\mathcal O_{K,\mathfrak r}^{\times}U_D^1\) at \(7\).
Its functions are on a quotient of the order-eight residue torus by the
order-two image of the global unit \(i\). The unit \(\zeta_7\) has trivial
residue image. This quotient is cyclic of order four. An order-four
character on it cannot belong to a one-dimensional norm-character
representation, since trivial central character would force such a
character to have order at most two. It therefore supplies a cuspidal
constituent. Local Jacquet--Langlands makes its component at \(7\)
discrete of conductor at most two. Its transfer supplies the unique
one-dimensional weight-two space just computed. Every form in that space
is consequently discrete at \(7\), contradicting the principal-series
assumption.
\end{proof}

\subsection{Local finite models and conductor coverage}

We give the models used in both definite algebras. For a local division
algebra \(D\), write
\[
 U_D^j=1+\mathfrak P_D^j\quad(j\geq1),\qquad
 U_D^0=\mathcal O_D^\times.
\]
Under local Jacquet--Langlands, the conductor exponent of a discrete
\(\operatorname{GL}_2\) representation is the least \(m\geq1\) for which
its division-algebra correspondent is trivial on \(U_D^{m-1}\)
\cite[Section~2]{Martin}. Thus conductor at most three requires only
reduction modulo \(\mathfrak P_D^2\).

\begin{lemma}[The division-place model]\label{lem:cs-division-model}
Let the residue field of the center have cardinality \(R\). Modulo central
units and \(U_D^2\), the unit group is a semidirect product of the
additive group \(\mathbb F_{R^2}\) and the order-\(R+1\) residue torus.
Every local representation with trivial central character and conductor at
most three is covered by the zero additive character and one
representative for each nonzero norm of an additive-character parameter,
retaining all \(R+1\) torus cosets for every parameter.
\end{lemma}

\begin{proof}
Choose a division uniformizer \(\Pi\). In the quotient modulo \(\mathfrak
P_D^2\), write
\[
 g=a+b\Pi,\qquad a\in\mathbb F_{R^2}^{\times},
 \quad b\in\mathbb F_{R^2},\quad
 \Pi a=\bar a\Pi,\quad \Pi^2=0,
\]
where the bar is the \(R\)-power automorphism. For the semidirect-product
coordinate use
\[
 z(g)=\frac{b}{\bar a}.
\]
Then direct multiplication gives
\[
 z(gg')=z(g)+\frac a{\bar a}z(g').
\]
The multiplier \(a/\bar a\) ranges over the norm-one subgroup, and
quotienting \(a\) by central residues gives \(\mathbb
F_{R^2}^{\times}/\mathbb F_R^\times\).

The additive characters have the form
\[
 z\longmapsto
 \exp\left(\frac{2\pi i}{\ell}
 \operatorname{Tr}_{\mathbb F_{R^2}/\mathbb F_\ell}
 (\lambda z)\right),
\]
where \(\ell\) is the residue characteristic. Conjugation moves
\(\lambda\) through a norm-one orbit. The nonzero orbits are exactly the
sets of a fixed nonzero norm in \(\mathbb F_R\). Every representation has
some additive-character component, so the listed parameters cover all
possibilities. The zero parameter must retain the full torus factor.
Treating it as only the Steinberg type would omit conductor-two
possibilities.
\end{proof}

For clarity, the right-coset coordinate used in the implementation is
different from the semidirect coordinate in this proof. If a torus coset
is represented by \(r\), then
\begin{equation}\label{eq:cs-right-coset}
 (a+b\Pi)r
 =
 ar\left(1+\frac ba\frac{\bar r}{r}\Pi\right).
\end{equation}
Thus the correct right-character argument is \((b/a)(\bar r/r)\). Using
\(b/a\) in the preceding semidirect multiplication law without changing
that law would be inconsistent. Formula \eqref{eq:cs-right-coset} is the
convention used for the transition phases. Equivalently, setting \(\tilde
z(g)=b/a\) gives \(\tilde z(gg')=\tilde z(g')+(\bar a'/a')\tilde z(g)\),
and the right-coset cocycle \(w_g(r)=\tilde z(g)\bar r/r\) satisfies
\(w_{gg'}(r)=w_{g'}(r)+w_g([a'r])\). This agrees with the array
\texttt{S7} in \texttt{d7.py}, and the expression \((b/\bar
a)\overline{ar}/(ar)=w_g(r)\) assembled by \texttt{stem} and \texttt{wex}
in \texttt{d3-blocks.py}.

\begin{lemma}[The split-place model]\label{lem:cs-split-model}
At a split place with uniformizer \(\pi\) and residue field \(k\),
representations with trivial central character and conductor at most two
are covered by the projective line over \(\mathcal O/\pi^2\). For exact
conductor three with the same central character, it suffices to use the
Fourier characters \((1,n)\), \(n\in k^\times\), on the two-dimensional
additive quotient of the pro-unipotent Iwahori group.
\end{lemma}

\begin{proof}
The first assertion is the usual newvector model at \(K_0(\pi^2)\). For
exact conductor three, take a \(K_0(\pi^3)\)-fixed newvector and translate
it by \(\operatorname{diag}(\pi,1)\). The translated vector is fixed by
the subgroup whose upper-right entry is divisible by \(\pi\) and
lower-left entry by \(\pi^2\), as well as by diagonal units.

Let \(I^+\) consist of matrices with lower-left entry divisible by \(\pi\)
and equal diagonal entries modulo \(\pi\). The map
\[
 \begin{pmatrix}a&b\\c&d\end{pmatrix}
 \longmapsto
 \left(\frac ba,\frac{c}{\pi a}\right)\bmod\pi
\]
is an additive quotient, and its kernel fixes the translated vector.
Decompose that vector into its Fourier components. Diagonal units permute
the character parameters. The sum of the components in any orbit is still
diagonal-unit invariant.

If the first character parameter is zero, this orbit sum is fixed by
\(K_0(\pi^2)\). If the second is zero, it is fixed by the conjugate of
\(K_0(\pi^2)\) by \(\operatorname{diag}(\pi,1)\). The zero pair gives
lower level as well. Any nonzero component in one of these orbits would
therefore contradict exact conductor three. Both parameters are nonzero.
Diagonal conjugation scales them inversely, so each orbit has a
representative \((1,n)\).
\end{proof}

At the split prime \(3\) of the ramified-\(7\) algebra, \(k=\mathbb
F_{27}\). The level-two projective line has
\[
 |\mathbb P^1(\mathcal O_K/(9))|=27^2+27=756
\]
points. The Fourier-coset model of exact conductor three has index
\[
 (27+1)(27-1)=728.
\]
At the split prime \(7\) of the ramified-\(3\) algebra, only the level-two
projective line of size \(56\) is needed.

\subsection{The algebra ramified at 7}

\begin{proposition}\label{prop:cs-algebra-seven}
Let \(L=\mathbb Q(\zeta_7)\) and
\[
 D=L+Li,\qquad i^2=-1,\qquad ia=\bar a i.
\]
Then
\[
 \mathcal R=\mathcal O_L+\mathcal O_L i
\]
is a maximal order in the quaternion algebra ramified at \(\mathfrak r\)
and all three real places. It has one right ideal class, and its
projective unit group is dihedral of order fourteen.
\end{proposition}

\begin{proof}
In the \(\mathcal O_K\)-basis \(1,\zeta_7,i,\zeta_7i\), the trace
determinant gives reduced discriminant
\[
 (\theta^2-4)=\mathfrak r.
\]
At \(\mathfrak r\), \(L/K\) is ramified and \(-1\) is not a square in the
residue field. The algebra is a division algebra there. Its order is maximal. The
displayed discriminant proves maximality and splitting at all other finite
places. At each real place the norm form is positive definite, so the
algebra is ramified.

The reduced norm is
\[
 \operatorname{nrd}(A+Bi)=A\bar A+B\bar B.
\]
By Lemma~\ref{lem:cs-positive-units}, projective units can be scaled to
norm one. If both \(A\) and \(B\) are nonzero algebraic integers, each
summand has trace at least three by the arithmetic--geometric mean
inequality. Their sum cannot have trace \(\operatorname{Tr}_{K/\mathbb
Q}(1)=3\). Exactly one coefficient is nonzero, and it has absolute value
one at every complex embedding. It is therefore a root of unity in \(L\).
The norm-one units are the \(28\) elements
\[
 \pm\zeta_7^j,\quad \pm\zeta_7^j i,\qquad 0\leq j<7.
\]
Modulo central signs they form a dihedral group of order fourteen.

The Eichler mass formula for a maximal order in a totally definite
quaternion algebra over this field, ramified at one finite prime of norm
\(R\), is
\[
 \frac{|\zeta_K(-1)|(R-1)}4=\frac{R-1}{84}.
\]
Here \(\zeta_K(-1)=-1/21\), obtainable from the two nontrivial cubic
Dirichlet characters modulo seven and the generalized Bernoulli formula.
At \(R=7\) the mass is \(1/14\), already exhausted by the displayed ideal
class and its unit group. There are no additional classes.
\end{proof}

We record the exact norm enumeration, since it explains how finite Hecke
matrices represent all neighbors rather than a selected subset. Write
\[
 A=\sum_{j=0}^6 a_j\zeta_7^j,\qquad
 \left|\sum_{j=0}^6a_j\right|\leq3.
\]
The inequality on the sum chooses a unique representative among the tuples
differing by a common integer. One has
\begin{equation}\label{eq:cs-trace-enumeration}
 2\operatorname{Tr}_{K/\mathbb Q}(A\bar A)
 =
 7\sum_{j=0}^6a_j^2-
 \left(\sum_{j=0}^6a_j\right)^2.
\end{equation}
For a chosen totally positive prime generator \(\varpi\), an equation
\(A\bar A+B\bar B=\varpi\) bounds each side's trace by
\(\operatorname{Tr}(\varpi)\). Thus \eqref{eq:cs-trace-enumeration} gives
a finite exhaustive integer enumeration. If
\[
 c_j=\sum_{i=0}^6a_i a_{i+j},
\]
with cyclic indices, the norm coordinates are
\[
 A\bar A
 =
 (c_0-2c_2+c_3)+(c_1-c_3)\theta
 +(c_2-c_3)\theta^2.
\]
Hashing these triples against the target \(\varpi\) enumerates all pairs.
Dividing by the \(28\) left norm-one units gives the neighbors. The known
local count \(N\mathfrak q+1\) is checked exactly for every tested prime
\(\mathfrak q\). All three conjugate prime generators are used at a split
rational prime.

Numerical real-root tests in this generator serve only to select
convenient proposed generators. Their exact norms, distinct conjugates,
and actual norm representatives provide the checks used in the
enumeration. In particular, a represented generator is totally positive
without relying on numerical root signs.

For local transition matrices at \(7\), take
\[
 \Pi=\zeta_7-\zeta_7^{-1}.
\]
Modulo \(\mathfrak P_D^2\),
\[
 \zeta_7=1+\Pi/2.
\]
An \(A\)-coefficient contributes constant \(\sum a_j\) and derivative
\(\sum j a_j/2\). Writing the quaternion as \(A+Bi\), the
\(B\)-coefficient has negative derivative times \(i\), because \(\Pi
i=-i\Pi\). The residue coefficients lie in \(\mathbb F_{49}=\mathbb
F_7(i)\), and \eqref{eq:cs-right-coset} gives the transition character.

At \(3\), represent \(\zeta_7\) by
\[
 \begin{pmatrix}0&-1\\1&\theta\end{pmatrix}
\]
over \(\mathcal O_K/(9)\), and choose a matrix for \(i\) whose square is
\(-1\) and which anticommutes with \(\zeta_7-\zeta_7^{-1}\). These
relations are checked in the finite ring and generate the local matrix
algebra. A matrix taking the first column to a chosen residue line,
followed by \(\operatorname{diag}(l,1)\) for \(l\in\mathbb
F_{27}^{\times}\), gives the Fourier cosets of
Lemma~\ref{lem:cs-split-model}. Multiplication followed by reduction to
these representatives supplies the two additive character arguments.

No nonidentity projective unit fixes a point of \(\mathbb P^1(\mathbb
F_{27})\). Involutions have nonsquare discriminant \(-4\), and order-seven
elements are nonsplit because \(7\nmid26\). The orbit spaces in the two
split-level models are therefore free, with dimensions
\[
 \frac{8\cdot728}{14}=416,\qquad
 \frac{8\cdot756}{14}=432.
\]

\begin{lemma}[The ramified-\(7\) block reduction]
\label{lem:cs-block-reduction}
For the symmetric rational-prime tests used below, the \(189\) local
blocks are covered by the \(81\) blocks with ramified additive norm
parameter \(e\in\{0,1,3\}\).
\end{lemma}

\begin{proof}
There are seven additive norm choices, including zero. The \(27\)
split-place choices consist of the level-two model and \(26\) nonzero
Fourier parameters. This gives \(7\cdot27=189\).

The \(\mathbb Q\)-algebra automorphism
\[
 \zeta_7\longmapsto\zeta_7^2,\qquad i\longmapsto i
\]
induces the nontrivial cyclic action on the base field. Locally,
\[
 \Pi\longmapsto
 (\zeta_7+\zeta_7^{-1})\Pi
 \equiv2\Pi\pmod{\mathfrak P_D^2}.
\]
It scales the additive-character norm by \(4\) or its inverse. The nonzero
elements of \(\mathbb F_7\) therefore break into the two orbits
\(\{1,2,4\}\) and \(\{3,5,6\}\). The action permutes the split-place
Fourier parameters, all of which are retained, and permutes the three
primes above every split testing rational prime. Every later trace test is
symmetric in those three primes. Its signed-base masks come from rational
parameters and are invariant under the same permutation. It follows that
the representatives \(0,1,3\) cover all blocks.

This argument acts on base-field primes and on the finite local models. It
is not an assumption that arbitrary coefficient Galois conjugation
preserves a chosen residual coefficient prime.
\end{proof}

\subsection{The algebra ramified at 3}

\begin{proposition}\label{prop:cs-algebra-three}
Let
\[
 D'=K(r)+K(r)i,\qquad
 r^2+r+1=0,\qquad i^2=-1,\qquad ir=\bar r i.
\]
The order
\[
 \mathcal R'=\mathcal O_K[r]+\mathcal O_K[r]i
\]
is maximal in the algebra ramified at \((3)\) and all three real places.
There are exactly two right ideal classes. Their projective unit groups
have orders six and seven.
\end{proposition}

\begin{proof}
The relative quadratic discriminant is \((3)\), and \(-1\) is nonsquare in
\(\mathbb F_{27}\). The same trace-determinant argument as before gives
reduced discriminant \((3)\) for \(\mathcal R'\), proving the local
assertions and maximality. The norm formula and the arithmetic--geometric
mean argument show that the first projective unit group is dihedral of
order six, arising from the sixth roots of unity and \(i\).

We construct a second class explicitly. Put
\[
 s=1+2r,\qquad b=\theta+\theta^2,\qquad
 U=\frac{(2-b)s+b i}{2}.
\]
Since \(s^2=-3\) and \(s i=-i s\),
\[
 U^2=-3+3b-b^2=\theta^2-4.
\]
Thus \((\theta+U)/2\) gives an embedding of \(\zeta_7\) in \(D'\). Define
a right ideal \(I\) to equal \(\mathcal R'\) away from \(2\), and at \(2\)
to consist of matrices whose columns lie in
\[
 4\mathcal O_{K,2}^2+
 4\zeta_7\mathcal O_{K,2}^2.
\]
This lattice is preserved by \(\zeta_7\), using its quadratic equation.

For an explicit local model, take
\[
 s=\begin{pmatrix}1&-2\\2&-1\end{pmatrix},
 \qquad
 i=\begin{pmatrix}a&1-a\\1&-a\end{pmatrix},
 \qquad
 a^2-a+2=0,\quad a\equiv2\pmod4.
\]
The \(2\)-adic root exists by Hensel's lemma. The displayed matrices
satisfy \(s^2=-3\), \(i^2=-1\), and \(si=-is\). Modulo \(4\), the rows of
\(4\zeta_7\) are
\[
 (2\theta+2+b,\ b),\qquad
 (-b,\ 2\theta+2-b).
\]
Its image is the rank-one module with equation
\[
 x+(1+2b)y=0\pmod4.
\]
The column lattice consequently has determinant ideal \((4)\). Thus \(I\)
has norm ideal \((4)\), and its left order contains \(\zeta_7\).

The second projective unit group has order exactly seven. By
Lemma~\ref{lem:cs-positive-units}, a projective torsion unit has a
norm-one lift with trace in \(K\). The real cyclotomic subfields allowed
by this trace condition give only projective orders \(1,2,3,7\). A finite
subgroup of \(\operatorname{SO}(3)\) containing an element of order seven
is therefore cyclic of order seven or dihedral of order fourteen. In the
dihedral case, a norm-one lift of a conjugating involution would square to
\(-1\) and conjugate \(\zeta_7\) to its inverse. It would identify \(D'\)
with the algebra of Proposition~\ref{prop:cs-algebra-seven}, contradicting
their different finite ramification. The second unit group is cyclic of
order seven.

The two classes are distinct because their left-order unit groups differ.
Their contributions account for the full mass, since
\[
 \frac16+\frac17=\frac{13}{42}
 =\frac{27-1}{84}.
\]
The mass formula leaves no further classes.
\end{proof}

The local division model now has residue size \(R=27\). It requires \(27\)
additive norm choices, including zero, with all \(28\) multiplicative
cosets retained for each. At the split place \(7\), use the projective
line of size \(56\). For both ideal classes, neighbors are constructed
with exact norm and lattice conditions in the displayed quaternion orders.
Their count is checked to be \(N\mathfrak q+1\) for each source class. The
finite models and transition phases then follow the same local formulas as
above.

Unlike the free orbit situation in the ramified-\(7\) computation,
stabilizers must be handled explicitly here. If a projective unit fixes a
coordinate but its local character multiplier is nontrivial, an
equivariant function must vanish at that coordinate. The entire orbit is
therefore a zero orbit. Keeping such an orbit as a free coordinate would
enlarge the wrong space, while dropping an orbit without checking its
stabilizer could lose genuine vectors. The supplied \texttt{d3-blocks.py}
construction imposes these exact stabilizer equations.

\subsection{From a modular form to a nonzero finite Hecke vector}

\begin{proposition}\label{prop:cs-hecke-vector}
Every modular form required by Proposition~\ref{prop:cs-modularity}
supplies a nonzero simultaneous Hecke eigenvector, after reduction in
characteristic \(p\), in one of the finite spaces just constructed. The
assertion does not require semisimplicity of the reduced Hecke action or
that the individual Hecke eigenvalues belong to the prime field.
\end{proposition}

\begin{proof}
Proposition~\ref{prop:cs-two-algebras} places the form in one of the two
definite quaternionic realizations. Its local conductor is at most three
at the division place. Lemma~\ref{lem:cs-division-model} supplies a
nonzero additive-character projection there. At the split bad place, the
newvector construction in Lemma~\ref{lem:cs-split-model} supplies either
the level-two projective-line vector or a nonzero Fourier projection. Use
spherical vectors at the remaining finite places. The resulting tensor
product is nonzero in one of the finite quaternionic spaces. The class
counts in Propositions~\ref{prop:cs-algebra-seven} and
\ref{prop:cs-algebra-three} ensure that no ideal class is absent.

The transition coefficients are sums of roots of unity of order dividing
\(21\). Choose a finite extension of the \(p\)-adic coefficient field
containing these character values and the Hecke eigenvalues. Scale the
vector so that all coordinates are integral and at least one is a unit.
Its reduction is nonzero. The orbit-stabilizer equations and Hecke
transition equations remain valid after reduction. The local character
parameters can be chosen after fixing the embedding of the roots of unity.
As the parameters vary, every local character is included.

This produces an actual common eigenvector over an algebraic extension of
the finite coefficient field. No diagonalizability of the entire Hecke
space is used. The norm-one symmetries of
Lemma~\ref{lem:cs-block-reduction} preserve the tests below, so the
reduced ramified- \(7\) block list also retains such a vector.
\end{proof}

The preceding proposition is the conceptual reason that exact kernel
intersections can exclude a putative solution. A successful linear-algebra
run alone would not establish the conductor, the local projections, or the
completeness of the ideal-class list. Those are the roles of the preceding
proofs.

\subsection{Symmetric trace tests and signed residue masks}

Let \(q\ne3,7,p\) be a rational prime split in \(K\). Write the three
commuting individual Hecke matrices as \(A_q,B_q,C_q\). The computation
uses
\begin{equation}\label{eq:cs-symmetric-matrices}
\begin{split}
 A_q^2+B_q^2+C_q^2,\qquad
 A_q^2B_q^2+A_q^2C_q^2+B_q^2C_q^2,\qquad
 A_q^2B_q^2C_q^2 .
\end{split}
\end{equation}
This avoids choosing an ordering of the three local roots or assigning
them individually to the three base-field primes.

\begin{proposition}\label{prop:cs-symmetric-traces}
For every permitted parameter residue, the three integer comparison values
for \eqref{eq:cs-symmetric-matrices} are the elementary symmetric
functions of the three coefficient conjugates of
\[
 U=
 \begin{cases}
 T_q^2,&q\equiv1\pmod{21},\\
 T_{q^2}+2q,&\text{otherwise},
 \end{cases}
\]
where the traces are computed over the residue field of \(F\). Their
reductions modulo \(p\) are the required eigenvalues in characteristic
\(p\). At \(q\mid Z\), use \(U=(q+1)^2\).
\end{proposition}

\begin{proof}
If \(q\equiv1\pmod{21}\), the three component traces are the three
conjugates of the value in Proposition~\ref{prop:cs-euler-traces} or its
boundary version. Their squares give the assertion.

Every other rational prime split in \(K\) has degree two in \(F\), since
the local extension \(F/K\) is unramified and has degree at most two. If
the degree-one Frobenius eigenvalues are \(\alpha,\beta\), their product
is \(q\), so
\[
 (\alpha+\beta)^2
 =
 (\alpha^2+\beta^2)+2q.
\]
This proves the second formula from the degree-two character count. The
three conjugates of \(U\) are algebraic integers in \(K\). Their
elementary symmetric functions are rational algebraic integers, hence
integers. At \(q\mid Z\), Proposition~\ref{prop:cs-toric} gives the same
squared trace \((q+1)^2\) at all three places.
\end{proof}

In particular, the three symmetric eigenvalues reduce into \(\mathbb
F_p\), even when individual eigenvalues live in a larger field. The solver
may work over a finite field containing \(\mu_{21}\). The rank, and hence
the kernel dimension, of a matrix over that field does not change on
further scalar extension. Thus imposing the kernels for the rational
symmetric eigenvalues does not lose vectors defined only over larger
extensions. The implementation verifies the invariance of every restricted
space by lifting its coordinates back to the whole module, and checks the
commutation of the required restricted operators.

The inert rational prime \(2\) supplies a separate test of norm \(8\).
Exactly one of \(X,Y,Z\) is even. Indeed, primitivity excludes two even
bases, and three odd powers cannot satisfy \eqref{eq:cs-equation}. The
endpoint counts over \(\mathbb F_{64}\) are
\[
\begin{array}{ccc}
\text{even base}&T_{64}&T_8^2\\ \midrule
X&-16&0\\
Y&9&25.
\end{array}
\]
Here the stripped rational unit reduces to \(1\), and the last column
follows from \(T_8^2=T_{64}+2\cdot8\). For \(Z\) even, the toric trace is
\(\pm9\). Accordingly the test is
\[
 T_8=0,\quad\pm5,\quad\pm9\pmod p,
\]
with the associated even-base label retained in each branch.

\begin{proposition}[Signed base masks]\label{prop:cs-signed-masks}
Let \(q\ne p,3,7\) be a testing prime split in \(K\), and put
\(g=\gcd(21,q-1)\). Choose a generator of \(\mathbb F_q^\times\). All
logarithms in this proposition are taken modulo \(g\). For \(q\nmid Z\),
the logarithm \(h\) of \(Z^p\) satisfies the following necessary
conditions.
\[
\begin{array}{cl}
q\nmid XY&
h=\log(1-t)-7\log t\\
q\mid X&
h=0\bmod\gcd(7,g),\quad
\log u=-h\bmod\gcd(3,g)\\
q\mid Y&
h=0\bmod\gcd(3,g),\quad
\log u=h\bmod\gcd(7,g).
\end{array}
\]
Here \(u\) is the stripped parameter in the relevant boundary trace. The
branch \(q\mid Z\) is separate. These conditions include both signs of
\(Z\).
\end{proposition}

\begin{proof}
In the smooth case,
\[
 \log t=3\log X-7\log Y+\log(-1),
 \qquad
 \log(1-t)=p\log Z-7\log Y.
\]
Since \(g\) is odd, \(\log(-1)=0\bmod g\). Subtracting seven times the
first identity from the second gives
\[
 \log(1-t)-7\log t
 =
 p\log Z-21\log X+42\log Y
 =
 p\log Z\bmod g.
\]

If \(q\mid X\), reduction of the equation gives \(Z^p=Y^7\), so \(h\)
vanishes modulo \(\gcd(7,g)\). The stripped parameter is the negative of a
cube divided by \(Y^7\), giving \(\log u=-h\bmod\gcd(3,g)\). If \(q\mid
Y\), reduction gives \(Z^p=X^3\), and the same calculation with the roles
of the factors gives the third row. No positivity assumption entered any
of these identities.

For a degree-two residue calculation, the base-field generator is
represented by the \((q+1)\)-st power of the extension-field generator.
Using this conversion preserves the same base-field logarithms.
\end{proof}

The mask computation associates each symmetric trace triple with all
signed residue classes of \(Z\) permitted by
Proposition~\ref{prop:cs-signed-masks}. A surviving class must still pass
the height and integer tests.

The residual prime is excluded at \emph{both} stages. If \(q=p\), no
unramified Frobenius comparison from this construction is imposed, and no
signed-base mask from that column is imposed either. A saved column for
such a prime must represent the full set of possibilities. In particular,
the sentinel in the \(q=p=13\) column is unconstraining. Interpreting it
as the empty set would be an invalid exclusion.

\subsection{The union of the two branches and the terminal reductions}

The two definite algebras cover different local types, so we take the
union of their surviving sets. In the algebra ramified at \(3\), we obtain
\(10\) pairs consisting of an absolute base and a choice of even term at
\(p=11\), \(192\) at \(p=13\), and none at \(p=17,19\). For the algebra
ramified at \(7\) the absolute bases are
\[
\begin{array}{cl}
p&|Z|\\ \midrule
11&27,\ 81,\ 729,\ 279671081\\
13&27,\ 243,\ 729,\ 702985\\
17,\ 19&27.
\end{array}
\]
Proposition~\ref{prop:packet-outcomes} gives the parity information and
the fixed-base height computations. Apart from square bases and
\(|Z|=27\), only two intervals remain. With \(Y>0\) they are
\begin{equation}\label{eq:cs-last-two}
 (p,|Z|,k)=(13,7655,32),\qquad (13,243,28),\qquad 2\le Y<2^k,
\end{equation}
with either sign of \(Z\).

\begin{proposition}[Square bases]\label{prop:cs-square-base}
Equation \eqref{eq:cs-equation} has no solution with \(|Z|\) a square.
\end{proposition}
\begin{proof}
If \(|Z|=w^2\), the sign changes in Section~\ref{sec:height-tails} put
\(w^p\) in the list \eqref{eq:pss}. Since \(6^{11}>21063928\), only
\(w=2,3,4,5\) need be tested. For \(p=11,13,17,19\) none of the sixteen
powers occurs in that list.
\end{proof}

\begin{proposition}[The remaining cube base]\label{prop:cs-cube-base}
For \(p\in\{11,13,17,19\}\), equation \eqref{eq:cs-equation} has no
primitive signed solution with \(|Z|=27\).
\end{proposition}

\begin{proof}
All three exponents are odd. Simultaneously negate \(X,Y,Z\) if necessary
to arrange \(Z=27\), and put \(A=3^p\). Then
\[
 Y^7=A^3-X^3
 =(A-X)(A^2+AX+X^2).
\]
The factors are coprime. Their gcd divides \(3A^2\), while primitivity
gives \(3\nmid X\) and \(\gcd(A,X)=1\). Therefore
\[
 A-X=d^7,\qquad
 A^2+AX+X^2=e^7
\]
for integers \(d,e\), with \(3\nmid d\) and \(e>0\). Substitution gives
\begin{equation}\label{eq:cs-cube-gap}
 e^7=d^{14}-3Ad^7+3A^2.
\end{equation}

If \(|d|\geq121\), then
\[
 |d|^5>6\cdot3^{19}\geq6A,
 \qquad |d|^7>A.
\]
Hence
\[
 0<
 \left|-3Ad^7+3A^2\right|
 <
 6A|d|^7
 <
 |d|^{12}.
\]
The difference is nonzero because \(d^7=A=3^p\) would require \(7\mid p\).
But \(|d|^{12}\) is smaller than either adjacent seventh-power gap around
\((d^2)^7\). For example,
\[
 (d^2)^7-(d^2-1)^7
 =
 \sum_{j=0}^6(d^2)^{6-j}(d^2-1)^j
 >
 |d|^{12},
\]
and the upper gap is larger still. Thus the right-hand side of
\eqref{eq:cs-cube-gap} cannot be a seventh power in this range.

It remains to test
\[
 -120\leq d\leq120,\qquad
 3\nmid d.
\]
There are \(160\) such integers. For each of the four exponents,
\path{check-small-cubes.py} computes the integer seventh root of the
right-hand side of \eqref{eq:cs-cube-gap} by bisection. None of the
\(640\) integers is a seventh power.
\end{proof}

\begin{theorem}[Cubic--seventh exclusion]\label{thm:cs-exclusion}
Equation \eqref{eq:cs-equation} has no primitive signed solution for
\(p=11,13,17,19\).
\end{theorem}

\begin{proof}
A putative solution produces the threefold of
Proposition~\ref{prop:cs-threefold}, with the local properties in
Propositions~\ref{prop:cs-good-boundaries} and \ref{prop:cs-toric} and
Lemma~\ref{lem:cs-inertia-independence}. The ray class character argument in
Proposition~\ref{prop:cs-residual-irreducibility} proves the required
absolute irreducibility. Proposition~\ref{prop:cs-modularity} then
supplies a Hilbert cusp form at the stated weight and level with the
required local types.

Propositions~\ref{prop:cs-two-algebras} and \ref{prop:cs-hecke-vector}
place a nonzero reduced Hecke vector in one of the constructed finite
spaces. Propositions~\ref{prop:cs-symmetric-traces} and
\ref{prop:cs-signed-masks} give all the necessary trace and signed-base
conditions used in the sieve. The computation in
Proposition~\ref{prop:packet-outcomes} therefore reduces the union of the
two local-type branches to the three terminal categories described above.

Propositions~\ref{prop:cs-square-base} and \ref{prop:cs-cube-base} exclude
the classified square bases and the cube base \(27\). For the remaining
two bounded inputs \eqref{eq:cs-last-two}, simultaneous negation permits
\(Y>0\), retaining both signs of \(Z\).
Proposition~\ref{prop:terminal-arithmetic} excludes all four resulting
choices of sign and base by the CRT search and the integer audit. No
case remains.
\end{proof}

\paragraph{Use of AI.}
The author used AI tools, including OpenAI Codex, for mathematical
review, source checking, programming, editing and typesetting.

\clearpage
\appendix
\section{Arithmetic verification and reproducibility}
\label{sec:computation}

The electronic appendix contains the programs, rational weights,
input data and reference outputs. We give the coefficient formulas
and the search invariants here so that the calculations can also be
implemented independently. The computations start from the results
in Section~\ref{sec:inputs}.

\subsection{Running the calculations}

Download the
\href{https://raw.githubusercontent.com/jshunia/autoresearch/bd9fbe821ccf54d1a2221923f735e2b29056b77f/BealConjecture/output/pdf/beal-arxiv.zip}{source archive (\texttt{beal-arxiv.zip})}
from \href{https://github.com/jshunia/autoresearch/blob/bd9fbe821ccf54d1a2221923f735e2b29056b77f/BealConjecture/output/pdf/beal-arxiv.zip}{GitHub} (commit \texttt{bd9fbe821ccf})
and extract the \texttt{anc/} directory. It includes the required
modules and data from Zhou's software \cite{ZhouCode} with their
license. Verification runs offline.

Use a 64-bit Unix-like system with Python 3.11 or later, NumPy,
a C++17 compiler (\texttt{g++}) and 2~GiB of working space.
From \texttt{anc}, with assertions enabled, run
\begin{verbatim}
python3 check.py
sh run.sh ../beal-work
\end{verbatim}
The first command verifies the SHA-256 digests. The second creates
a new working directory, builds the programs and runs the eight stages
below. To run a single stage, give its name after a new directory,
for example \texttt{sh run.sh ../beal-23 23}.

\begin{center}
\small
\begin{tabular}{@{}llp{0.52\linewidth}@{}}
\toprule
Stage & Calculation & Checks and outcomes\\
\midrule
\texttt{34} & Cubic--quartic & No surviving signed base for \(13\le p\le83\).\\
\texttt{35} & Cubic--quintic & \(520\) Gram matrices with zero radical and \(364\) empty base searches.\\
\texttt{tails} & Larger exponents & \(126\) cubic--seventh and \(60\) quartic--quintic sign and base choices.\\
\texttt{29-41} & Cubic--seventh & \(270\) choices. All three residues that survive give noncubes.\\
\texttt{23} & Cubic--seventh & \(442\) choices. The one cube gives a common factor of \(71\).\\
\texttt{isogeny} & Rational \(5\)-isogeny & Four tuples modulo \(121\) and five newforms at level \(200\).\\
\texttt{45} & Quartic--quintic & The valuation bounds exclude all \(32\) signed bases, counted with multiplicity.\\
\texttt{37} & Cubic--seventh & Two algebras, four primes, \(615\) fixed-base certificates and four empty searches.\\
\bottomrule
\end{tabular}
\end{center}

For \(X^3+Y^7=Z^p\), simultaneous negation allows \(Y>0\).
A search input \((p,z,k)\) means that \(|Z|=z\) and \(2\le Y<2^k\).
We test both signs of \(Z\). For \(X^4+Y^5=Z^p\) we take \(X>0\)
and use \(|Y|\) with the sign pairs
\((\operatorname{sgn}Z,\operatorname{sgn}Y)=(-1,-1),(1,-1),(1,1)\).
The remaining pair would make \(X^4\) negative.

\subsection{Local coefficients for the height certificates}\label{subsec:coefficients}

We specify the rows in \eqref{eq:H3} used for the additional
cubic--seventh and quartic--quintic bounds. The formulas specialize
\cite[Corollary~2.7 and Lemma~3.4]{ZhouII} in the normalization
of \cite{ZhouCode}. Let \(\ell\) be an auxiliary prime and put
\[
 D=\ell^2+\ell-12,\qquad h=(\ell-1)/2,\qquad R=\ell(\ell+5)/D.
\]
For each prime \(q\) and each allowed ramification index \(e\), take
the least \(i\ge0\) with \((q-1)q^i\ge e\) and set
\[
 a=\frac{\lfloor e/(q-1)\rfloor+1}{e},\quad
 b=i-\frac{q^i}{e},\quad d^*=1-\frac1e+v_q(e),\quad
 x_j=\frac{j^2m}{2\ell}.
\]
For the parameters \(m,d\) specified below, define
\[
 C(e)=\frac{24\ell}{Dh}\sum_{j=1}^h
 \left(\left\lceil\max\{jd+(j+1)a,(j+1)v_q(2q)\}-x_j\right\rceil
              +x_j+(j+1)b\right).
\]
For the index set \(E\) and scale \(s\), the local coefficient and
right-hand side of the corresponding inequality are
\[
 f=\frac{m-\max_{e\in E} C(e)}{s},\qquad
 c=\frac{6R}{s}\log\pi.
\]
For an upper bound we replace \(\pi\) by \(22/7\). Write
\(D_1(n)\) and \(D_2(n)\) for the positive divisors and the positive
even divisors of \(n\), respectively. Put
\(E_*=\{\ell-1,\ell(\ell-1),\ell^2-1\}\).

\paragraph{The common Frey curve.}
Use \(s=2\) and auxiliary primes
\(11,13,17,19,23,29,31,37,41,43,47,53\).
For the cubic family omit \(13\) and use \(M=6\).
For the quartic family use \(M=6\) and then \(M=2\).
Put \(r=M/2\), \(v=\sum_{j=1}^3 v_{j,q}\), and let \(w=v\)
except at \(2\), where \(w=\max(0,v-4)\). Take \(m=2w\) unless
\(q=\ell\), \(\ell\mid w\) or \(q=M=2\), in which cases \(m=0\).
Use \(d=\min(d^*,d_{\max})\) with the following table, where
\(r'=1\) if \(r=1\) or \(\ell\equiv1\bmod 3\), and \(r'=3\) otherwise.
\[
\begin{array}{lll}
\toprule
\text{Place and condition}&E&d_{\max}\\
\midrule
q=2,\ v\ge5 & \{2r\ell/\gcd(w,r\ell)\}&2\\
q=2,\ v=4 & \{2\}&1\\
q=2,\ v<4 & D_2(48)&5\\
q=3,\ M=6,\ v=0&\{2,6,8\}&2\\
q=3,\ M=6,\ v>0,\ \ell\mid v&\{2,6\}&2\\
q=3,\ M=6,\ \ell\nmid v&\{2,6,2\ell,6\ell\}&2\\
q=\ell,\ v=0&E_*&2\\
q=\ell,\ v>0&(\ell-1)D_1(r'\ell)&2\\
\text{All other cases}&\{r\ell/\gcd(v,r\ell)\}&1\\
\bottomrule
\end{array}
\]

\paragraph{Auxiliary curves.}
Take \(s=1\), \(d=d^*\) and \(\ell=17,19,23,29,31,37,41,43\).
Use torsion levels \(L=4,12\) in the cubic family and \(L=12\)
in the quartic family. Start with \(V=v_{2,q}+v_{3,q}\).
In the cubic family subtract \(3\) at \(q=3\), and in the quartic
family subtract \(6\) at \(q=2\), replacing a negative result by zero.
Call the result \(V'\). In the first orientation set \(w=kV'\), with
\(k=1\) if \(v_{2,q}=0\). When \(v_{2,q}>0\), take \(k=3\)
in the cubic family and \(k=2\) in the quartic family. In the second orientation use
\(v_{3,q}>0\) in place of \(v_{2,q}>0\).
Take \(m=w\) except when \(q=\ell\), \(\ell\mid w\) or
\((q,L)=(2,4)\), in which cases \(m=0\).

At \(q=\ell\) take \(E=E_*\) for \(w=0\) and
\(E=(\ell-1)D_1(L\ell)\) otherwise. Away from \(2,3,\ell\) take
\(E=\{L\ell/\gcd(w,L\ell)\}\). At \(q=2,3\) the pairs below give
\(n_2,n_3\), respectively.
\[
\begin{array}{lcc}
\toprule
\text{Family and level}&w=0&w>0\\
\midrule
\text{Cubic},\ L=4&(96,12)&(8\ell,8\ell)\\
\text{Cubic},\ L=12&(2304,576)&(24\ell,48\ell)\\
\text{Quartic},\ L=12&(2304,576)&(48\ell,48\ell)\\
\bottomrule
\end{array}
\]
Use \(E=D_2(n_q)\) except at \((q,L)=(3,4)\), where
\(E=D_1(n_q)\). If \(w>0\) and \(\ell\mid w\), delete indices
divisible by \(\ell\) from these sets at \(2,3\).

\paragraph{Column order and the prime tail.}
The common curve comes first, followed in the cubic case by both
orientations for \(L=4\). Then come the bound on \(H\) from
\eqref{eq:Hinit}, the three inequalities \eqref{eq:H2}, both
orientations for \(L=12\) and the four inequalities in \eqref{eq:H1},
with the absolute value expanded in both directions. Within each
orientation the primes \(\ell\) increase. The valuation bounds of
Section~\ref{sec:inputs} and the chosen parity and ordering restrict
the rows. For \(q\ge521\) every relevant index is at most \(516\).
Thus \(i=v_q(e)=\lfloor e/(q-1)\rfloor=0\), and the coefficient for
a given state is independent of \(q\). In particular, when fixing
\(z=|Z|\), each prime \(q\ge521\) dividing \(z\) has its own copy
of this row with \(v_{3,q}=p v_q(z)\). The remaining tail has
\(v_{3,q}=0\). This is the tail tested in Lemma~\ref{lem:height-certificate}.

\subsection{The isogeny calculation}\label{subsec:isogeny}

Here is the complete residue calculation at \(11^2\) from
\path{quartic-quintic/isogeny.py}. The sets \(P,F,S\) consist of
eleventh powers, fifth powers and five times squares, respectively.
\begin{verbatim}
def powers(e):
    return {pow(x, e, 121) for x in range(121)}

P = powers(11)
F = powers(5)
S = {5*x % 121 for x in powers(2)}
rows = set()
for r in P:
    for s in P:
        if r % 11 == s % 11 == 0 or (s*s+4*r*r) % 121 not in S:
            continue
        D = 2*r*s % 121
        for sign in (1, -1):
            v = (D+sign*(s*s-4*r*r)) % 121
            u = (5*D-v) % 121
            if v in P and u in F:
                rows.add((r, s, D, v, u))
assert rows == {(0,s,0,v,121-v) for s in (1,120) for v in (1,120)}
\end{verbatim}
The same file checks the dimension of the new subspace at level
\(200\), the conductors of the five elliptic curves and their traces
at the two comparison primes.

\subsection{Auxiliary primes in the quadratic field}\label{subsec:aux-primes}

For the cubic--quintic calculation the initial list is
\[
 7,11,19,13,29,31,41,61,71,79,89,101,109,139,151.
\]
The base sieve also uses \(17,37,43\) and the ten split primes
\[
 181,211,241,271,331,421,541,571,601,631.
\]
For the latter primes, \path{direct.py} and \path{verify_quick.cpp}
compare the coefficient calculation with direct point counts.
The quartic--quintic calculation uses the first nine primes in the
initial list. At \(p=11,13\) it appends
\[
 79,89,101,109,131,139,149,151,179,181,191,199.
\]
We omit the unramified trace test at \(q=p\).

\subsection{Finite fields, Hecke kernels and signed masks}

The scripts \texttt{r37.py} and \texttt{h37.py} construct order-\(21\) character
sums directly. Prime-field and quadratic-extension multiplicative generators
are accepted only after their full cycles have been checked. Cyclotomic
sums are reduced exactly to \(1,\theta,\theta^2\), where
\(\theta^3+\theta^2-2\theta-1=0\). Membership in the real cubic field is checked.
At a rational prime \(q\) split in that field, the element whose coefficient
conjugates are squared degree-one traces is
\[
 U=T^2\quad(q\equiv1\pmod{21}),\qquad
 U=T+2q\quad\text{in the residue-degree-two case}.
\]
The latter is the identity
\(\alpha^2+\beta^2+2\alpha\beta=(\alpha+\beta)^2\) with determinant \(q\).
The elementary symmetric functions of the three conjugates of \(U\) are
integers. No ordering of the primes over \(q\) is chosen. For \(q\mid Z\) use
\(U=(q+1)^2\). At the inert prime \(2\) the allowed traces are \(0,\pm5,\pm9\),
with the parity interpretation proved in Section~\ref{sec:cubic-seventh}.

The Hecke solver uses
\(\mathbf F_{11^6},\mathbf F_{13^2},\mathbf F_{17^6},\mathbf F_{19^6}\),
respectively, each containing \(\mu_{21}\). It checks the defining primitive
element by its full nonzero cycle and checks the embedded prime-field
arithmetic. Packed entries store a column and a \(21\)st-root multiplier.
Missing entries are distinguished from zero coefficients.

For commuting local Hecke matrices \(A_q,B_q,C_q\), the solver intersects
eigenspaces of
\[
 A_q^2+B_q^2+C_q^2,\quad
 A_q^2B_q^2+A_q^2C_q^2+B_q^2C_q^2,\quad
 A_q^2B_q^2C_q^2
\]
with the permitted symmetric values. Every matrix restriction is checked by
lifting coordinates back into the ambient module. Required restricted
operators are checked to commute.

\begin{proposition}[Retention of eigenvectors]\label{prop:hecke-retention}
If the quaternionic coverage statement supplies a nonzero characteristic-zero
Hecke eigenvector for a hypothetical solution in one of these blocks, its
reductions survive the necessary kernel tests, even without residual
semisimplicity and even if an eigenvector requires a further coefficient
extension.
\end{proposition}
\begin{proof}
Over a finite extension containing the eigenvalues and character values,
scale the vector to integral coordinates with at least one unit. Reduction
gives a nonzero vector satisfying the reduced eigenvalue equations. The
tested symmetric eigenvalues lie in the prime field. Kernel dimensions and
intersections do not change under scalar extension. Thus the vector is
retained at each step. No diagonalizability assumption is needed.
\end{proof}

For \(q\nmid Z\) fix a multiplicative generator modulo \(q\) and put
\(g=\gcd(21,q-1)\). Each trace gives a set of permitted discrete
logarithms of \(Z^p\) modulo \(g\). To test a signed base \(Z\),
we check membership of \(p\operatorname{ind}_q Z\bmod g\) in this
set. The case \(q\mid Z\) is separate. At \(q=p\) the solver records
a sentinel, the sieve skips the entry and the verifier checks the
position of every sentinel. This includes \(q=p=13\).

Bounds on the odd part and full base are converted to conservative integer
ceilings. Since \(e<68/25\), the bound \(p\log z<h\) implies
\(z^p25^h<68^h\). The sieve enumerates the allowed power of two, odd part and
both signs, then applies the independent valuation caps.

\subsection{Block coverage and cubic--seventh packets}

The generator for the algebra ramified at \(3\) uses the two ideal classes of
Section~\ref{sec:cubic-seventh} and checks \(N\mathfrak q+1\) neighbors from each source class.
It retains the zero additive parameter and one representative of each of the
\(26\) nonzero norm classes, with all \(28\) multiplicative cosets. A nontrivial
stabilizer character forces the orbit's value to zero. There are \(27\) blocks,
with stored dimensions between \(480\) and \(504\).

For the algebra ramified at \(7\), the low split-level dimension is \(432\) and
the conductor-three Fourier-block dimension is \(416\). The norm
representatives \(e=0,1,3\) and labels \(n'=0,1,\ldots,26\) give \(81\) blocks,
identified by \(100e+n'\). Reducing the \(189\) possible blocks to these \(81\)
uses the algebra automorphism and symmetric-prime argument in Section~\ref{sec:cubic-seventh}.

The initial prime list is \(2,13,29,41,43,127\). The extended list adds
\(211,337,379,421\), and the final list adds \(547,673,757,883,1009\).
Every stage skips \(q=p\). The first exhaustive ramified-seven run leaves
only block identifiers in
\[
 \{0,4,7,11,12,18,21,22,23,26,100,102,122,302\}.
\]
Only this set needs the next extension. At \(p=11\) the preceding signed-base
test further permits the final run to retain only \(\{0,100,102,302\}\).
The verifier checks these containments against the preceding
outputs to justify each restriction.

\begin{proposition}[The last two height intervals]
\label{prop:packet-outcomes}
For \(p=11,13,17,19\) the cubic--seventh calculations reduce to
the classified square-base cases, the elementary case \(|Z|=27\), and
\[
 (p,|Z|,k)=(13,7655,32),\quad(13,243,28),\qquad 2\leq Y<2^k,
\]
with both signs of \(Z\) in each search.
\end{proposition}
\begin{proof}
For the algebra ramified at \(3\), we obtain \(10\) pairs of absolute base and parity at
\(p=11\), \(192\) at \(p=13\), and none at \(p=17,19\). The ramified-seven sets are
\[
\begin{array}{cl}
p&(|Z|,\text{even-term label})\\ \midrule
11&(27,0),(27,1),(81,0),(729,1),(279671081,1)\\
13&(27,1),(243,0),(729,1),(702985,1)\\
17,19&(27,1).
\end{array}
\]
Here \(0,1,2\) indicate that \(X,Y,Z\), respectively, is even. The verifier checks
the sets exactly. Propositions~\ref{prop:cs-square-base} and
\ref{prop:cs-cube-base} treat the squares and \(|Z|=27\).

For the remaining pairs, take the algebras ramified at \(3\) and
\(7\) in that order, with \(p=11\) followed by \(p=13\) in each
case. The four sets require \(30,576,3,6\) rational certificates,
respectively. For every pair, \path{verify37-final.py} enumerates
the feasible choices of smallest power, checks that their indices
agree exactly with the keys in the weight files, and applies
Proposition~\ref{prop:fixed-base-height}. The only positive bounds
give the two intervals in the statement.
\end{proof}

The separate calculation in \path{r37.py} gives the following forced primes in the reducible case.
\[
\begin{array}{clc}
p&\text{primes forced to divide }Z_{\mathrm{odd}}&h\\ \midrule
11&43,211,379,547&214\\
13&43,337,379,421&195\\
17,19&43,127,211&173.
\end{array}
\]
It verifies \((\prod q)^p25^h>68^h\) for each row, contradicting
\(p\log Z_{\mathrm{odd}}<h\) under the reducibility hypotheses. It additionally
checks the third row for \(p=23,29,31\), which are not needed for the final
modular branch.

\subsection{Exact CRT search and integer verification}

Fix \((p,z,k)\) and a sign \(\varepsilon\) of \(Z\). For a modulus \(m\) with
underlying prime \(q\), form the exact sets
\[
\begin{split}
 C_m&=\{x^3\bmod m:x\bmod m,\ q\nmid z\text{ or }q\nmid x\},\\
 R_m&=\{y\bmod m:q\nmid z\text{ or }q\nmid y,
             \ \varepsilon z^p-y^7\bmod m\in C_m\}.
\end{split}
\]
The final adaptive search uses the pairwise coprime moduli
\begin{align*}
&16,27,49,13,19,31,37,43,61,67,73,79,97,103,109,127,139,151,157,163,181,\\[-2pt]
&193,199,211,223,229,241,271,277,283,307,313,331,337,349,367,373,379,397,409,421.
\end{align*}
The coprimality restrictions are necessary for primitivity. The algorithm
may choose any modulus order and switch to direct tests at any stage.
\begin{quote}\small
\begin{verbatim}
M := 1; S := {0}; B := 2^k
for each modulus m selected for CRT merging:
    S := {a + M*((r-a)*inverse(M mod m) mod m):
          a in S, r in R_m, resulting value < B}
    M := M*m
for a in S:
    for y = a, a+M, a+2M, ... with 2 <= y < B:
        if y mod m is in R_m for every unmerged modulus:
            emit y as a residue survivor
for every emitted y:
    test whether abs(epsilon*z^p-y^7) is an exact cube
    if so, test the base bound and gcd condition
\end{verbatim}
\end{quote}

\begin{proposition}[CRT soundness and completeness]\label{prop:crt-invariant}
For fixed \((p,z,k,\varepsilon)\) the procedure includes every primitive
solution with \(2\leq Y<2^k\). Its exact root and gcd tests decide whether a
solution satisfying the imposed conditions exists in the range. Modulus
ordering and the decision to stop merging cannot remove a solution.
\end{proposition}
\begin{proof}
After a set of merges, \(M\) is the product of the processed moduli and \(S\)
contains exactly the least nonnegative residues less than \(B\) satisfying
their conditions. This holds initially. Since \(\gcd(M,m)=1\), the displayed
CRT formula gives the unique residue modulo \(Mm\) for every old residue and
allowed new residue, proving the induction. A removed residue at least \(B\)
has no smaller nonnegative representative. The final progressions and
unmerged tests therefore visit every integer in the range satisfying all
necessary congruences. Since cubing preserves sign, testing the
absolute value covers both signs of \(X\). The gcd test excludes the
nonprimitive exact candidates. Binary search for the integer root uses
integer powers and comparisons only.
\end{proof}

The implementation checks integer multiplication limits before enlarging the
CRT modulus. Floating-point scores determine only the order of the tests.
All height, residue and root comparisons are exact. The final audit checks each summary against the required sign and base
choices and the actual number of candidates.

\begin{proposition}[Terminal searches]\label{prop:terminal-arithmetic}
For \((p,z,k)=(13,7655,32)\) and \((13,243,28)\), no integer
\(2\le Y<2^k\) satisfies all the modular conditions for either sign of
\(Z\). Hence these four ranges contain no primitive solution.
\end{proposition}
\begin{proof}
For \(p=13\), \path{seventh_adaptive.cpp} gives the counts below.
The fourth column counts integers visited after CRT merging, and the
last counts those satisfying all remaining congruences.
\[
\begin{array}{rrcrr}
\toprule
z&k&\operatorname{sgn}Z&\text{Visited}&\text{Surviving}\\
\midrule
7655&32&-&1\,105\,663&0\\
7655&32&+&1\,105\,854&0\\
243 &28&-&301\,096&0\\
243 &28&+&301\,100&0\\
\bottomrule
\end{array}
\]
The audit verifies that all four ranges occur. Proposition~\ref{prop:crt-invariant}
then proves the assertion.
\end{proof}

\paragraph{Independent check of the four searches.}
The following self-contained Python program reproduces both count
columns. It fixes the merge order and stops once \(M\ge 2^k\),
so each retained residue has at most one representative in the
interval. The sign of \(Z\) is included in \texttt{z}. Since each
modulus is a prime power, the gcd test in \texttt{allowed} imposes
precisely the two local primitivity conditions.
\begin{verbatim}
from math import gcd
moduli = (16,27,49,13,19,31,37,43,61,67,73,79,97,103,109,127,
          139,151,157,163,181,193,199,211,223,229,241,271,277,
          283,307,313,331,337,349,367,373,379,397,409,421)

def allowed(m, z):
    A = [a for a in range(m) if gcd(a, gcd(m, z)) == 1]
    cubes = {a**3 % m for a in A}
    return {y for y in A if (z**13 - y**7) % m in cubes}

for z, k in [(7655,32), (-7655,32), (243,28), (-243,28)]:
    R = {m: allowed(m, z) for m in moduli}
    B = 2**k
    M, S = 1, [0]
    for m in (27, 13, 19, 49, 31, 37, 61):
        if M >= B:
            break
        inv = pow(M, -1, m)
        T = R.pop(m)
        S = [y for a in S for r in T
             if (y := a + M * ((r-a)*inv % m)) < B]
        M *= m
    assert M >= B
    visits = sum(y >= 2 for y in S)
    hits = sum(y >= 2 and all(y % m in R[m] for m in R) for y in S)
    print(z, visits, hits)
    assert hits == 0
\end{verbatim}

\clearpage
\phantomsection

\end{document}